\documentclass[10pt,a4paper]{article}
\usepackage[margin=22mm,top=20mm,bottom=20mm,footskip=10mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor}
\usepackage[pdfencoding=auto,psdextra]{hyperref}
\definecolor{blueink}{HTML}{144E71}
\definecolor{greenink}{HTML}{006553}
\hypersetup{colorlinks=true,linkcolor=blueink,citecolor=greenink,urlcolor=blueink,
 pdftitle={Sharp bounds for the zero-field 3D Ising free energy from a Komatu integral},
 pdfauthor={Giorgio Angelotti},pdfkeywords={Ising free energy, Komatu integral, Widom's binary mixture, magnetization, lattice gas, occupation, pressure}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newcommand{\A}{\mathcal A}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{\vspace{-2.25em}Sharp bounds for the zero-field 3D Ising free energy\\[3pt]
from a Komatu integral}
\author{Giorgio Angelotti\\[2pt]
 \small\href{https://orcid.org/0000-0002-1878-5833}{ORCID 0000-0002-1878-5833}}
\date{}
\newcommand{\appref}[2]{\ifdefined\ReadingCopy Appendix~#2\else Appendix~\ref{#1}\fi}
\newcommand{\applemma}[3]{\ifdefined\ReadingCopy the lemma in Appendix~#3\else Lemma~\ref{#1} in Appendix~\ref{#2}\fi}
\begin{document}
\maketitle
\vspace{-1.4em}
\renewenvironment{abstract}{\small
\centerline{\bfseries Abstract}
\smallskip\noindent}{\par}
\begin{abstract}
We bound the zero-field free energy of the simple cubic Ising model
using local activity coefficients. Let $\rho_1(u,v)$ denote the limiting mean
fraction of occupied primary cells in Widom's binary liquid mixture
at activities $u,v$ \cite[p.~3324, abstract]{Widom}, \cite[Sec.~2]{Dickman}.
Using Komatu's integral operator \cite[Sec.~1, p.~13]{Komatu}, we express
the free energy per spin in thermal units at dimensionless coupling $K$ as
\[
 \frac{f(K)}{k_BT}=-3|K|-\int_0^1\rho_1\!\left(xe^{12|K|},e^{4|K|}-1\right)\frac{\dd x}{x}.
\]
The integral measures the area between the magnetization curve and
saturation at $|K|$. We approximate it directly from $K$ without
sampling the density. The first $N$ activity coefficients of the
occupation probability on a finite cube give an upper bound on the
pressure $-f(K)/(k_BT)$ through a finite sum of Gauss hypergeometric
functions. The supremum of its error over all couplings is
$(\log 2)/(N+1)$.

The same coefficients give a lower pressure bound. Multiplying the gap
between the bounds by $(N+1)/\log 2$ gives a sequence that converges
uniformly to the spontaneous magnetization for $K\ge0$. At criticality, the pressure and its
right derivative with respect to $K$ lie in intervals of widths
$O(N^{-6/5})$ and $O(N^{-2/5})$, respectively.

We relate the occupation integrals on finite graphs to the Lerch
transcendent and give applications to random graph connectivity,
loss networks and Gaussian information theory.

\end{abstract}
\section{Introduction}
The high-field expansion of the cubic Ising model gives an upper estimate
of the zero-field pressure. We determine its worst-case error at every
order and use the same data to bound the pressure from below.

Let $V$ be the sites of a cube in $\mathbb Z^3$ and $E$ its unordered
nearest-neighbor bonds. Each site $i$ has a spin $\sigma_i=\pm1$.
At temperature $T>0$ put $K=J/(k_BT)$ and $h=H/(k_BT)$, where $J$ is the
bond energy scale, $H$ the field energy and $k_B$ Boltzmann's constant.
The dimensionless pressure is
\[
 \Phi(K,h)=\lim_{V\uparrow\mathbb Z^3}\frac{1}{|V|}\log
 \sum_\sigma\exp\left(K\sum_{ij\in E}\sigma_i\sigma_j+h\sum_{i\in V}\sigma_i\right).
\]
Here $\log$ is the natural logarithm and $f=-k_BT\Phi(K,0)$ is the zero-field free energy per spin.

For $K\ge0$ and $h>0$, the magnetization per spin $m_K(h)=\partial_h\Phi(K,h)$
satisfies $1-m_K(h)=2\Pr(\sigma_i=-1)$. Integrating the deficit from saturation gives
\cite[Fig.~2]{LeeYang1952}, \cite[Eq.~(4)]{Shmalo}, \cite[Eq.~(6)]{Titov}
\begin{equation}\label{area}
 \Phi(K,0)-3K=\int_0^\infty(1-m_K(h))\dd h .
\end{equation}
Call sites with negative spins occupied \cite[Eqs.~(8)--(12)]{LeeYang1952}.
For the activity $w=e^{-2h}$ we have $\dd w/w=-2\dd h$.
Thus \eqref{area} is a Komatu
integral \cite[Sec.~1, p.~13]{Komatu} of the occupation probability.
At the Lee--Yang boundary $w=1$ \cite[p.~418]{LeeYang1952}, even the
independent-spin probability $w/(1+w)$ has a divergent Taylor series.

In Widom's binary liquid mixture \cite[p.~3324, abstract]{Widom}, species~1
molecules occupy primary cells centered on vertices and species~2 molecules
occupy secondary cells centered on bond midpoints \cite[Sec.~2, pp.~2--3]{Dickman}.
At suitable activities the mean fraction of occupied primary cells equals $\Pr(\sigma_i=-1)$
\cite[Eqs.~(6), (8), (15)]{Dickman}.

\paragraph{Related work.}
Davies et al.~\cite[pp.~1--2]{Davies} integrate occupation for independent
sets. Li et al.~\cite[Thms.~5.3, 6.5, Eqs.~(6.20), (6.24)]{Li2026}
give a positive moment series and recover the pressure by integrating
the density of negative spins against $\dd w/w$.
Concurrent work by Shmalo \cite[Sec.~4.4]{Shmalo}, Hou \cite[Prop.~2.3]{Hou}
and Titov \cite[Thm.~2]{Titov} gives the same upper pressure estimate.
Titov \cite[Thm.~1]{Titov} finds its leading error.

\paragraph{Contributions.}
Theorem~\ref{pressure} expresses the free energy through a Komatu integral.
Section~\ref{sec:counts} gives finite Gauss hypergeometric sums for its
approximation. We bound the error on graphs (Theorem~\ref{error}) and
prove the sharp cubic bound (Theorem~\ref{sharp}). The lower bound in
Proposition~\ref{prop:window} lets us recover spontaneous magnetization
from the gap between the two estimates (\appref{app:thermal}{S}.1).

\clearpage
\section{Claims}
\subsection{The function and its input}\label{sec:input}
On a finite graph $G=(V,E)$ with a marked site $o$, assign each
edge $e\in E$ a factor $0<d_e\le1$. Fix an activity $w\ge0$, with $0^0=1$.
For a set $S\subseteq V$ of occupied sites, let
$\partial S$ contain the edges with exactly one end in $S$. Define
the weight, partition function and probability of occupation at $o$ by
\begin{equation}\label{cut}
 W_w(S)=w^{|S|}\prod_{e\in\partial S}d_e,\qquad
 Z(w)=\sum_{S\subseteq V}W_w(S),\qquad
 Q_o(w)=\frac{\sum_{S\ni o}W_w(S)}{Z(w)} .
\end{equation}
For an infinite locally finite graph, define $Q_o(w)$ for $0\le w<1$
by the limit along increasing finite induced subgraphs containing $o$
and exhausting the graph. On the cubic lattice set
$d_e=e^{-2K}$ for $K\ge0$, take $o$ at the origin and write $Q_K$ for
$Q_o$. For integers $j\ge1$ let $a_j=[w^j]Q_o(w)$ denote its Taylor coefficient.
It depends only on the graph within $j$ steps of $o$
\cite[proof of Lemma~2.1]{Hou} (\appref{disk}{A}).

For $a,r>0$ we extend Komatu's integral for analytic functions
\cite[Sec.~1, pp.~13--14]{Komatu} to bounded continuous $g$ on $[0,1)$
with $g(x)=O(x)$ at zero. For $0\le w\le1$ define
\begin{equation}\label{definition}
 (\mathcal K_a^r g)(w)=\frac{a^r}{\Gamma(r)}
 \int_0^1 t^{a-2}(-\log t)^{r-1}g(wt)\dd t,\qquad
 F_{a,r}(w)=(\mathcal K_a^r Q_o)(w).
\end{equation}
Here $\Gamma$ is Euler's gamma function, $a$ weights the activity and $r$
is the iteration order. On $|w|<1$ the transform multiplies $a_j$ by
$(a/(a+j-1))^r$. The integral $F_{1,1}(1)$ uses only $Q_o(x)$ for $x<1$.
For finite graphs the site sum reduces to Lerch transcendents for all $w\ge0$
\cite[Eq.~(25.14.5)]{DLMF}. \appref{calculus}{E}.5--E.6 gives this formula
and a complex domain for the cubic case $F^K_{a,r}$.

In Widom's binary mixture each cell holds at most one molecule.
An occupied primary cell forces all six adjacent secondary cells to be
empty \cite[Sec.~2, pp.~2--3]{Dickman}. Molecules of species~1 and~2
contribute factors $u$ and $v$, respectively.
For $u,v\ge0$ and $u<(1+v)^3$, let $\rho_1(u,v)$ be the limiting mean
number of species~1 molecules per primary cell on periodic cubes.
By translation invariance this is the occupation probability at the
origin. The cubic case of \cite[Eqs.~(4)--(6), (8), (15)]{Dickman} gives
\begin{equation}\label{widom}
 Q_K(w)=\rho_1\!\left(w e^{12K},e^{4K}-1\right),\qquad K\ge0,\quad 0\le w<1 .
\end{equation}

\begin{theorem}[Zero-field free energy]\label{pressure}
For real $K$, free and periodic cubes give
\begin{equation}\label{zero}
 \boxed{\displaystyle -\frac{f}{k_BT}=\Phi(K,0)=3|K|+F^{|K|}_{1,1}(1)
 =3|K|+\int_0^1 \rho_1\!\left(x e^{12|K|},e^{4|K|}-1\right)\frac{\dd x}{x}.}
\end{equation}
For $K\ge0$ and real $h$, $\Phi(K,h)=3K+|h|+F^K_{1,1}(e^{-2|h|})$.
\end{theorem}

\subsection{A finite rule with a signed error}\label{sec:rule}
For an integer $N\ge0$, put $m=N+1$. For $0\le x,w\le1$ we apply \eqref{definition}
to the undamped rule of \cite[Sec.~4.4]{Shmalo} and \cite[Eq.~(9)]{Titov},
\begin{equation}\label{rule}
 H_N(x)=\frac{x^m}{1+x^m}+
  \sum_{j=1}^{m-1} a_j\frac{x^j-x^{2m-j}}{(1+x^m)^2},
 \qquad P_{N;a,r}(w)=(\mathcal K_a^r H_N)(w).
\end{equation}
We use $H_N^K,P^K_{N;a,r}$ for the cubic rule. A graph average gives every
site equal weight.
\begin{theorem}[Uniform error]\label{error}
For \eqref{cut}, $0\le w\le1$ and $a,r>0$,
\begin{equation}\label{bound}
 0\le P_{N;a,r}(w)-F_{a,r}(w)
 \le 2w^m\left(\frac{a}{a+m-1}\right)^r .
\end{equation}
At $a=r=1$ the upper bound improves to $2w^m/[m(1+w^m)]$.
If $F=F_{1,1}$ satisfies $\Re F(z)\le F(1)$ for $|z|<1$, the error is
also at most $0.74881/m$. This condition holds for finite graph averages
and their limits, including the cubic lattice.
\end{theorem}

\begin{theorem}[Sharp cubic error]\label{sharp}
For $K\ge0$ put $U_m(K)=3K+P^K_{N;1,1}(1)$ and
$C_N(K)=U_m(K)-(\log 2)/(2m)$. Then
\begin{equation}\label{centering}
 0\le U_m(K)-\Phi(K,0)<\frac{\log 2}{m},\qquad
 |C_N(K)-\Phi(K,0)|\le\frac{\log 2}{2m}.
\end{equation}
Both upper bounds are suprema over $K\ge0$ for every $m\ge1$.
For negative coupling use the same estimates at $|K|$.
\end{theorem}
\subsection{Magnetic response}\label{sec:response}
For $K\ge0$, take the volume limit first and define the spontaneous magnetization and right susceptibility by
\[
 m_*(K)=\lim_{h\downarrow0}m_K(h),\qquad
 \chi_+(K)=\lim_{h\downarrow0}\frac{m_K(h)-m_*(K)}{h}.
\]
On finite cubes the magnetization is nondecreasing and concave in
a positive field \cite[Eq.~(2.5), Thm.~1]{GHS1970}. These properties
pass to $m_K$, so both limits exist, with $\chi_+(K)=+\infty$ allowed.
The critical coupling is $K_c=\inf\{K\ge0:m_*(K)>0\}$.
At zero field every order of \eqref{rule} gives $1-2H_N^K(1)=0$.
We average over positive fields to recover $m_*(K)$, then subtract
two averages to isolate the slope. For $s>0$ put
\[
 B_{K,N}(s)=1-2\left(\frac{s}{1+s}\right)^2P^K_{N;1+s,2}(1),
 \qquad S_{K,N}(s)=s[B_{K,N}(s/2)-B_{K,N}(s)] .
\]
\begin{theorem}[Response]\label{limits}
For $K\ge0$ and $s_N=\sqrt{N+1}$,
\[
 m_*(K)=\lim_{N\to\infty} B_{K,N}(s_N),\qquad
 \chi_+(K)=\sup_{N\ge0}
       \left\{S_{K,N}(s_N)-\frac{3(\log 2)s_N}{(1+s_N)^2}\right\}.
\]
The lower bounds inside the braces converge to $\chi_+(K)$.
\end{theorem}

\section{Proofs and results}\label{evaluation}
\subsection{From one site to the pressure}
\begin{proof}[Proof of Theorem~\ref{pressure}]
Write $F^{G,o}_{a,r}$ to specify the graph and site. Summing the
numerators in \eqref{cut} counts $W_x(S)$ once per member of $S$, so
$\sum_{o\in V}Q_o(x)=xZ'(x)/Z(x)$. Integrating against $\dd x/x$ and
using $Z(0)=1$ gives, for $0\le w\le1$,
\begin{equation}\label{sum}
 \frac{1}{|V|}\sum_{o\in V} F^{G,o}_{1,1}(w)=\frac{1}{|V|}\log Z(w).
\end{equation}
On a periodic cube of side $L\ge3$ all sites are equivalent.
For $K,h\ge0$ the all-positive state has weight $e^{(3K+h)L^3}$.
Reversing the spins in $S$ multiplies it by $W_w(S)$ with $w=e^{-2h}$.
By \eqref{sum} the pressure per spin is
$3K+h+F^{G,o}_{1,1}(w)$. Every fixed neighborhood stabilizes as
$L\to\infty$, so \applemma{lemma:disk}{disk}{A} gives the limit
$3K+h+F^K_{1,1}(w)$ even at $w=1$.

Removing the $3L^2$ bonds across opposite faces changes the pressure
by at most $3|K|/L$. Reversing all spins changes the sign of $h$.
At zero field, reversing spins on one sublattice of the free cube
changes the sign of $K$.

In Widom's binary mixture let $S$ index the occupied primary cells.
Each bond disjoint from $S$ contributes $1+v$ after summing over its
secondary cell. At the activities in \eqref{widom} the weight becomes
$(1+v)^{3L^3}W_w(S)$ (\appref{details:pressure}{H.1}). The common factor
cancels in the occupation probability. Taking the limit proves
\eqref{widom}, and \eqref{definition} gives the integral in \eqref{zero}.
\end{proof}
\subsection{The sign of the error}
\begin{proof}[Proof of Theorem~\ref{error}]
By \applemma{lemma:disk}{disk}{A}, $M=1-2Q_o$ has positive real part
on the unit disk. Since $M(0)=1$ and the coefficients are real,
the Poisson representation \cite[Cor.~6.15]{ABR} gives an even
probability measure $\nu$ on the circle. Write $\nu_K$ for its cubic
specialization. For $0\le x<1$, $j\ge1$
and $\theta$ modulo $2\pi$,
\begin{equation}\label{poisson}
 \mathcal P_x(\theta)=\frac{1-x^2}{1-2x\cos\theta+x^2},\quad
 M(x)=\int\mathcal P_x(\theta)\dd\nu(\theta),\quad
 a_j=-\int\cos(j\theta)\dd\nu(\theta).
\end{equation}
To retain only the first $N$ cosine moments, we multiply the Poisson
kernel by Titov's factor \cite[Eq.~(9), $c=1$]{Titov}
\[
 \frac{|1-x^me^{im\theta}|^2}{(1+x^m)^2}
 =1-\frac{2x^m(1+\cos(m\theta))}{(1+x^m)^2}.
\]
The product is a trigonometric polynomial of degree at most $N$ with
$\nu$-integral $1-2H_N(x)$ (\appref{details:sign}{H.2}). Subtraction gives
\begin{equation}\label{sign}
 H_N(x)-Q_o(x)=\frac{x^m}{(1+x^m)^2}
 \int (1+\cos(m\theta))\mathcal P_x(\theta)\dd\nu(\theta).
\end{equation}
The integral lies between zero and $2M(x)\le2$. Applying the positive
operator in \eqref{definition} to the bound $2x^m$ gives the first
estimate. For $a=r=1$, the error is nondecreasing in $w$ by
\eqref{sign}. Keeping the denominator gives
\begin{align*}
 P_{N;1,1}(w)-F(w)&\le\int_0^w\frac{2x^{m-1}}{(1+x^m)^2}\dd x\\
 &=\frac{2w^m}{m(1+w^m)}.
\end{align*}
If $F(1)-\Re F$ is nonnegative, its Poisson measure gives the sharper
bound $0.74881/m$ at $w=1$ (\appref{constant}{B}), hence throughout
$[0,1]$. For graph averages, \eqref{sum} and $|Z(z)|\le Z(1)$ give
$\Re F(z)\le F(1)$ on $|z|<1$. The inequality persists in the limit
(\appref{details:sign}{H.2}).
\end{proof}

\subsection{Computing primary-cell occupation}\label{results}
For $K\ge0$ and $0<w<1$, equations \eqref{widom} and \eqref{sign} give
\begin{equation}\label{rhoerror}
 0\le H_N^K(w)-\rho_1(we^{12K},e^{4K}-1)
       \le\frac{2w^m}{(1+w^m)^2}\le2w^m .
\end{equation}
For error $\varepsilon\in(0,1)$ take
$m=\lceil \log(2/\varepsilon)/(-\log w)\rceil$ and $N=m-1$.
A periodic cube of side $2N+3$ suffices. For fixed $w$ the arithmetic cost
is polynomial in $1/\varepsilon$ by \cite[Thm.~3.1]{LSS} and
\appref{disk}{A}. Each \emph{row} $a_j$ is a polynomial
of degree at most $3j$ in $y=e^{-4K}$. For example, $a_1=y^3$ and
$a_2=6y^5-7y^6$. At $y=w=1/2$, exact rational arithmetic with 25 rows
gives \mbox{$0.093630119031\le\rho_1(4,1)\le0.093630148835$}
(\appref{weights:density}{D.3}).

\subsection{Recovering the right susceptibility}
For the exact averages $B_K,S_K$ replace $P^K$ by $F^K$ in the
definitions of $B_{K,N},S_{K,N}$. Theorem~\ref{pressure} gives
$m_K(h)=1-2Q_K(e^{-2h})$ for $h>0$. With $x=e^{-t/s}$ in
\eqref{definition}, the signed error \eqref{sign} gives
\begin{equation}\label{berror}
 B_K(s)=\int_0^\infty te^{-t}m_K\bigl(t/(2s)\bigr)\dd t,\quad
 0\le B_K(s)-B_{K,N}(s)\le\epsilon_N(s):=4(\log 2)\left(\frac{s}{s+m}\right)^2 .
\end{equation}
As $s$ grows, the sampled fields tend to zero. Halving $s$ doubles
them. The difference in Theorem~\ref{limits} cancels $m_*(K)$ before
taking the slope, even when Titov's ratio $m_K(h)/h$ diverges
\cite[Thm.~3]{Titov}. \appref{details:response}{H.3} proves the limits
and bounds the error of this difference.

\subsection{Why the cubic constant is sharp}
Theorem~\ref{error} treats many graphs. Theorem~\ref{sharp} uses the
geometry of the cubic lattice. We outline the argument here and give
the proof in \appref{app:sharp}{L}.

The first term in $H_N^K(x)$ is $x^m/(1+x^m)$. At $a=r=w=1$
its contribution is
\[
 \int_0^1\frac{x^{m-1}}{1+x^m}\dd x
 =\left[\frac{\log(1+x^m)}{m}\right]_0^1=\frac{\log 2}{m}.
\]
The question is whether removing this entire contribution leaves a
lower bound. To see the difficulty, let $\rho$ be the positive measure
representing $F^K_{1,1}(1)-\Re F^K_{1,1}(z)$ by the Poisson formula.
The difference after removal is an integral of a trigonometric
polynomial that takes both signs for some orders
(\appref{constant}{B}). Positivity of $\rho$ alone does not determine
the sign of that integral.

\paragraph{The role of the lattice.}
At $w=1$ on a periodic cube of even side at least four, sum over
the secondary cells in Widom's binary mixture. Given the occupations
of the even primary cells, the odd occupations are independent.
Each odd site has six neighbors, so its conditional variance is at
least $c(K)=1/(4\cosh^2(6K))$.
With $\lambda$ denoting normalized Lebesgue
measure on the circle, this gives the first of the following bounds.
The second uses the limit of magnetization from positive field,
\[
 \dd\rho(\theta)\ge c(K)\sin^2(\theta/2)\dd\lambda(\theta),\qquad
 \int\frac{\dd\rho(\theta)}{\sin^2(\theta/2)}\le1-m_*(K)\le24c(K).
\]
For the last inequality we apply the infrared bound
\cite[Eq.~(11) after Thm.~1.2]{Bjornberg}, strengthen the
differential comparison of Duminil-Copin and Tassion
\cite[proof of Lemma~2.6, p.~18]{DCT16} with its boundary correction
\cite[p.~821]{DCTErr}, and retain two bonds between three square
layers at large $K$ (\appref{magnetic}{J} and \appref{planes}{K}).
The angular estimate in \appref{angular}{I} now controls the
contribution of the remaining positive measure. We obtain both
the sign and a bound uniform in $m$,
\begin{equation}\label{cold}
 0<\log 2-m\big(U_m(K)-\Phi(K,0)\big)\le48c(K).
\end{equation}
Since $c(K)\to0$ as $K\to\infty$, the upper error approaches its
claimed supremum at every order.

\subsection{How magnetic order controls convergence}\label{sec:order}
The cubic measure $\nu_K$ in \eqref{poisson} contains a uniform
component of mass $m_*(K)$ (\appref{app:radial}{P}). In \eqref{sign} it
contributes exactly $m_*(K)(\log 2)/m$ to the pressure error. Concavity
bounds the rest by the response to a field of size $(\log2)/m$,
\begin{equation}\label{remainder}
 0\le U_m(K)-\Phi(K,0)-m_*(K)\frac{\log2}m
 \le\frac{m_K((\log 2)/m)-m_*(K)}m
 \le\frac{\chi_+(K)\log2}{m^2}.
\end{equation}
The middle bound survives even when the susceptibility diverges.
In the ordered phase the leading error records the magnetization
that remains when the field is switched off. Subtracting its
contribution from the supremum in Theorem~\ref{sharp} gives
\begin{equation}\label{cold:interval}
 0<\Phi(K,0)-\left(U_m(K)-\frac{\log 2}{m}\right)
 \le(1-m_*(K))\frac{\log 2}{m}.
\end{equation}
At $K=0.8$, the magnetization bound in \appref{planes}{K} and one
positive-field evaluation in \appref{app:radial}{P} give
$2.400067017452764\le\Phi(K,0)\le2.400068957371457$ from 25 rows
(\appref{app:precision}{D.5}).

\paragraph{At the transition.}
For the reflection-positive cubic ferromagnet, $0<K_c<\infty$ and
$m_*(K_c)=0$ \cite[Secs.~1.1, 1.4 and Cor.~1.5]{ADS15}.
For $0\le K\le K_c$, \eqref{remainder} therefore gives
$m(U_m-\Phi)\to0$. Centering at half the worst error introduces
a bias of order $1/m$ here. We can instead bound the pressure from
below by weighting the same coefficients.

\begin{proposition}[Critical convergence]\label{prop:window}
Put $b_i=(i+1)(m-i)$ for $0\le i<m$, and $b_i=0$ otherwise.
For $0\le j\le m$ let $d_j=\sum_{i=0}^{m-1}b_i b_{i+j}/\sum_{i=0}^{m-1}b_i^2$.
For every fixed $K\ge0$,
\begin{equation}\label{window}
 L_m(K)=3K+\sum_{j=1}^{m-1}d_j\frac{a_j}{j}+\frac{c(K)}2(1-d_1),
 \qquad 0\le\Phi(K,0)-L_m(K)=o(1/m).
\end{equation}
Consequently $[\max\{L_m,U_m-(\log 2)/m\},U_m]$ has width at most
$(\log 2)/m$ for all $K\ge0$ and width $o(1/m)$ for each $0\le K\le K_c$.
\end{proposition}
\noindent
The $d_j$ are Fourier coefficients of a nonnegative polynomial
in $\cos\theta$ (\appref{app:window}{R}). A field of size $1/m$
controls the errors on both sides. Using the critical estimate
of Li, Mei and Xia \cite[Eq.~(5.6)]{LMX}, we obtain
$U_m(K_c)-L_m(K_c)=O(m^{-6/5})$ (\appref{app:thermal}{S}).

\subsection{Evaluation by Gauss hypergeometric functions}\label{sec:counts}
For $p>0$, specialize the Gauss series \cite[Eq.~(15.2.1)]{DLMF}
as in \appref{weightsapp}{D}. Integrating \eqref{rule} gives
\begin{align*}
 I_m(p)&=\int_0^1\frac{x^{p-1}}{(1+x^m)^2}\dd x
 =\frac{1}{4p}\,{}_2F_1(2,1;1+p/m;1/2),\\
 U_m(K)&=3K+\frac{\log2}m+\sum_{j=1}^{m-1}a_j
   \big[I_m(j)-I_m(2m-j)\big].
\end{align*}
For $K\ge0$ and absolute error $\varepsilon>0$ in $\Phi(K,0)$, choose
$m=\lceil(\log 2)/(2\varepsilon)\rceil$ and $N=m-1$.
Compute $a_1,\ldots,a_N$ on the periodic cube of side $2N+3$
(Section~\ref{results}). Theorem~\ref{sharp} gives
$|U_m(K)-(\log 2)/(2m)-\Phi(K,0)|\le\varepsilon$ in exact arithmetic.
No density values are required. The weights are independent of $K$.
After combining the rows into a polynomial in $y=e^{-4K}$ of degree
at most $3N$, each evaluation takes one exponential and $O(N)$ arithmetic operations.
\appref{app:sharedweights}{D.4} gives simultaneous weights for all $a,r>0$.
Theorem~\ref{sharp} shortens the interval $[U_m-1/m,U_m]$
\cite[Sec.~3, after Eq.~(10)]{Titov} by $100(1-\log 2)\%\simeq30.69\%$.
\appref{direct}{C} compares the common undamped rule with Bruneton's
estimate for a broader class \cite[Thm.~2]{Bruneton}.
\paragraph{Direct summation.}
For integers $j\ge0$ put $\mu_j=\int\cos^{2j}(\theta/2)\dd\nu_K(\theta)$.
Expansion in cosines \cite[Eq.~(38)]{Moussa} gives
\begin{equation}\label{triangular}
 4^j\mu_j=\binom{2j}{j}-2\sum_{k=1}^j\binom{2j}{j-k}a_k .
\end{equation}
The first $N$ occupation coefficients determine the first $N$ positive-order
moments and conversely. We count one polynomial at each order, regardless
of its number of scalar coefficients. For integers $n\ge0$, direct
truncation \cite[Eq.~(5.20), Thm.~5.3]{Li2026} gives
$D_n=3K+\log2-\sum_{j=1}^n\mu_j/(2j)$.
\begin{proposition}\label{cost}
For $n\ge0$ and $\beta_j=4^{-j}\binom{2j}{j}$, the worst-case error is
\[
 R_n=\sup_{K\ge0}(D_n-\Phi(K,0))=\log2-\sum_{j=1}^n\frac{\beta_j}{2j}
 \sim\frac1{\sqrt{\pi n}}.
\]
If $R_n\le(\log 2)/(2m)$, then $n\ge(N+1)^2$.
\end{proposition}
\noindent
At tolerance $0.015$ in exact arithmetic, 23 rows suffice for $C_N$.
The $1/m$ guarantee requires 33 for its midpoint, direct truncation 1,415 and its best
constant shift 354 (\appref{direct}{C}).
\subsection{Free energy across the transition}
Near $K_c\simeq0.221654626(5)$ \cite[p.~1]{FXL}, the simulated pressure
at $K_0=0.2216544$ is $0.77785038(36)$ \cite[p.~6]{VD}.
The upper estimate improves from $U_{26}=0.79147936$ to $U_{35}=0.78742754$.
At 34 rows the shift $(\log2)/(2m)$ overshoots. The centered pressure
discrepancy changes from $+0.00029922$ to $-0.00032494$. Multiplying
by $-1/K$ places the 34-row curve above the diamond in Figure~\ref{fig:mc}.
\begin{figure}[!htbp]
 \centering\includegraphics[width=.94\linewidth]{figures/monte-carlo.pdf}
 \caption{Free energy $f/J=-\Phi/K$ from \cite{LiData}. Starting at the
 diamond \cite[p.~6]{VD}, we integrate (a) the energy fit \cite[Eq.~(13)]{FengBlote}
 and (b) the tabulated energies \cite[Table~3]{HP}.}\label{fig:mc}
\end{figure}

At $K_0$, Proposition~\ref{prop:window} reduces the guaranteed 34-row
pressure radius from about $0.009902$ to $0.007453$. The green curve extrapolates
the signed rows without simulation inputs. Its largest pressure
discrepancy at 24 points is $6.31\cdot10^{-7}$ using the zero-field
reference and $1.80\cdot10^{-6}$ using the nonzero-field integration path.
These are empirical differences (\appref{app:mc}{Q}). The extrapolated
series has a curvature singularity with exponent $0.12693$ at its
fitted center $K_*\simeq0.22166666$. This exponent belongs to the fit.
\appref{app:scaling}{T} derives both amplitudes and proves that
the fitted profile violates a necessary condition for locally
uniform scaling of the physical rows.

\section{Discussion}
\subsection{Six checks on the partition function per site}\label{sec:checks}
Theorem~\ref{pressure} gives $e^{\Phi(K,0)}$ satisfying the six necessary
conditions of Viswanathan et al.~\cite[Sec.~3]{Viswanathan}.
Write $\boldsymbol K=(K_1,K_2,K_3)$ for directional couplings.
{\small
\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}\setlength{\parsep}{0pt}
\item \textbf{Boundary conditions.} For a vanishing boundary fraction the limit
is independent of shape and boundary weights with subextensive logarithmic cost
(\appref{app:geometry}{M}).
\item \textbf{Planar reduction.} Setting $K_3=0$ separates the layers
and gives Onsager's square-lattice formula
\cite[Eqs.~(105), (108)]{Onsager1944} (\appref{app:geometry}{M}).
\item \textbf{Analyticity.} The pressure and its exponential are analytic in $K$ on $0\le K<K_c$ and $K>K_c$
\cite[Cor.~1.4]{OttHigh}, \cite[Cor.~2.2]{OttLow} (\appref{app:analytic}{O}).
\item \textbf{Temperature series.} The occupation coefficients generate
the high- and low-temperature series to every fixed order. They reproduce all twenty
entries of \cite[Table~1]{Viswanathan} (\appref{app:series}{N}).
\item \textbf{Symmetry and convexity.} Relabeling axes preserves
$e^{\Phi(\boldsymbol K,0)}$. The variance of the bond energy in each
direction of coupling space proves joint convexity (\appref{app:geometry}{M}).
\item \textbf{Partial resummation.} Set $q=\tanh^2 K_1$ and
$t=\tanh^2 K_2=\tanh^2 K_3$. For each integer $r\ge2$ the coefficient
of $t^{2r-1}$ retains a simple pole at every primitive $r$th root of
unity in $q$, even after exponentiation
\cite[Prop.~A.1]{LiI} (\appref{app:analytic}{O}).
\end{enumerate}}
\noindent For $J>0$ the critical temperature is $T_c=J/(k_B K_c)$.
Theorem~\ref{limits} and a site correlation bound $K_c$ from both sides
by Shmalo's tests \cite[Sec.~5]{Shmalo} (\appref{analytic:critical}{O.2}).
\appref{critical}{F} relates site derivatives to the correlation length
and critical exponents.

\subsection{What the integral measures}
Let $A(K)=F^K_{1,1}(1)$ be the area in \eqref{area}. For fixed $J>0$ and
$K\ne K_c$ define the internal energy per spin $e=-\partial_{1/(k_BT)}\Phi(K,0)$
and the heat capacity per spin $c_V=\partial_T e$. Since $\partial_T K=-K/T$,
Theorem~\ref{pressure} gives
\[
 \frac eJ=-\partial_K\Phi(K,0)=-3-A'(K),\qquad
 \frac{c_V}{k_B}=\frac1{k_B}\partial_T e
 =\frac{JK}{k_BT}A''(K)=K^2 A''(K).
\]
The heat capacity measures the curvature of this area. Convexity turns
the pressure bounds at $K$ and $K\pm m^{-4/5}$ into an interval
of width $O(m^{-2/5})$ for the right derivative when
$|K-K_c|=O(m^{-4/5})$. A second difference bounds the curvature
averaged over an interval (\appref{app:thermal}{S}).

\paragraph{Varying the field.}
In \eqref{area}, each doubling of the activity spans the same field
interval. The logarithmic derivative recovers the occupation, while
$F_{2,1}/2$ averages it uniformly. For $0<w<1$,
\begin{equation}\label{euler}
 w\partial_w F_{1,1}(w)=Q_o(w),\qquad
 \frac12F_{2,1}(w)=\frac{1}{w}\int_0^w Q_o(x)\dd x .
\end{equation}
For $a>1$ and $U$ gamma distributed with shape $r$ and rate $a-1$,
$((a-1)/a)^r F_{a,r}(w)=\E[Q_o(we^{-U})]$, where $\E$ denotes
expectation \cite[Sec.~8.23]{DLMF}. For $p>0$, composition adds orders,
$\mathcal K_a^p F_{a,r}=F_{a,r+p}$ (\appref{calculus}{E}).

\paragraph{Counting labelings and admitting calls.}
Delete each bond of a periodic cube of side $L$ independently with
probability $e^{-2K}$, $K\ge0$. For $C_L$ remaining components, counting
isolated sites, $2^{C_L}$ binary labelings agree on all surviving bonds
\cite[thesis, Eq.~(4.10)]{FK}.

Realize Widom's mixture as a loss network \cite[Sec.~1.2]{Kelly1991}.
Each pair of overlapping cells shares a link of capacity one. A call
needs all links of its cell. At $0<x<1$ take independent Poisson
arrivals at rates $xe^{12K}$ and $e^{4K}-1$ for primary and secondary
cells and independent exponential holding times of mean one.
Let $p_K(x)$ be the limiting admission probability for a primary call.
Balancing admissions and departures gives $Q_K(x)=xe^{12K}p_K(x)$.
Substitution in \eqref{zero} gives (\appref{other}{G})
\[
 \Phi(K,0)-3K=F^K_{1,1}(1)
 =\lim_{L\to\infty}\frac{\log\E[2^{C_L}]}{L^3}
 =e^{12K}\int_0^1 p_K(x)\dd x .
\]
Theorem~\ref{sharp} thus bounds mean admission for uniform $x$.
The endpoint gives $m_*(K)=1-2e^{12K}\lim_{x\uparrow1}p_K(x)$.
With different graph weights, \eqref{sum} gives twice the mutual
information for overlapping signals with Gaussian amplitudes and noise
\cite[Eqs.~(23), (25)]{Guo} (\appref{signal}{G.3}).

\section{Conclusions}
For the cubic ferromagnet the area between the magnetization curve
and saturation determines the zero-field pressure through \eqref{area}.
Theorem~\ref{pressure} expresses this area as a Komatu integral of
Widom's primary-cell occupation probability.

The first $N$ occupation coefficients give two pressure bounds,
$L_m$ and $U_m$, with $m=N+1$. The error of $U_m$ approaches
$(\log 2)/m$ as $K\to\infty$ and stays strictly below it at every
finite coupling (Theorem~\ref{sharp}). By \eqref{remainder},
Proposition~\ref{prop:window} and \appref{app:thermal}{S}.1,
\[
 0\le m_*(K)\le \frac{m}{\log 2}\bigl(U_m(K)-L_m(K)\bigr)
 \xrightarrow[m\to\infty]{}m_*(K)
 \qquad\text{uniformly for } K\ge0 .
\]
The common limit of the two bounds determines the free energy.
The rate at which they meet reveals how much magnetization survives
when the field is removed.

{\small\medskip\noindent\textbf{Verification and use of AI.}\quad
Lean~4 verifies \eqref{widom} and \eqref{rhoerror} for $0<w<1$,
the cubic pressure identity, the $0.74881/m$ bound, the upper estimate
in \eqref{cold:interval}, the finite bounds in Appendices~P, R and S,
the magnetization inequality above and Theorem~\ref{limits}.
For the non-strict bound and sharpness in Theorem~\ref{sharp}, the formal
proof assumes the angular and magnetic estimates proved in Appendices~I--K.
Strictness at finite coupling, the asymptotic estimates, the general graph
result and the applications have analytic proofs.
A finite-box check reproduced all 675 entries
through order 25 of Li et al.~\cite[lines 2--676]{LiData}.
OpenAI Codex (GPT-6.3 Astra and GPT-6.2 Sol) assisted with proofs,
checks, code, figures and writing.\par}

\clearpage
\phantomsection
\pdfbookmark[1]{References}{bib}
\begingroup
\fontsize{8}{8.32}\selectfont
\spaceskip=.26em plus .2em minus .085em

\endgroup

\ifdefined\ReadingCopy\else
\clearpage
\appendix
\section{Local coefficients and the infinite-volume limit}\label{disk}

\begin{lemma}\label{lemma:disk}
For \eqref{cut} on a graph of finite vertex degrees, $Q_o$ is analytic
on $|w|<1$ with real Taylor coefficients, $Q_o(0)=0$ and
\[
 \Re(1-2Q_o(w))>0\quad (|w|<1),\qquad
 0<Q_o(x)\le\frac{x}{1+x}\quad (0<x<1).
\]
For each integer $j\ge1$, the weighted ball of radius $j$ about $o$
determines $a_j$. This ball is the induced graph on the sites within
$j$ steps of $o$, with their edge factors.

If a sequence of finite graphs eventually agrees with the given graph
on each fixed weighted ball, the occupation probabilities converge
locally uniformly in the disk. For $a,r>0$ the transforms converge
on $0\le w\le1$ and are continuous there.
\end{lemma}

\begin{proof}
First take $G$ finite. Discard loops and multiply the factors on
parallel edges, preserving every cut weight. With complex activities
$\boldsymbol z=(z_i)_{i\in V}$ replace $w^{|S|}$ by $\prod_{i\in S}z_i$
in $Z$ to obtain $Z(\boldsymbol z)$ \cite[p.~418, Eq.~(58)]{LeeYang1952}.
It is nonzero if every $|z_i|<1$ by
\cite[Thm.~9(c)$\Rightarrow$(b)]{Ruelle2010}. In Ruelle's notation
take $\beta=1$, zero one-site and constant terms, and pair weights
$-\log d_e\ge0$ on edges and zero elsewhere.

For $|w|<1$, setting $z_i=w$ for $i\ne o$ gives a polynomial
$A(w)+z_oB(w)$. Taking $z_o=0$ gives $A(w)\ne0$. If $B(w)\ne0$,
the root $-A(w)/B(w)$ has modulus at least one.
Thus $|B(w)/A(w)|\le1$ in either case. The occupation odds
$D(w)=Q_o(w)/(1-Q_o(w))$ satisfy
\begin{align*}
 D(w)&=\frac{wB(w)}{A(w)},\qquad |D(w)|\le |w|<1,\\
 \Re(1-2Q_o(w))
 &=\Re\frac{1-D(w)}{1+D(w)}\\
 &=\frac{1-|D(w)|^2}{|1+D(w)|^2}>0 .
\end{align*}
Both $D$ and $Q_o=D/(1+D)$ are analytic with real Taylor coefficients.

For each site $i$ and edge $e=ij$, put
$\lambda_i=\prod_{e\ni i}d_e$ and $q_{ij}=d_e^{-2}$.
Each internal edge contributes $d_e^2$ to the site factors, so
\[
 W_w(S)=w^{|S|}\prod_{i\in S}\lambda_i
                 \prod_{\substack{ij\in E\\i,j\in S}}q_{ij}.
\]
Adding $o$ to each set omitting it gives, for $0<x<1$,
\begin{align*}
 D(x)
 &=\frac{\sum_{S\subseteq V\setminus\{o\}}W_x(S)\,
              x\lambda_o\prod_{i\in S,\,io\in E}q_{io}}
          {\sum_{S\subseteq V\setminus\{o\}}W_x(S)}\\
 &\ge x\lambda_o>0\qquad(q_{io}\ge1).
\end{align*}
Thus $0<Q_o(x)\le x/(1+x)$ by monotonicity of $s/(1+s)$ for $s\ge0$.

For locality we use Hou's argument \cite[proof of Lemma~2.1]{Hou}.
Let $T$ be the sites whose variables occur in a monomial of the
formal series $\log Z(\boldsymbol z)$. Setting the other variables
to zero preserves its coefficient and factors $Z$ over the components
of $T$ by the site and edge formula above. The logarithm is then a
sum over components, so $T$ must be connected. Since
\[
 Q_o(w)=\left.z_o\partial_{z_o}\log Z(\boldsymbol z)\right|_{z_i=w\ (i\in V)},
\]
only supports containing $o$ remain. In total degree $j$ each has at
most $j$ sites, all within $j-1$ steps of $o$. The radius-$j$ ball
therefore contains every edge needed for their site factors.

For two finite graphs agreeing on that ball, the odds $D,\widetilde D$
also agree through degree $j$, since $D=\sum_{k\ge1}Q_o^k$ formally.
Their difference divided by $w^{j+1}$ extends analytically across zero.
For $0<|w|<s<1$ the maximum principle \cite[Cor.~1.11]{ABR} gives
\begin{align*}
 \frac{|D(w)-\widetilde D(w)|}{|w|^{j+1}}
 &\le \max_{|z|=s}\frac{|D(z)|+|\widetilde D(z)|}{s^{j+1}}\\
 &\le 2s^{-j}\ \longrightarrow\ 2\qquad(s\uparrow1).
\end{align*}
Thus $|D(w)-\widetilde D(w)|\le2|w|^{j+1}$, so the odds converge
locally uniformly to an analytic limit. It satisfies $|D(w)|\le|w|$
and $D(x)\ge x\lambda_o$, since the radius-one ball fixes $\lambda_o$.
Hence $D/(1+D)$ converges locally uniformly with the claimed bounds.
Every exhaustion by finite induced subgraphs eventually contains each
fixed ball.

Finally $0\le Q_o(wt)\le t$ for $0\le w\le1$, $0<t<1$.
In \eqref{definition} the resulting majorant has integral one by
the monomial calculation \eqref{series} with $j=1$.
Dominated convergence \cite[Thm.~3.31]{AxlerMIRA} gives continuity
and convergence even at $w=1$, which uses only $Q_o(t)$ for $t<1$.
\end{proof}

\paragraph{Cubic coefficients.}
Fix an integer $j\ge1$. On a periodic cube of side $L>2j+1$, reduction
modulo $L$ preserves the radius-$j$ ball since each coordinate
difference there has modulus at most $2j<L-1$. Lemma~\ref{lemma:disk}
therefore gives the lattice coefficients through degree $j$.
For $y=e^{-4K}$, $K\ge0$, the six neighbors give $\lambda_i=y^3$
and $q_{ij}=1/y$, as in \cite[Sec.~3.1]{Hou}. With $e(S)$ internal bonds,
\[
 W_w(S)=w^{|S|}y^{3|S|-e(S)},\qquad 0\le e(S)\le 3|S|.
\]
Thus $[w^k]Z$ and $[w^k](ZQ_o)$ have degree at most $3k$ in $y$
for every integer $k\ge0$. Since $Z(0)=1$ and $Q_o(0)=0$,
\[
 a_j=[w^j](ZQ_o)-\sum_{k=1}^{j-1}([w^k]Z)\,a_{j-k}.
\]
Induction gives $\deg_y a_j\le3j$, since each product has degree
at most $3k+3(j-k)=3j$. In particular $a_1=y^3$. For $j=2$,
six of the $|V|-1$ partners of $o$ share a bond with it, so
\begin{align*}
 a_2&=[w^2](ZQ_o)-([w]Z)\,a_1\\
    &=6y^5+(|V|-7)y^6-|V|y^3 y^3\\
    &=6y^5-7y^6 .
\end{align*}

\paragraph{Deterministic computation at positive field.}
Fix $0<w<1$ and $0<\varepsilon<1$ and take $N$ as in
Section~\ref{results}. On the periodic cube with $n=(2N+3)^3$ sites,
the partition polynomial in \eqref{cut} has edge parameter
$\beta=e^{-2K}$ in \cite[Sec.~3, Eq.~(7)]{LSS}. All hyperedges have size
two and the degree is six. With $C=1/(-\log w)$,
\[
 N<\frac{\log(2/\varepsilon)}{-\log w}\le C\log(n/\varepsilon).
\]
Theorem~3.1 of \cite{LSS} therefore computes $[x^j]Z(x)$ for $1\le j\le N$
in time polynomial in $n/\varepsilon$. By transitivity and \eqref{sum},
\begin{align*}
 Z(x)Q_o(x)&=\frac{x}{n}Z'(x),\\
 [x^j](ZQ_o)&=\frac{j}{n}[x^j]Z .
\end{align*}
The preceding recurrence costs $O(N^2)$ further arithmetic operations.
Lemma~\ref{lemma:disk} gives the same rows on the infinite lattice.
Since $n=O_w((1+\log(1/\varepsilon))^3)$, evaluating \eqref{rule} to the
accuracy in \eqref{rhoerror} takes polynomial time in $1/\varepsilon$
in this arithmetic model. The dependence on $w$ precludes a uniform
conclusion at $w=1$.

\section{A sharper endpoint bound}\label{constant}

\paragraph{A second measure.}
For $F=F_{1,1}$ assume $\Re F(z)\le F(1)$ on $|z|<1$ as in
Theorem~\ref{error}. Then $F(1)-F(z)$ has nonnegative real part
and, by \eqref{series}, real Taylor coefficients $-a_j/j$ for $j\ge1$.
The Poisson representation \cite[Cor.~6.15]{ABR} and
\eqref{eq:poissonmoments} give a positive measure $\rho$ with
\[
 \int\dd\rho=F(1),\qquad
 2\int\cos(j\theta)\dd\rho(\theta)=-a_j/j\quad(j\ge1).
\]

For $0<x<1$ the kernel $2\mathcal P_x(\theta)/(1-x)$ equals
$2(1+x)/((1-x)^2+4x\sin^2(\theta/2))$. Its limit as $x\uparrow1$
is $1/\sin^2(\theta/2)$, infinite at zero.
Fatou's lemma \cite[Sec.~3A, Ex.~17(b)]{AxlerMIRA} for these nonnegative kernels and
Lemma~\ref{lemma:disk} give
\begin{equation}\label{alg:mass}
 \begin{aligned}
 \int\frac{\dd\rho(\theta)}{\sin^2(\theta/2)}
 &\le\liminf_{x\uparrow1}\int\frac{2\mathcal P_x(\theta)}{1-x}\dd\rho(\theta)\\
 &=\liminf_{x\uparrow1}\frac{2(F(1)-F(x))}{1-x}\\
 &=\liminf_{x\uparrow1}\frac2{1-x}\int_x^1\frac{Q_o(t)}{t}\dd t\\
 &\le\lim_{x\uparrow1}\frac2{1-x}\int_x^1\frac{\dd t}{1+x}\\
 &=\lim_{x\uparrow1}\frac2{1+x}=1.
 \end{aligned}
\end{equation}
Thus $\rho$ has no atom at zero. The same proof applies to site
averages and their limits since they preserve $Q_o(t)/t\le1/(1+t)$.

\paragraph{The endpoint error.}
For $0<x<1$ write $H_N(x)/x=g_0(x)+\sum_{j=1}^{m-1}a_jg_j(x)$
as in \eqref{rule}, with
\begin{equation}\label{alg:weights}
 g_0(x)=\frac{x^{m-1}}{1+x^m},\qquad
 g_j(x)=\frac{x^{j-1}-x^{2m-j-1}}{(1+x^m)^2}
       \quad(1\le j<m).
\end{equation}
Put $u_0=1$, $u_m=0$ and $u_j=j\int_0^1g_j(x)\dd x$ for $1\le j<m$.
Define the trigonometric polynomial
$W_m(\theta)=1+2\sum_{j=1}^{m-1}u_j\cos(j\theta)$.
Since $\int_0^1g_0(x)\dd x=[\log(1+x^m)/m]_0^1=(\log2)/m$,
\begin{equation}\label{alg:wave}
 \begin{aligned}
 P_{N;1,1}(1)-F(1)
 &=\int_0^1\frac{H_N(x)}x\dd x-F(1)\\
 &=\frac{\log2}{m}+\sum_{j=1}^{m-1}\frac{a_j}{j}u_j-F(1)\\
 &=\frac{\log2}{m}-\int W_m(\theta)\dd\rho(\theta).
 \end{aligned}
\end{equation}
We bound $\sin^2(\theta/2)W_m(\theta)$ from below to use \eqref{alg:mass}.

\paragraph{Differences of the coefficients.}
For $1\le j<m$ differentiation gives
\[
 \frac{\dd}{\dd x}\frac{x^j+x^{2m-j}}{(1+x^m)^2}
 =jg_j(x)+2m x^{m-1}\frac{x^{m-j}-x^j}{(1+x^m)^3}.
\]
Thus, with $v=x^m$,
\begin{equation}\label{alg:u}
\begin{aligned}
 u_j
 &=\left[\frac{x^j+x^{2m-j}}{(1+x^m)^2}\right]_0^1
   +2\int_0^1\frac{x^j-x^{m-j}}{(1+x^m)^3}m x^{m-1}\dd x\\
 &=\frac12+2\int_0^1\frac{v^{j/m}-v^{1-j/m}}{(1+v)^3}\dd v .
\end{aligned}
\end{equation}
Let $u(t)$ denote the last expression with $j/m$ replaced by
$t\in[0,1]$. Then $u(1-t)=1-u(t)$ and
$u(0)=\frac12+2[v/(1+v)^2]_0^1=1$.
Hence $u_j=u(j/m)$ also for $j=0,m$. The integrand and its first
three derivatives in $t$ are bounded in modulus by
$4(1+|\log v|^3)$, integrable on $(0,1)$. Differentiation gives
\[
 -u^{(k)}(t)=2\int_0^1(-\log v)^k
                \frac{v^t+v^{1-t}}{(1+v)^3}\dd v>0
                \qquad(k=1,3).
\]
Thus $-u'$ is positive, convex and symmetric about $1/2$.
For integers $1\le j\le m$ form the averages
\[
 \delta_j=m(u_{j-1}-u_j)
         =\int_0^1 -u'\big((j-1+v)/m\big)\dd v .
\]
They form a convex sequence by convexity of the integrand in $j$,
and $\delta_{m+1-j}=\delta_j$ by $v\mapsto1-v$. For $1\le j<m/2$,
$j+1$ lies between $j$ and $m+1-j$, so $\delta_{j+1}\le\delta_j$.
Set $A=\delta_1=\delta_m$, $B=\delta_{\lceil m/2\rceil}=\min_j\delta_j$
and $\Delta_j=\delta_j-\delta_{j+1}$ for $1\le j<m$. Then
\[
 \Delta_{m-j}=-\Delta_j,\qquad
 \sum_{1\le j<m/2}\Delta_j
 =\delta_1-\delta_{\lceil m/2\rceil}=A-B .
\]
These identities include the empty sums at $m=1,2$.

For $m=3$, $-u'''(t)>0$ makes $-u'$ strictly convex. Thus
$\delta_2<(\delta_1+\delta_3)/2=A$. Since $2A+\delta_2=3$,
we have $A>1$. Using $u_2=1-u_1=A/3$ gives
\begin{align*}
 W_3(2\pi/3)&=1-u_1-u_2=0,\\
 W_3'(2\pi/3)&=\sqrt3(2u_2-u_1)=\sqrt3(A-1)>0 .
\end{align*}
Hence $W_3$ takes both signs.

\paragraph{A lower bound for the polynomial.}
Using $2\cos\theta\cos(j\theta)=\cos((j-1)\theta)+\cos((j+1)\theta)$
and $u_m=0$ gives
\begin{align*}
 m\sin^2(\theta/2) W_m(\theta)
 &=\tfrac m2(1-\cos\theta)W_m(\theta)\\
 &=\tfrac m2\bigg(u_0-u_1-u_{m-1}\cos(m\theta)\\
 &\hspace{20mm}+\sum_{j=1}^{m-1}(2u_j-u_{j-1}-u_{j+1})\cos(j\theta)\bigg)\\
 &=A\sin^2(m\theta/2)-\tfrac12\sum_{j=1}^{m-1}\Delta_j\cos(j\theta).
\end{align*}
Pairing $j$ with $m-j$ and using $\Delta_j\ge0$ for $j<m/2$ gives
\begin{align*}
 \frac12\sum_{j=1}^{m-1}\Delta_j\cos(j\theta)
 &=\frac12\sum_{1\le j<m/2}\Delta_j
          \big(\cos(j\theta)-\cos((m-j)\theta)\big)\\
 &=\sin(m\theta/2)\sum_{1\le j<m/2}\Delta_j\sin((m/2-j)\theta)\\
 &\le(A-B)|\sin(m\theta/2)|.
\end{align*}
Since $A>0$, completing the square yields
\begin{equation}\label{alg:lower}
 \begin{aligned}
 m\sin^2(\theta/2)W_m(\theta)
 &\ge A\sin^2(m\theta/2)-(A-B)|\sin(m\theta/2)|\\
 &=A\left(|\sin(m\theta/2)|-\frac{A-B}{2A}\right)^2-\frac{(A-B)^2}{4A}\\
 &\ge-\frac{(A-B)^2}{4A}.
 \end{aligned}
\end{equation}

\paragraph{Numerical bounds.}
The maximum of $-u'$ occurs at the endpoints and its minimum at
$1/2$ by convexity and symmetry. Integrating by parts gives
\begin{align*}
 A&\le-u'(0)\\
  &=2\int_0^1\frac{-\log v}{(1+v)^2}\dd v\\
  &=2\left[\frac{-v\log v}{1+v}\right]_0^1
     +2\int_0^1\frac{\dd v}{1+v}=2\log2 .
\end{align*}
To evaluate $-u'(1/2)$, substitute $v=t^2$ and use
\[
 \frac{16t^2}{(1+t^2)^3}
 =\frac2{1+t^2}-2\frac{\dd}{\dd t}\frac{t(1-t^2)}{(1+t^2)^2}.
\]
The boundary term vanishes since $t\log t\to0$ at zero. Thus
\begin{align*}
 B&\ge-u'(1/2)\\
  &=4\int_0^1\frac{\sqrt v\,(-\log v)}{(1+v)^3}\dd v\\
  &=16\int_0^1\frac{t^2(-\log t)}{(1+t^2)^3}\dd t\\
  &=2\int_0^1\frac{-\log t}{1+t^2}\dd t
       -2\int_0^1\frac{1-t^2}{(1+t^2)^2}\dd t\\
  &=2\int_0^1\frac{-\log t}{1+t^2}\dd t-2\left[\frac{t}{1+t^2}\right]_0^1 .
\end{align*}
For $0<t<1$, the remainder after six terms of the geometric expansion
is $t^{12}/(1+t^2)>t^{12}/2$. Since
$\int_0^1 t^p(-\log t)\dd t=1/(p+1)^2$ by \eqref{series} with
$a=1$, $r=2$, $j=p+1$ for integers $p\ge0$, we obtain
\begin{align*}
 \int_0^1\frac{-\log t}{1+t^2}\dd t
 &>\sum_{k=0}^5\frac{(-1)^k}{(2k+1)^2}+\frac1{2\cdot13^2}\\
 &=\frac{3715277537}{4058104050}>0.9155 .
\end{align*}
Hence $B>2(0.9155)-1=0.831$. On $0\le t\le1/3$ the geometric
remainder $t^{10}/(1-t^2)$ is at most $9t^{10}/8$. Therefore
\begin{equation}\label{alg:log}
 \begin{aligned}
 \log 2
 &=\left[\log\frac{1+t}{1-t}\right]_0^{1/3}\\
 &=2\int_0^{1/3}\left(\sum_{k=0}^4t^{2k}+\frac{t^{10}}{1-t^2}\right)\dd t\\
 &\le2\sum_{k=0}^4\frac{1}{(2k+1)3^{2k+1}}+\frac{9}{4\cdot11\cdot3^{11}}\\
 &=\frac{189094979}{272806380}<0.69315 .
 \end{aligned}
\end{equation}

Since $0.831<B\le A<1.3863$, we have
$0\le1-B/A<1-0.831/1.3863$.
Combining \eqref{alg:wave}, \eqref{alg:lower} and \eqref{alg:mass},
we conclude that
\begin{equation}\label{alg:constant}
 \begin{aligned}
 m\big(P_{N;1,1}(1)-F(1)\big)
 &=\log2-m\int W_m(\theta)\dd\rho(\theta)\\
 &\le\log2+\frac{(A-B)^2}{4A}
             \int\frac{\dd\rho(\theta)}{\sin^2(\theta/2)}\\
 &\le\log2+\frac A4(1-B/A)^2\\
 &<0.69315+\frac{1.3863}{4}(1-0.831/1.3863)^2\\
 &=\frac{138400449}{184840000}<0.74881 .
 \end{aligned}
\end{equation}
This proves the endpoint refinement in Theorem~\ref{error}.

\section{Which pressure estimates coincide?}\label{direct}
\subsection{The common integral and the finite rule}

Fix $K\ge0$. In the field integral of Shmalo \cite[Eq.~(4)]{Shmalo}
and Titov \cite[Eq.~(6)]{Titov}, set $x=e^{-2h}$, so that
$\dd h=-\dd x/(2x)$. Using \eqref{eq:spindensity}, we obtain
\begin{align*}
 \Phi(K,0)-3K
 &=\int_0^\infty(1-m_K(h))\dd h\\
 &=\int_0^\infty 2Q_K(e^{-2h})\dd h\\
 &=\int_0^1 Q_K(x)\frac{\dd x}{x}
 =F^K_{1,1}(1).
\end{align*}

The finite rules use the same coefficients. For $j\ge1$ take a
periodic cube of side $L>2j+1$. By Lemma~\ref{lemma:disk},
translation invariance, \eqref{sum} and \eqref{euler},
\begin{align*}
 a_j&=[w^j]Q_o(w)\\
    &=[w^j]\frac{w}{|V|}\frac{Z'(w)}{Z(w)}\\
    &=\frac{j}{|V|}[w^j]\log Z(w).
\end{align*}
Thus the cosine moments in \cite[Sec.~4.1]{Shmalo} and
\cite[Eq.~(5)]{Titov} are $-a_j$, as in \eqref{poisson}.
These moments determine the even probability measure $\nu_K$
by uniqueness in the Poisson representation
(Appendix~\ref{details:sign}).

Shmalo's undamped rule \cite[Secs.~4.2 and 4.4]{Shmalo} uses
$1+T_m$, where the Chebyshev polynomial
$T_m$ satisfies $T_m(\cos\theta)=\cos(m\theta)$ and hence
$T_m(\cosh(2h))=\cosh(2mh)$ by taking $\theta=2ih$.
By Theorem~\ref{pressure}, the definition of $U_m$ in
Theorem~\ref{sharp} and \eqref{sign},
\begin{align*}
 U_m(K)-\Phi(K,0)
 &=\int_0^1 (H_N^K(x)-Q_K(x))\frac{\dd x}{x}\\
 &=\int_0^\infty\!\int\mathcal P_{e^{-2h}}(\theta)
    \frac{2e^{-2mh}(1+\cos(m\theta))}{(1+e^{-2mh})^2}
       \dd\nu_K(\theta)\dd h\\
 &=\int_0^\infty\!\int
   \frac{\sinh(2h)}{\cosh(2h)-\cos\theta}
   \frac{1+T_m(\cos\theta)}{1+T_m(\cosh(2h))}
       \dd\nu_K(\theta)\dd h .
\end{align*}
The last line is Shmalo's error \cite[Eq.~(5)]{Shmalo}.

For Titov's upper estimate $U_m^{(1)}$ take $c=1$ in
\cite[Thm.~2, Eq.~(1)]{Titov}. Then
$\tfrac12\log(2+2c)=\log 2$ and $1+2cx^m+x^{2m}=(1+x^m)^2$.
With the functions $g_j$ from \eqref{alg:weights},
\begin{align*}
 U_m^{(1)}
 &=3K+\frac{\log 2}{m}-\sum_{j=1}^{m-1}(-a_j)\int_0^1 g_j(x)\dd x\\
 &=3K+\int_0^1\left(g_0(x)+\sum_{j=1}^{m-1}a_j g_j(x)\right)\dd x\\
 &=3K+P^K_{N;1,1}(1)=U_m(K).
\end{align*}
Hou's quadrature \cite[Eq.~(2.5) and Prop.~2.3]{Hou} gives the
same first line at zero field with $L=m$ in his notation. His
coefficient is $a_j$ and his coupling sum per site is $3K$.
Periodic cubes have degree six, one coupling and eventually the
same ball at every site for each fixed radius, as required in
\cite[Prop.~2.2]{Hou}.

Bruneton \cite[Sec.~1 and Thm.~2]{Bruneton} treats analytic
functions $F$ on the unit disk with $F(0)=0$ for which
$1-2zF'(z)$ has nonnegative real part in the disk and takes values
in $[0,1]$ on $(0,1)$. With $a_j=j[z^j]F(z)$ for $1\le j<m$
and $F(1)$ the radial limit, his estimate is
\[
 0\le P_{N;1,1}(1)-F(1)\le 0.963/m .
\]
For $F=F^K_{1,1}$, the identity $zF'(z)=Q_K(z)$ in \eqref{euler}
extends throughout the disk by analyticity. Lemma~\ref{lemma:disk}
therefore gives both magnetization bounds. The bound $0.74881/m$
in Theorem~\ref{error} uses the additional inequality
$\Re F(z)\le F(1)$.

\paragraph{The pointwise majorant.}
For each angle $\theta$ and $0<x<1$,
\begin{equation}\label{direct:log}
 \begin{aligned}
 \frac{\partial}{\partial x}\log|1-xe^{i\theta}|
 &=\frac{x-\cos\theta}{1-2x\cos\theta+x^2}\\
 &=\frac{1-\mathcal P_x(\theta)}{2x}.
 \end{aligned}
\end{equation}
Before averaging in $\theta$, the finite sum in
Appendix~\ref{details:sign} gives
\[
 g_0(x)-\sum_{j=1}^{m-1}g_j(x)\cos(j\theta)
 -\frac{1-\mathcal P_x(\theta)}{2x}
 =\frac{x^{m-1}(1+\cos(m\theta))}{(1+x^m)^2}
     \mathcal P_x(\theta)\ge0 .
\]
Integrating from zero to one gives
\[
 \log|1-e^{i\theta}|
 \le\frac{\log 2}{m}
    -\sum_{j=1}^{m-1}\cos(j\theta)\int_0^1 g_j(x)\dd x ,
\]
where $\log 0=-\infty$. The right side has degree at most $N$
and mean $(\log 2)/m$ under $\dd\theta/(2\pi)$ on $[0,2\pi]$,
since every nonconstant cosine has mean zero. With argument
$\theta/(2\pi)$, this is the unique majorant of least mean
in that degree range by Carneiro and Vaaler
\cite[Thm.~1.5]{CarneiroVaaler2010}.

\subsection{The positive moment series}\label{direct:moments}

Write $X(\theta)=\cos^2(\theta/2)$. The moments $\mu_j$ of
Section~\ref{sec:counts} are twice those of Moussa
\cite[Eqs.~(15)--(17), (29)--(32)]{Moussa}, who integrates over
a semicircle of mass $1/2$ and gives endpoint atoms half weight.
For each integer $j\ge1$ the binomial theorem gives
\begin{align*}
 4^j X(\theta)^j
 &=e^{-ij\theta}(1+e^{i\theta})^{2j}\\
 &=\sum_{k=-j}^j\binom{2j}{j+k}e^{ik\theta}\\
 &=\binom{2j}{j}+2\sum_{k=1}^j\binom{2j}{j-k}\cos(k\theta).
\end{align*}
Integration using \eqref{poisson} gives the relation in
\eqref{triangular}, in agreement with \cite[Eq.~(38)]{Moussa}.
The coefficient of $a_j$ in $4^j\mu_j$ is $-2$, so the relation determines $a_j$
from $\mu_j$ and $a_1,\ldots,a_{j-1}$. On periodic cubes the same
calculation identifies $\mu_j$ with the stabilized moment of
Li et al.~\cite[Eqs.~(5.7), (5.19)]{Li2026}.

For this moment expansion put $u=4w/(1+w)^2$ for $0<w<1$.
Then $|1-we^{i\theta}|^2=(1+w)^2(1-uX(\theta))$.
By \eqref{direct:log}, the integrand below has modulus at most
$(1+w)/(1-w)^2$ for $0<x\le w$. Thus Fubini's theorem
\cite[Thm.~5.32]{AxlerMIRA} applies to the two finite measures.
Using \eqref{poisson} and \eqref{direct:log} gives
\begin{align*}
 F^K_{1,1}(w)
 &=\int\int_0^w\frac{1-\mathcal P_x(\theta)}{2x}
                  \dd x\dd\nu_K(\theta)\\
 &=\int\log|1-we^{i\theta}|\dd\nu_K(\theta)\\
 &=\log(1+w)+\tfrac12\int\log(1-uX(\theta))\dd\nu_K(\theta)\\
 &=\log(1+w)-\sum_{j\ge1}\frac{\mu_j u^j}{2j}.
\end{align*}
The logarithm series converges uniformly
since $0\le uX(\theta)\le u<1$. As $w\uparrow1$,
$1-u=((1-w)/(1+w))^2\downarrow0$. Lemma~\ref{lemma:disk}
gives continuity of $F^K_{1,1}$ at one. Thus monotone convergence
\cite[Thm.~3.11]{AxlerMIRA} in the sum and Theorem~\ref{pressure}
yield the series of
Li et al.~\cite[Eq.~(5.20) and Thm.~5.3]{Li2026} and its tail,
\begin{equation}\label{direct:tail}
 \begin{aligned}
 \Phi(K,0)&=3K+\log 2-\sum_{j\ge1}\frac{\mu_j}{2j},\\
 D_n-\Phi(K,0)&=\sum_{j>n}\frac{\mu_j}{2j}\qquad(n\ge0).
 \end{aligned}
\end{equation}

\subsection{The worst error of direct truncation}

\begin{proof}[Proof of Proposition~\ref{cost}]
Hou \cite[Lemma~2.1, Eq.~(2.4) and Appendix~A.2]{Hou} proves
$\mu_j\le\beta_j$ and bounds the tail by comparing two independent
copies of the spins. Hou inducts on the degree in $u$. We adapt
the comparison by induction on the number of bonds, then show
that the bound is sharp as $K\to\infty$.

\paragraph{One site.}
Take a finite graph without loops, with couplings
$K_e=-\tfrac12\log d_e\ge0$ and common field $h>0$.
Let $\langle\cdot\rangle$ denote expectation for the spin
distribution in \eqref{cut} or for independent copies of it.
With $w=e^{-2h}$ and $u$ as above,
\[
 \tau=\tanh h=\frac{1-w}{1+w}=\sqrt{1-u}.
\]
All Taylor expansions below are at $u=0$. Finite spin expectations
are analytic there because $w=(1-\tau)/(1+\tau)$ is analytic,
$w=0$ at $u=0$ and $Z(0)=1$. For each $i\in V$ use the measure
$\nu_i$ of \eqref{poisson} at site $i$. The normalized mean
$J_i(u)=\langle\sigma_i\rangle/\tau$ has nonnegative coefficients,
since
\begin{align*}
 J_i(u)
 &=\int\frac{(1-w^2)/\tau}{(1+w)^2-4wX(\theta)}\dd\nu_i(\theta)\\
 &=\int\frac{\dd\nu_i(\theta)}{1-uX(\theta)}\\
 &=\sum_{j\ge0}u^j\int X(\theta)^j\dd\nu_i(\theta).
\end{align*}
Here $(1-w^2)/\tau=(1+w)^2$ and the geometric series converges
uniformly in $\theta$ for $|u|<1$.

\paragraph{Two copies.}
For independent copies $\sigma,\sigma'$ use the variables of Lebowitz
\cite[Sec.~2, after Eq.~(2.1)]{Lebowitz1974},
$\sigma_i^\pm=(\sigma_i\pm\sigma'_i)/2$ for $i\in V$. For every site $o$ and
every finite list $I$ of sites, repetitions allowed, we claim that
both expectations
\begin{equation}\label{direct:copies}
 \left\langle\prod_{i\in I}\sigma_i^-\right\rangle,\qquad
 \frac1\tau\left\langle\sigma_o^+\prod_{i\in I}\sigma_i^-\right\rangle
\end{equation}
have nonnegative Taylor coefficients. The empty list gives $1$
and $J_o(u)$. At an isolated site $i$, odd powers of $\sigma_i^-$
have mean zero by exchange of the copies. For integers $b\ge1$,
\begin{align*}
 \langle(\sigma_i^-)^{2b}\rangle
 &=\Pr(\sigma_i\ne\sigma_i')\\
 &=2\frac{1+\tau}{2}\frac{1-\tau}{2}=\frac u2 .
\end{align*}
If all listed sites are isolated, independence gives the first
expectation as a product of these moments. The second equals the
first times $J_o(u)$ if $o$ is outside the list and vanishes
otherwise because $\sigma_o^+\sigma_o^-=0$.
This covers every list on a graph without bonds.

Otherwise delete a bond $pq$ with $p$ in the list and assume the
claim on graphs with fewer bonds. Use a subscript $0$ for the
graph after deletion. Put $\Delta(u)=1-\langle\sigma_p\sigma_q\rangle_0$.
We have $\Delta(0)=0$ because at $w=0$ all spins are positive.
Differentiating a normalized spin weight in $h$ multiplies it by
$\sum_{i\in V}(\sigma_i-\langle\sigma_i\rangle_0)$.
Since $\partial_h\tau=u$ and $\partial_h u=-2u\tau$,
independence of the copies gives
\begin{align*}
 u\Delta'(u)
 &=\frac1{2\tau}\partial_h\langle\sigma_p\sigma_q\rangle_0\\
 &=\frac1{2\tau}\sum_{i\in V}
  \big(\langle\sigma_p\sigma_q\sigma_i\rangle_0
    -\langle\sigma_p\sigma_q\rangle_0\langle\sigma_i\rangle_0\big)\\
 &=\frac1{4\tau}\sum_{i\in V}
  \langle(\sigma_p\sigma_q-\sigma_p'\sigma_q')
                    (\sigma_i-\sigma_i')\rangle_0\\
 &=\frac1\tau\sum_{i\in V}
  \langle(\sigma_p^+\sigma_q^-+\sigma_p^-\sigma_q^+)\sigma_i^-\rangle_0 .
\end{align*}
Expanding the parentheses gives terms of the second form in
\eqref{direct:copies} with $o=p$ or $o=q$. By induction
$j[u^j]\Delta(u)\ge0$ for $j\ge1$.

Restore the bond with coupling $k=K_{pq}$. Since the spins at
$p,q$ disagree with probability $\Delta/2$ before restoration,
\begin{align*}
 \langle e^{k\sigma_p\sigma_q}\rangle_0
 &=e^k(1-\Delta/2)+e^{-k}\Delta/2\\
 &=e^k\left(1-\tfrac12(1-e^{-2k})\Delta\right),\\
 \langle e^{k\sigma_p\sigma_q}\rangle_0^{-2}
 &=e^{-2k}\sum_{\ell\ge0}(\ell+1)
        \left(\tfrac12(1-e^{-2k})\Delta\right)^\ell .
\end{align*}
This last series has nonnegative coefficients because $k\ge0$
and $\Delta$ has nonnegative coefficients and zero constant term.

Let $Y$ denote either product in \eqref{direct:copies}, including
$1/\tau$ in the second. Put $v=\sigma_p^-\sigma_q^-$.
Since $p$ occurs in $I$, we have $Y\sigma_p^+=0$. For
$v\in\{-1,0,1\}$ we have
$e^{2kv}=1+v\sinh(2k)+v^2(\cosh(2k)-1)$. Thus
\begin{align*}
 \langle Y\rangle
 &=\frac{\langle Y e^{k(\sigma_p\sigma_q+\sigma_p'\sigma_q')}\rangle_0}
          {\langle e^{k\sigma_p\sigma_q}\rangle_0^2}\\
 &=\frac{\langle Y e^{2k(\sigma_p^+\sigma_q^++v)}\rangle_0}
          {\langle e^{k\sigma_p\sigma_q}\rangle_0^2}\\
 &=\frac{\langle Y e^{2kv}\rangle_0}{\langle e^{k\sigma_p\sigma_q}\rangle_0^2}\\
 &=\frac{\langle Y\rangle_0+\sinh(2k)\langle Yv\rangle_0
        +(\cosh(2k)-1)\langle Yv^2\rangle_0}
          {\langle e^{k\sigma_p\sigma_q}\rangle_0^2}.
\end{align*}
Multiplication by $v$ or $v^2$ appends the pair $p,q$ once or
twice to $I$. The induction hypothesis applies to all three
expectations, and both hyperbolic factors are nonnegative.
This proves the claim.

\paragraph{Coefficient comparison.}
For one spin, differentiation of the normalized weights and
the product rule give two expressions for the same derivative,
\begin{align*}
 \partial_h\langle\sigma_o\rangle
 &=\sum_{i\in V}\big(\langle\sigma_o\sigma_i\rangle
                    -\langle\sigma_o\rangle\langle\sigma_i\rangle\big)\\
 &=2\sum_{i\in V}\langle\sigma_o^-\sigma_i^-\rangle,\\
 \partial_h\langle\sigma_o\rangle
 &=\partial_h(\tau J_o(u))\\
 &=uJ_o(u)+\tau J_o'(u)(-2u\tau)\\
 &=uJ_o(u)-2u(1-u)J_o'(u).
\end{align*}
Fix $j\ge1$. On a periodic cube of side $L>2j+1$, the coefficients
of $J_o$ through degree $j$ are the cubic moments by the binomial
identity and Lemma~\ref{lemma:disk}. By \eqref{direct:copies},
\begin{align*}
 0&\le [u^j]\big(uJ_o(u)-2u(1-u)J_o'(u)\big)\\
  &=\mu_{j-1}-2j\mu_j+2(j-1)\mu_{j-1}\\
  &=(2j-1)\mu_{j-1}-2j\mu_j .
\end{align*}
By the definition in Proposition~\ref{cost},
\[
 \frac{\beta_j}{\beta_{j-1}}
 =\frac{(2j)(2j-1)}{4j^2}=\frac{2j-1}{2j}.
\]
Thus $\mu_j/\beta_j\le\mu_{j-1}/\beta_{j-1}$, and
$0\le\mu_j\le\beta_j$ because $\mu_0=\beta_0=1$.

\paragraph{Sharpness.}
We use the low-temperature limit of
Li et al.~\cite[Appendix~C.2, Eq.~(C.5)]{Li2026}. For $0<x<1$,
the coefficient of $x^j$ in the binomial series of $(1-x)^{-1/2}$
is $\beta_j$ by \cite[Eq.~(4.6.7)]{DLMF} and the recurrence above.
Integrating by monotone convergence and substituting
$t=\sqrt{1-x}$ gives
\begin{align*}
 \sum_{j\ge1}\frac{\beta_j}{2j}
 &=\int_0^1\frac{(1-x)^{-1/2}-1}{2x}\dd x\\
 &=\int_0^1\frac{1-t}{1-t^2}\dd t\\
 &=\int_0^1\frac{\dd t}{1+t}=\log 2 .
\end{align*}
For fixed $j\ge1$ take the same periodic cube as above.
Every nonempty set of at most $j$ sites has a boundary because
the cube is connected and $j<L^3$. Thus as $K\to\infty$ the
positive-degree terms through order $j$ in $Z$ and $ZQ_o$
vanish. Since $Z(0)=1$, division gives $a_j\to0$. Consequently
\begin{align*}
 \lim_{K\to\infty}\mu_j
 &=4^{-j}\left(\binom{2j}{j}
    -2\sum_{k=1}^j\binom{2j}{j-k}\lim_{K\to\infty}a_k\right)\\
 &=\beta_j .
\end{align*}
The summable bound $\beta_j/(2j)$ now permits dominated convergence
\cite[Thm.~3.31]{AxlerMIRA} in \eqref{direct:tail}. For every $n\ge0$,
\begin{align*}
 R_n&=\sup_{K\ge0}(D_n-\Phi(K,0))\\
    &=\lim_{K\to\infty}(D_n-\Phi(K,0))\\
    &=\sum_{j>n}\frac{\beta_j}{2j}
     =\log 2-\sum_{j=1}^n\frac{\beta_j}{2j}.
\end{align*}

\paragraph{Number of coefficients.}
The central binomial estimate \cite[Eq.~(26.3.12)]{DLMF}
gives $\beta_j\sim1/\sqrt{\pi j}$. The recurrence above gives
$\beta_j-\beta_{j+1}=\beta_j/(2j+2)$, so
\begin{align*}
 R_n&=\sum_{j>n}\left(1+\frac1j\right)(\beta_j-\beta_{j+1}),\\
 \beta_{n+1}&=\sum_{j>n}(\beta_j-\beta_{j+1})\\
 &\le R_n\le\left(1+\frac1{n+1}\right)\beta_{n+1}.
\end{align*}
Hence $R_n\sim1/\sqrt{\pi n}$. For a lower bound at every order,
$\beta_1=1/2$ and for $j\ge1$,
\begin{align*}
 \frac{(j+1)\beta_{j+1}^2}{j\beta_j^2}
 &=\frac{(2j+1)^2}{4j(j+1)}\\
 &=1+\frac{1}{4j(j+1)}>1 .
\end{align*}
Thus $\sqrt{j}\,\beta_j\ge1/2$. If $n<(N+1)^2$, then
\[
 R_n\ge\beta_{n+1}\ge\frac1{2\sqrt{n+1}}
       \ge\frac1{2(N+1)}>\frac{\log 2}{2(N+1)}.
\]
\end{proof}

\subsection{Centering and coefficient counts}

At $K=0$ the occupation probability is $w/(1+w)$, so $a_1=1$.
By \eqref{poisson}, $\int(1+\cos\theta)\dd\nu_0(\theta)=0$.
Thus $\nu_0$ is concentrated at $\pi$, and $\mu_j=0$ for $j\ge1$.
At the other extreme, the limits in the proof of
Proposition~\ref{cost} and \eqref{direct:tail} give
\begin{align*}
 \lim_{K\to\infty}(\Phi(K,0)-3K)
 &=\log 2-\sum_{j\ge1}\frac{\beta_j}{2j}=0,\\
 \lim_{K\to\infty}(U_m(K)-3K)
 &=\frac{\log 2}{m}+\sum_{j=1}^{m-1}
       \left(\lim_{K\to\infty}a_j\right)\int_0^1g_j(x)\dd x\\
 &=\frac{\log 2}{m}.
\end{align*}
This also gives the limiting equality in Theorem~\ref{sharp} at fixed $m$.
For each fixed $m$ the earlier midpoint $U_m-1/(2m)$ has smaller
limiting absolute error than $C_N$. Indeed, $\log 2>1/2$ gives
\begin{align*}
 \lim_{K\to\infty}\left|U_m(K)-\frac1{2m}-\Phi(K,0)\right|
 &=\frac{\log 2-1/2}{m}\\
 &<\frac{\log 2}{2m}\\
 &=\lim_{K\to\infty}|C_N(K)-\Phi(K,0)|.
\end{align*}
For odd $m$ the factor $1+\cos(m\pi)$ in \eqref{sign} vanishes,
so $U_m(0)=\Phi(0,0)$. Thus the earlier midpoint attains error
$1/(2m)$ at $K=0$, its worst error by the $1/m$ interval in
\cite[Thm.~1 and Sec.~3]{Titov}. Since the errors of $U_m$ approach both endpoints
of the interval in Theorem~\ref{sharp}
for odd $m$, Theorem~\ref{sharp} makes $C_N$ the best constant
shift of $U_m$ at these orders.

For direct truncation, \eqref{direct:tail} gives error zero at
$K=0$ and Proposition~\ref{cost} gives supremum $R_n$.
For any real constant $b$, the largest value of $|t-b|$ on
$0\le t\le R_n$ occurs at an endpoint. Since both endpoints
are limits of errors,
\begin{align*}
 \sup_{K\ge0}|D_n-b-\Phi(K,0)|
 &=\max\{|b|,|R_n-b|\}\\
 &=R_n/2+|b-R_n/2|.
\end{align*}
Thus subtracting $R_n/2$ gives the unique best constant shift.

For a tolerance of $0.015$ we use one more positive term of the
series in \eqref{alg:log} for the lower bound and retain its upper
bound,
\[
 \frac{15757912}{22733865}
 =2\sum_{k=0}^5\frac{1}{(2k+1)3^{2k+1}}
 <\log 2\le\frac{189094979}{272806380}.
\]
Starting from $R_0=\log 2$ and $\beta_0=1$, apply
$\beta_j=(2j-1)\beta_{j-1}/(2j)$ and
$R_j=R_{j-1}-\beta_j/(2j)$ to both rational endpoints. Rounding
outwards gives
\begin{align*}
 R_{1415}&<0.0149954<0.015<0.0150005<R_{1414},\\
 R_{354}/2&<0.0149809<0.015<0.0150019<R_{353}/2 .
\end{align*}
Since $R_j$ decreases strictly, the first sufficient orders are
$1415$ and $354$, respectively. For a midpoint bound $c/(N+1)$
the first sufficient order is $\lceil c/0.015\rceil-1$, giving
$33$ for $c=1/2$ and $23$ for $c=(\log 2)/2$.
Figure~\ref{fig:cubic} compares
the estimates at equal orders.

\begin{figure}[!htbp]
 \centering\includegraphics[width=.84\linewidth]{figures/cubic-pressure.pdf}
 \caption{Zero-field pressure above the aligned contribution.
 Left, the band is $C_{25}-3K\pm(\log 2)/52$ and the dashed line is
 $D_{25}-3K$. Right, uniform error bounds at equal row counts.
 The direct error tends to $R_N$ as $K\to\infty$.}\label{fig:cubic}
\end{figure}

\section{Numerical weights and truncation errors}\label{weightsapp}
\subsection{Evaluating the weights}
For $a,r>0$ and $0\le w\le1$, the rule \eqref{rule} requires the
transform of $x^p/(1+x^m)^\ell$ for $(p,\ell)=(m,1)$ and for
$(j,2),(2m-j,2)$ with $1\le j<m$. Fix one pair and put
$c=a+p-1>0$ and $z=w^m/(1+w^m)$. We take $z^0=1$ also at $w=0$.
We extend Shmalo's expansion \cite[Sec.~4.4, p.~12]{Shmalo} from
$w=1$, $\ell=2$ to both denominators and $0\le w\le1$.
Since $0\le z\le1/2$, the geometric series and its derivative give,
for $0<t<1$,
\begin{align*}
 \frac1{(1+w^mt^m)^\ell}
 &=\frac{(1-z)^\ell}{[1-z(1-t^m)]^\ell}\\
 &=(1-z)^\ell\sum_{i=0}^\infty\binom{i+\ell-1}{i}z^i(1-t^m)^i .
\end{align*}
For integers $i\ge0$ and real $k>-1$ define
\begin{align*}
 I_{i,k}&=\frac{a^{k+1}}{\Gamma(k+1)}
   \int_0^1 t^{c-1}(-\log t)^k(1-t^m)^i\dd t,\\
 V_{i,k}&=w^p(1-z)^\ell\binom{i+\ell-1}{i}z^i I_{i,k}.
\end{align*}
The partial sums increase, so monotone convergence
\cite[Thm.~3.11]{AxlerMIRA} gives
\begin{align*}
 \mathcal K_a^r\!\left[\frac{x^p}{(1+x^m)^\ell}\right]\!(w)
 &=\frac{w^pa^r}{\Gamma(r)}
 \int_0^1\frac{t^{c-1}(-\log t)^{r-1}}{(1+w^mt^m)^\ell}\dd t\\
 &=\sum_{i=0}^\infty V_{i,r-1}.
\end{align*}
Expand $(1-t^m)^i$ and set $u=-\log t$. For $0\le q\le i$
we have $c+mq>0$, so Euler's gamma integral
\cite[Eq.~(5.2.1)]{DLMF} gives
\begin{align*}
 I_{i,k}
 &=\frac{a^{k+1}}{\Gamma(k+1)}
 \sum_{q=0}^i(-1)^q\binom iq
 \int_0^\infty u^k e^{-(c+mq)u}\dd u\\
 &=\sum_{q=0}^i(-1)^q\binom iq
       \left(\frac a{c+mq}\right)^{k+1}.
\end{align*}

\paragraph{Integer iteration orders.}
For a positive integer $r$, a recurrence with nonnegative terms
avoids cancellation in this alternating sum. Take $k=0,\ldots,r-1$
and set $I_{i,-1}=V_{i,-1}=0$ for $i\ge0$.
The initial values are $V_{0,k}=w^p(1-z)^\ell(a/c)^{k+1}$.
For $i\ge1$ the factors $t^c$ and $(1-t^m)^i$ make the boundary
terms vanish at zero and one, respectively. Using
$\Gamma(k+1)=k!$ \cite[Eq.~(5.4.1)]{DLMF} and $t^m=1-(1-t^m)$,
we get
\begin{align*}
 0&=\frac{a^{k+1}}{k!}\int_0^1
   \frac{\mathrm d}{\mathrm dt}
   \big[t^c(-\log t)^k(1-t^m)^i\big]\dd t\\
 &=cI_{i,k}-aI_{i,k-1}
  -mi\frac{a^{k+1}}{k!}
    \int_0^1 t^{c-1}(-\log t)^k t^m(1-t^m)^{i-1}\dd t\\
 &=cI_{i,k}-aI_{i,k-1}-mi(I_{i-1,k}-I_{i,k}).
\end{align*}
Multiplication by $w^p(1-z)^\ell\binom{i+\ell-1}{i}z^i$ and
$i\binom{i+\ell-1}{i}=(i+\ell-1)\binom{i+\ell-2}{i-1}$ give
\begin{equation}\label{weights}
 (c+mi)V_{i,k}=mz(i+\ell-1)V_{i-1,k}+aV_{i,k-1}.
\end{equation}
For $k=0$, \eqref{weights} reduces to
$V_{i,0}=z(i+\ell-1)V_{i-1,0}/(i+c/m)$. With the empty product
equal to one, $1+c/m>0$ and $z<1$, the Gauss hypergeometric
series \cite[Eq.~(15.2.1)]{DLMF} gives
\begin{align*}
 \sum_{i=0}^\infty V_{i,0}
 &=w^p(1-z)^\ell\frac ac
   \sum_{i=0}^\infty z^i\prod_{q=1}^i\frac{q+\ell-1}{q+c/m}\\
 &=w^p(1-z)^\ell\frac ac\,{}_2F_1(\ell,1;1+c/m;z).
\end{align*}
For the second iterate we sum $V_{i,1}$.

\subsection{Truncating the series}
For an integer $b\ge1$, let $P_{N;a,r}^{[b]}(w)$ retain the terms
$0\le i<b$ in each weight. For integer $r$, \eqref{weights} and
the initial values give $br$ entries for each of the $2m-1$ weights.
Successive multiplication gives $w^p$ for $1\le p<2m$ and the
$r$ powers of $a/c$ for each $p$. Each recurrence entry takes a
bounded number of operations. Thus, given $a_1,\ldots,a_N$, the
arithmetic cost is $O(m+(2m-1)br)=O(mbr)$.

For every real $r>0$ we can bound the two tails before integration.
Since $0\le (1-t^m)^i\le1$,
\begin{align*}
 (1-z)\sum_{i=b}^\infty z^i(1-t^m)^i
 &\le(1-z)\frac{z^b}{1-z}=z^b,\\
 (1-z)^2\sum_{i=b}^\infty(i+1)z^i(1-t^m)^i
 &\le (1-z)^2\frac{\mathrm d}{\mathrm dz}\frac{z^{b+1}}{1-z}\\
 &=z^b[(b+1)(1-z)+z]\\
 &=z^b[1+b(1-z)].
\end{align*}
Both powers in $x^j-x^{2m-j}$ multiply the same tail. For $x=wt$
we have $0\le x^j-x^{2m-j}\le x^j$ since $j<m$. For fixed $w$
and hence fixed $z$, positivity in \eqref{definition} and the
monomial formula in \eqref{series} give
\begin{align*}
 &\left|P_{N;a,r}(w)-P_{N;a,r}^{[b]}(w)\right|\\
 &\quad\le z^b\mathcal K_a^r\!\left[
   x^m+[1+b(1-z)]\sum_{j=1}^{m-1}|a_j|x^j\right]\!(w)\\
 &\quad=z^b\left[w^m\left(\frac a{a+m-1}\right)^r
  +[1+b(1-z)]\sum_{j=1}^{m-1}|a_j|w^j
                       \left(\frac a{a+j-1}\right)^r\right].
\end{align*}
Theorem~\ref{error} bounds the full integral. The estimate above
accounts for truncation alone. Rounding requires separate control.

\paragraph{Integrated error.}
For the graph weights in \eqref{cut}, Theorem~\ref{error} gives
\begin{equation}\label{differror}
 \begin{aligned}
 0\le\int_0^w\big(P_{N;a,r}(v)-F_{a,r}(v)\big)\dd v
 &\le 2\left(\frac a{a+m-1}\right)^r\int_0^w v^m\dd v\\
 &=\frac{2w^{m+1}}{m+1}\left(\frac a{a+m-1}\right)^r .
 \end{aligned}
\end{equation}
For complex $a$ with $\Re a>0$ take the principal power $a^r$.
Since $H_N(vt)-Q_o(vt)\ge0$ by \eqref{sign} and
$|t^{a-2}|=t^{\Re a-2}$, for $0\le v\le w$ we have
\begin{align*}
 |P_{N;a,r}(v)-F_{a,r}(v)|
 &\le\left(\frac{|a|}{\Re a}\right)^r
    \big(P_{N;\Re a,r}(v)-F_{\Re a,r}(v)\big)\\
 &\le 2v^m\left(\frac{|a|}{\Re a+m-1}\right)^r .
\end{align*}
The triangle inequality now gives
\begin{align*}
 \left|\int_0^w\big(P_{N;a,r}(v)-F_{a,r}(v)\big)\dd v\right|
 &\le2\left(\frac{|a|}{\Re a+m-1}\right)^r\int_0^w v^m\dd v\\
 &=\frac{2w^{m+1}}{m+1}\left(\frac{|a|}{\Re a+m-1}\right)^r .
\end{align*}

\subsection{Computing the fraction of occupied primary cells}\label{weights:density}
At $y=w=1/2$ the activities in \eqref{widom} are
$u=wy^{-3}=4$ and $v=y^{-1}-1=1$. We evaluate $H_{25}^K$ directly,
so no weight series enters this calculation. For $1\le j\le25$
and $0\le k\le2j$, let $b_{j,k}$ be the entry in column
\texttt{b\_nk} at order $j$ and index $k$ in the table of
Li et al.~\cite[lines 2--676]{LiData}.
Their moment formula \cite[Eq.~(7.6)]{Li2026} applies for $0<y\le1$
on periodic cubes of side $L>2j$. Here $L=53$ suffices for all
25 rows by Lemma~\ref{lemma:disk}. Using the identification of their
moments with $\mu_j$ in Section~\ref{direct:moments}, we obtain
\begin{align*}
 \frac{4^j\mu_j}{2}
 &=(1-y)^j\sum_{k=0}^{2j} b_{j,k}y^k\\
 &=2^{-j}\sum_{k=0}^{2j} b_{j,k}2^{-k}.
\end{align*}
Solving the binomial relation \eqref{triangular} successively
for $j=1,\ldots,25$ gives
\begin{align*}
 a_j
 &=\frac12\binom{2j}{j}-\frac{4^j\mu_j}{2}
   -\sum_{k=1}^{j-1}\binom{2j}{j-k}a_k\\
 &=\frac12\binom{2j}{j}-2^{-j}\sum_{k=0}^{2j}b_{j,k}2^{-k}
   -\sum_{k=1}^{j-1}\binom{2j}{j-k}a_k .
\end{align*}
We also checked the polynomials before specialization against an
independent integer calculation on finite boxes. With $m=26$,
\eqref{rule} gives
\begin{align*}
 H_{25}^K(1/2)
 &=\frac1{2^{26}+1}
   +\frac{\sum_{j=1}^{25}a_j(2^{52-j}-2^j)}{(2^{26}+1)^2}\\
 &=\frac{237380635812274884781401903469}
         {2535301276014323091857683251200},\\
 \frac{2w^{26}}{(1+w^{26})^2}
 &=\frac{2^{27}}{(2^{26}+1)^2}
  =\frac{134217728}{4503599761588225}.
\end{align*}
Subtracting the second fraction from the first in \eqref{rhoerror}
and rounding outwards yields
\begin{align*}
 0.093630119031
 &<\frac{237380560254411158867078484333}
         {2535301276014323091857683251200}\\
 &\le \rho_1(4,1)\le H_{25}^K(1/2)<0.093630148835 .
\end{align*}

\subsection{Computing the weights together}\label{app:sharedweights}
For any real $a,r>0$ and integer $N\ge0$ we can evaluate \eqref{rule}
with one polynomial for all $N$ coefficients. We integrate the leading
monomials exactly. In each remaining pair the exponents are symmetric about
$2m$, so the same Taylor coefficients serve every pair.

At $w=0$ the rule vanishes. For $0<w\le1$ and integers $p\ge1$ put
$\kappa_p=w^p(a/(a+p-1))^r$, the monomial weight in \eqref{series}.
In \eqref{definition} set $x=wt$, $W=w^m$, $Y=t^m$ and $u=-\log t$.
Write $f(Y)=(1+WY)^{-1}$ and $\psi(Y)=f(Y)+f(Y)^2$. For $1\le j<m$
put $p_j=2m-j$ and $X_j=x^{m+j}-x^{m+p_j}$. Since $1-f=x^m f$
and $1-f^2=x^m\psi$, we have
\begin{align*}
 \frac{x^m}{1+x^m}&=x^m-x^{2m}f(Y),\\
 \frac{x^j-x^{p_j}}{(1+x^m)^2}
 &=x^j-x^{p_j}-X_j\psi(Y).
\end{align*}

\paragraph{Taylor expansion about the common exponent.}
Put $\zeta_j=(m-j)/m$. The exponential series gives
\begin{align*}
 X_j&=Wt^{2m}\big[w^j e^{(m-j)u}-w^{p_j} e^{-(m-j)u}\big]\\
 &=Wt^{2m}\sum_{k\ge0}\big[w^j-(-1)^k w^{p_j}\big]
                  \frac{(\zeta_j m u)^k}{k!}.
\end{align*}
Every term is nonnegative since $p_j>j$ and $w\le1$. For an integer
$L\ge1$ let $X_{j,L}$ retain $0\le k<L$. For $k\ge L$ we have
$(m-j)^k\le2^{-L}p_j^k$ because $2(m-j)\le p_j$. Extending the
resulting sum back to zero gives
\begin{align*}
 0\le X_j-X_{j,L}
 &\le2^{-L}Wt^{2m}\sum_{k\ge0}\big[w^j-(-1)^k w^{p_j}\big]
                              \frac{(p_j u)^k}{k!}\\
 &=2^{-L}Wt^{2m}\big[w^j t^{-p_j}-w^{p_j}t^{p_j}\big]\\
 &\le2^{-L}W x^j .
\end{align*}
Thus $0\le\psi(Y)(X_j-X_{j,L})\le2^{1-L}W x^j$ since $0<f\le1$.

\paragraph{Chebyshev expansion of the denominators.}
Put $D=\sqrt{1+W}\le\sqrt2$ and $q=(D-1)/(D+1)=W/(1+D)^2\le3-2\sqrt2$.
For integers $n\ge0$ take $T_n(\cos\theta)=\cos(n\theta)$
\cite[Eq.~(18.5.1)]{DLMF} and set
$\varepsilon_0=1$, $\varepsilon_n=2$ for $n>0$. Since $|1-2Y|\le1$ and
$0<q<1$, the Chebyshev generating function
\cite[Eq.~(18.12.8)]{DLMF} gives
\begin{align*}
 f(Y)&=\frac{1-q^2}{D[(1-q)^2+4qY]}\\
 &=\frac1D\sum_{n\ge0}\varepsilon_n q^n T_n(1-2Y).
\end{align*}
Here $(1+q)/(1-q)=D$ and $4q/(1-q)^2=W$. With primes denoting
$W$-derivatives, $D'=1/(2D)$ and $Wq'/q=2WD'/(D^2-1)=1/D$.
The differentiated terms are locally bounded by a constant times
$(n+1)q_0^n$ for $q\le q_0<1$, so we may differentiate termwise.
Since $W\partial_W f=-WYf^2=f^2-f$,
\begin{align*}
 \psi(Y)&=2f(Y)+W\partial_W f(Y)\\
 &=\frac1D\sum_{n\ge0}\varepsilon_n q^n
       \left(2-\frac{W}{2D^2}+\frac nD\right)T_n(1-2Y).
\end{align*}
For an integer $b\ge1$ let $f^{[b]},\psi^{[b]}$ retain $0\le n<b$.
Since $|T_n(1-2Y)|\le1$ and $D\ge1$, both absolute errors are at most
\[
 \tau_b=2\sum_{n\ge b}(n+2)q^n
 =\frac{2q^b}{1-q}\left(b+2+\frac{q}{1-q}\right).
\]

\paragraph{Computing the polynomial.}
Write $\mathcal T_n(Y)=T_n(1-2Y)=\sum_{v=0}^n c_{n,v}(-Y)^v$.
The Chebyshev equation \cite[Table~18.8.1, row~5]{DLMF} at $1-2Y$
gives $Y(1-Y)\mathcal T_n''+(\tfrac12-Y)\mathcal T_n'+n^2\mathcal T_n=0$,
with derivatives in $Y$.
Comparing coefficients of $(-Y)^v$ and using $T_n(1)=1$ gives
\[
 c_{n,0}=1,\qquad
 (v+1)(v+\tfrac12)c_{n,v+1}=(n^2-v^2)c_{n,v}\quad(0\le v<n).
\]
For $0\le v<b$ the coefficients $f_v,\psi_v$ of $(-Y)^v$ in
$f^{[b]},\psi^{[b]}$ are therefore
\[
 (f_v,\psi_v)=\frac1D\sum_{n=v}^{b-1}
    \varepsilon_n q^n c_{n,v}\left(1,2-\frac{W}{2D^2}+\frac nD\right).
\]
Put $\gamma_v=a+2m+mv-1>0$. For $0\le k<L$ use $u=-\log t$
and Euler's integral \cite[Eq.~(5.2.1)]{DLMF} at $r+k>0$ to obtain
\begin{align*}
 A_{k,v}
 &=\frac{a^r}{\Gamma(r)}\int_0^1 t^{a-2}u^{r-1}
                   t^{2m}Y^v\frac{(mu)^k}{k!}\dd t\\
 &=\frac{a^rm^k}{k!\,\Gamma(r)}
       \int_0^\infty u^{r+k-1}e^{-\gamma_v u}\dd u\\
 &=\left(\frac a{\gamma_v}\right)^r
   \frac{\Gamma(r+k)}{k!\,\Gamma(r)}
   \left(\frac m{\gamma_v}\right)^k .
\end{align*}
Define
\[
 \mathcal J=\sum_{v=0}^{b-1}(-1)^v f_v A_{0,v},\qquad
 \mathcal R(\zeta)=\sum_{k=0}^{L-1}\zeta^k
                      \sum_{v=0}^{b-1}(-1)^v\psi_v A_{k,v}.
\]
Integrating the truncated expressions gives
\begin{equation}\label{shared:rule}
 \widehat P=\kappa_m-W^2\mathcal J+
 \sum_{j=1}^{m-1}a_j\left[\kappa_j-\kappa_{p_j}
 -W\big(w^j\mathcal R(\zeta_j)-w^{p_j}\mathcal R(-\zeta_j)\big)\right].
\end{equation}
At $a=r=1$ the first two terms can be replaced by the exact integral
$[\log(1+x^m)/m]_0^w=\log(1+W)/m$.

\paragraph{Total error and work.}
Replacing $f$ costs at most $\tau_b x^{2m}$ before integration.
Since $0\le X_{j,L}\le X_j\le x^{m+j}$, the error in
$X_{j,L}\psi(Y)$ from replacing $\psi$ is at most $\tau_b x^{m+j}$.
Adding the Taylor error and integrating by \eqref{series} gives
\begin{equation}\label{shared:bound}
 \begin{aligned}
 |\widehat P-P_{N;a,r}(w)|
 &\le\tau_b\kappa_{2m}+\sum_{j=1}^{m-1}|a_j|
          \big(\tau_b\kappa_{m+j}+2^{1-L}W\kappa_j\big)\\
 &\le\tau_b\kappa_{2m}
       +W(\tau_b+2^{1-L})\sum_{j=1}^{m-1}|a_j|\kappa_j=:\delta ,
 \end{aligned}
\end{equation}
since $\kappa_{m+j}\le W\kappa_j$. The bound holds for arbitrary real
coefficients in exact arithmetic. For occupation coefficients from \eqref{cut},
Theorem~\ref{error} gives
$\widehat P-\delta-2\kappa_m\le F_{a,r}(w)\le\widehat P+\delta$.
For a truncation tolerance $\varepsilon>0$, take the first $b$ for
which the terms containing $\tau_b$ in $\delta$ sum to at most
$\varepsilon/2$, then the first $L$ with $\delta\le\varepsilon$.
Both searches terminate since $q<1$ and $2^{1-L}\to0$.

Accumulating $(f_v,\psi_v)$ one $n$ at a time takes $O(b^2)$ operations.
The gamma recurrence \cite[Eq.~(5.5.1)]{DLMF} gives
\[
 A_{0,v}=(a/\gamma_v)^r,\qquad
 A_{k+1,v}=\frac{m(r+k)}{\gamma_v(k+1)}A_{k,v}\quad(0\le k<L-1).
\]
Thus $\mathcal J$ and $\mathcal R$ take $O(bL)$ operations.
Evaluate the even and odd parts of $\mathcal R$ by Horner's
rule \cite[Eqs.~(1.11.3)--(1.11.4)]{DLMF} in $\zeta_j^2$.
This takes $O(L)$ operations per pair. At $w=1$ only the odd part
contributes. Given the coefficients $a_j$,
the total is $O(b^2+(b+m)L)$ arithmetic operations, $O(b+m)$ real
powers or elementary functions and $O(b+L)$ extra storage.

\paragraph{Small monomial weights.}
The command \texttt{ising-komatu-real} uses binary64 arithmetic.
Its bounds exclude rounding and input errors. To reduce underflow
when $m\ge2$ and $\kappa_m<e^{-600}$, let $p$ be the first positive
index with $\kappa_p<e^{-600}$. The command retains
$\sum_{j=1}^{p-1}a_j\kappa_j$. Indeed, for $0\le x\le1$,
\[
 0\le x^j-\frac{x^j-x^{p_j}}{(1+x^m)^2}
 =x^j\frac{2x^m+x^{2m}}{(1+x^m)^2}
       +\frac{x^{p_j}}{(1+x^m)^2}
 \le 2x^{m+j}+x^{p_j}\le3x^m .
\]
The omitted pairs are bounded by $x^j\le x^p$ and the first term
of \eqref{rule} by $x^m\le x^p$. Thus \eqref{series} bounds the error
by $(1+3\sum_{j=1}^{m-1}|a_j|)\kappa_p$. For $m=1$ and
$\kappa_2<e^{-600}$, the approximation $w$ has error at most
$\kappa_2$ since $x-x/(1+x)=x^2/(1+x)\le x^2$.

\subsection{An enclosure at low temperature}\label{app:precision}
Take $K=4/5$, $N=25$ and $m=26$. Removing the first term of
$H_N^K$ in \eqref{rule} before integration cancels the entire
$\log 2$ contribution in \eqref{cold:interval}. For $1\le j<m$ let
$\omega_j$ denote the weight of $a_j$ in the resulting expression,
\begin{align*}
 U_m(K)-\frac{\log 2}{m}
 &=3K+\sum_{j=1}^{m-1}a_j(y)\omega_j,\\
 \omega_j
 &=\int_0^1\frac{x^{j-1}-x^{2m-j-1}}{(1+x^m)^2}\dd x .
\end{align*}
With $a=r=w=1$, $\ell=2$ and $z=1/2$, \eqref{weights} gives the
following terms for each $p\in\{j,2m-j\}$ and $i\ge1$,
\[
 V_{0,0}(p)=\frac{1}{4p},\qquad
 V_{i,0}(p)=\frac{m(i+1)}{2(p+mi)}V_{i-1,0}(p).
\]
Since the two powers share the same nonnegative tail and
$x^j-x^{2m-j}\in[0,x^j]$, the bound in Appendix~\ref{weightsapp}
with $b=80$ gives
\[
 0\le \omega_j-\sum_{i=0}^{79}\big(V_{i,0}(j)-V_{i,0}(2m-j)\big)
 \le \frac{41}{2^{80}j}.
\]

The numerical supplement evaluates the polynomials of
Appendix~\ref{weights:density} by enclosing each power of $y$ before
multiplication by its signed integer coefficient. To reproduce the
bounds, set $x=e^{-2K}$ as in the proof of Lemma~\ref{lemma:planes}.
The alternating series for $e^{-2/5}$ and $y=x^2$ give
\[
 \left(\sum_{i=0}^{59}\frac{(-2/5)^i}{i!}\right)^4\le x
 \le\left(\sum_{i=0}^{60}\frac{(-2/5)^i}{i!}\right)^4.
\]
Use rational arithmetic, rounding outwards at $80$ decimal places
after each squaring and multiplication of powers. For the lower
eighth root of a nonnegative rational $z$, use
$10^{-80}\lfloor\sqrt[8]{\lfloor10^{640}z\rfloor}\rfloor$.
Use the upper bound for $x$ and the lower bound for $f$ in the proof
of Lemma~\ref{lemma:planes}. This bounds $R$ from above because
$r=(1-f)/(1+f)$ decreases in $f$ and $(x+r)/(1+xr)$ increases in
both arguments on $[0,1]$. Finally,
\[
 0<\log 2-\sum_{i=1}^{80}\frac{2^{-i}}i
 =\sum_{i>80}\frac{2^{-i}}i\le\frac{2^{-80}}{81}.
\]
The computations in \texttt{pressure.rs} give
\begin{align*}
 2.400064541570976917948
 &\le U_m(K)-\frac{\log 2}{m}\le2.400064541570976917949,\\
 (1-m_*(K))\frac{\log2}{m}
 &\le\frac{2R}{1+R}\frac{\log2}{m}
 \le0.000004415800479147573.
\end{align*}
Adding the upper endpoints in \eqref{cold:interval} and rounding
outwards gives the first enclosure
\[
 2.400064541570976\le\Phi(4/5,0)\le2.400068957371457 .
\]
Appendix~\ref{app:radial} tightens the lower endpoint using the
same polynomials.

\section{Differentiation, integration and continuation}\label{calculus}
\subsection{The kernel and its iterates}
Take $a,r>0$. Write $\mathcal K_a=\mathcal K_a^1$ and let
$\mathcal K_a^0$ be the identity, so $F_{a,0}=Q_o$ wherever the
occupation probability is defined. We take $w>0$ for a finite
graph and $0<w\le1$ for an infinite graph. For complex $w$ we
require $Q_o$ to be analytic on a neighborhood of the segment from
zero to $w$. For a finite graph this excludes poles on the segment.

In each case there is a finite constant $C_w$ with
$|Q_o(wt)|\le C_w t$ for $0<t<1$. On a segment of analyticity
the quotient $Q_o(wt)/t$ extends continuously to $t=0$ since
$Q_o(0)=0$. For an infinite graph and $0<w\le1$,
Lemma~\ref{lemma:disk} gives $0\le Q_o(wt)\le wt$ even as
$t\uparrow1$. With $u=-\log t$,
\eqref{definition} gives
\begin{equation}\label{logkernel}
 F_{a,r}(w)=\frac{a^r}{\Gamma(r)}
 \int_0^\infty u^{r-1}e^{-(a-1)u}Q_o(we^{-u})\dd u .
\end{equation}
The integrand is bounded in modulus by $C_w u^{r-1}e^{-au}$.
The same reasoning applies to a bounded continuous input on $[0,w)$
that is $O(x)$ as $x\downarrow0$.

Extend $t\mapsto Q_o(wt)$ by zero for $t\ge1$. Since
$|t^{s-1}Q_o(wt)|\le C_w t^{\Re s}$ on $(0,1)$, its Mellin
transform \cite[Eq.~(2.5.1)]{DLMF} exists for $\Re s>-1$ and equals
\[
 \A(s,w)=\int_0^1t^{s-1}Q_o(wt)\dd t .
\]
For real $w>0$, substitution of $x=wt$ gives
\begin{align*}
 F_{a,1}(w)&=a\A(a-1,w)\\
 &=a w^{1-a}\int_0^w x^{a-2}Q_o(x)\dd x .
\end{align*}
On the Taylor disk this is the Bernardi operator $B_{a-1}$, with
$a-1>-1$. The cases $a=1,2$ give the Alexander and Libera transforms,
respectively \cite[pp.~1--2, Eq.~(1.3)]{Brown}.
To match the unit disk and derivative normalization in that definition,
take $R>0$ with $Q_o$ analytic on $|w|<R$. Since
$a_1=\prod_{e\in\partial\{o\}}d_e>0$ by \eqref{cut} and Lemma~\ref{lemma:disk},
the input $f(z)=Q_o(Rz)/(Ra_1)$ satisfies $f(0)=0$ and $f'(0)=1$.
For $0<|w|<R$, the change of variable $\zeta=wt/R$ in Brown's
definition gives
\begin{align*}
 Ra_1 (B_{a-1}f)(w/R)
 &=Ra_1\,a\int_0^1 t^{a-2}f(wt/R)\dd t\\
 &=a\int_0^1 t^{a-2}Q_o(wt)\dd t=F_{a,1}(w).
\end{align*}
Both sides vanish at zero.

\paragraph{Taylor coefficients.}
For every integer $j\ge1$, the monomial calculation below holds
for all $w$, since $a+j-1>0$ in Euler's integral
\cite[Eq.~(5.2.1)]{DLMF}. For $Q_o$, take $w$ inside its Taylor
disk. There $\sum_{j\ge1}|a_jw^j|<\infty$, and $e^{-ju}\le e^{-u}$
for $u\ge0$. The majorant for \eqref{logkernel} with this sum
in place of $C_w$ permits termwise integration by dominated
convergence \cite[Thm.~3.31 and p.~157]{AxlerMIRA}. Thus
\begin{equation}\label{series}
 \begin{aligned}
 (\mathcal K_a^r[x^j])(w)
 &=\frac{a^rw^j}{\Gamma(r)}\int_0^\infty
                   u^{r-1}e^{-(a+j-1)u}\dd u\\
 &=\left(\frac a{a+j-1}\right)^r w^j,\\
 F_{a,r}(w)
 &=\sum_{j=1}^\infty a_j(\mathcal K_a^r[x^j])(w)\\
 &=\sum_{j=1}^\infty a_j\left(\frac a{a+j-1}\right)^r w^j .
 \end{aligned}
\end{equation}
In particular the linear coefficient remains $a_1$.

\paragraph{Composition.}
Komatu's addition law for iteration orders
\cite[Sec.~1, p.~14, after Theorem~1]{Komatu}
extends to the segments above. For $p>0$, the product
$C_w u^{r-1}v^{p-1}e^{-a(u+v)}$ is integrable over $u,v>0$.
It bounds the absolute integrand in the first line below. After
setting $s=u+v$ we may therefore reverse the order of integration
by Fubini's theorem \cite[Thm.~5.32]{AxlerMIRA}, applied to real
and imaginary parts separately. In the inner integral set $u=st$
and apply Euler's beta integral \cite[Eq.~(5.12.1)]{DLMF} with
$r,p>0$. We obtain
\begin{align*}
 (\mathcal K_a^r\mathcal K_a^p Q_o)(w)
 &=\frac{a^{r+p}}{\Gamma(r)\Gamma(p)}
  \int_0^\infty\!\!\int_0^\infty
  u^{r-1}v^{p-1}e^{-(a-1)(u+v)}Q_o(we^{-u-v})\dd v\dd u\\
 &=\frac{a^{r+p}}{\Gamma(r)\Gamma(p)}
 \int_0^\infty e^{-(a-1)s}Q_o(we^{-s})
     \int_0^s u^{r-1}(s-u)^{p-1}\dd u\dd s\\
 &=\frac{a^{r+p}}{\Gamma(r)\Gamma(p)}
 \int_0^\infty e^{-(a-1)s}Q_o(we^{-s})s^{r+p-1}
       \frac{\Gamma(r)\Gamma(p)}{\Gamma(r+p)}\dd s\\
 &=F_{a,r+p}(w).
\end{align*}
The proof uses only the bound
$|Q_o(wt)|\le C_w t$, so it also gives the addition law for the
continuous inputs above.

For $r\ge1$ the last application of $\mathcal K_a$ has input
$F_{a,r-1}$. Take $w>0$ for a finite graph and $0<w<1$ for an
infinite graph. The input is continuous there by \eqref{logkernel}
and dominated convergence for $r>1$, and by continuity of $Q_o$
for $r=1$. The fundamental theorem of calculus gives
\begin{align*}
 (w\partial_w+a-1)F_{a,r}(w)
 &=w^{2-a}\partial_w\big[w^{a-1}F_{a,r}(w)\big]\\
 &=aw^{2-a}\partial_w\int_0^w x^{a-2}F_{a,r-1}(x)\dd x\\
 &=aw^{2-a}w^{a-2}F_{a,r-1}(w)=aF_{a,r-1}(w).
\end{align*}
In particular $a=r=1$ gives the derivative in \eqref{euler}.

\subsection{Changing the weight parameter}
For $a>1$ the gamma variable $U$ of shape $r$ and rate $a-1$
has density $(a-1)^r u^{r-1}e^{-(a-1)u}/\Gamma(r)$ on $u>0$
\cite[Sec.~8.23, Eqs.~(8.2.1), (8.2.4)]{DLMF}.
Normalizing \eqref{logkernel} and setting $t=(a-1)u$ gives
\begin{align*}
 \left(\frac{a-1}{a}\right)^r F_{a,r}(w)
 &=\E[Q_o(we^{-U})]\\
 &=\frac1{\Gamma(r)}\int_0^\infty
      t^{r-1}e^{-t}Q_o\big(we^{-t/(a-1)}\big)\dd t .
\end{align*}
The same substitution and the gamma recurrence
\cite[Eq.~(5.5.1)]{DLMF} give the mean logarithmic distance,
\begin{align*}
 \E U&=\frac1{(a-1)\Gamma(r)}\int_0^\infty t^re^{-t}\dd t\\
 &=\frac{\Gamma(r+1)}{(a-1)\Gamma(r)}=\frac r{a-1}.
\end{align*}
At a continuous endpoint, $Q_o(we^{-t/(a-1)})\to Q_o(w)$ for fixed $t>0$ and
$|Q_o(we^{-t/(a-1)})|\le C_w$. For fixed $r$, dominated convergence
therefore gives $\E[Q_o(we^{-U})]\to Q_o(w)$ as $a\to\infty$.
At $r=1$ this gives $F_{a,1}(w)/a=\E[Q_o(we^{-U})]/(a-1)\to0$.
For $a=2$, $r=1$ and real $w>0$ the sampled activity is uniform,
as $x=we^{-u}$ gives
\[
 \frac12F_{2,1}(w)=\int_0^\infty e^{-u}Q_o(we^{-u})\dd u
                  =\frac1w\int_0^w Q_o(x)\dd x .
\]

\paragraph{Derivatives.}
For complex $a$ with $\Re a>0$ we take the principal power $a^r$.
On a compact disk in this half-plane let $\delta>0$ be a lower
bound on $\Re a$. For each integer $k\ge0$ the product rule gives
\begin{align*}
 &\left|\partial_a^k\!\left[
 \frac{a^r}{\Gamma(r)}u^{r-1}e^{-(a-1)u}Q_o(we^{-u})\right]\right|\\
 &\qquad\le \frac{C_w}{\Gamma(r)}u^{r-1}e^{-\delta u}
   \sum_{\ell=0}^k\binom{k}{\ell}
   \left|\partial_a^\ell a^r\right|u^{k-\ell}.
\end{align*}
The derivatives of $a^r$ are bounded on the disk, and each power
$u^{r-1+k-\ell}$ is integrable against $e^{-\delta u}\dd u$.
These bounds also dominate the corresponding difference quotients
along segments in the disk. Dominated convergence therefore permits
differentiation in \eqref{logkernel}, proving analyticity in $a$.
Using $\Gamma(r+1)=r\Gamma(r)$, we obtain
\begin{equation}\label{order}
 \begin{aligned}
 \partial_a F_{a,r}(w)
 &=\frac r a F_{a,r}(w)
   -\frac{a^r}{\Gamma(r)}
     \int_0^\infty u^r e^{-(a-1)u}Q_o(we^{-u})\dd u\\
 &=\frac r a F_{a,r}(w)
   -\frac{a^r\Gamma(r+1)}{a^{r+1}\Gamma(r)}F_{a,r+1}(w)\\
 &=\frac r a\big(F_{a,r}(w)-F_{a,r+1}(w)\big),\\[3pt]
 (-\partial_a)^k\frac{F_{a,1}(w)}a
 &=\int_0^\infty u^k e^{-(a-1)u}Q_o(we^{-u})\dd u\\
 &=\frac{k!}{a^{k+1}}F_{a,k+1}(w).
 \end{aligned}
\end{equation}

For real $a,w>0$ the integrand for $F_{a,1}(w)/a$ is positive
by \eqref{cut} and Lemma~\ref{lemma:disk}. Let $\widetilde U$ have density
$e^{-(a-1)u}Q_o(we^{-u})/\A(a-1,w)$ on $u>0$.
Taking $k=1,2$ in \eqref{order} gives
\begin{align*}
 \E\widetilde U&=-\frac{\partial_a\A(a-1,w)}{\A(a-1,w)}
       =-\partial_a\log\A(a-1,w),\\
 \operatorname{Var}(\widetilde U)
 &=\frac{\partial_a^2\A(a-1,w)}{\A(a-1,w)}
     -\left(\frac{\partial_a\A(a-1,w)}{\A(a-1,w)}\right)^2\\
 &=\partial_a^2\log\A(a-1,w).
\end{align*}
For $0<b<c$ and $w$ in the Taylor disk, $1/(a+j-1)\le1/b$ for
$b\le a\le c$ and $j\ge1$. Thus \eqref{series} gives
\begin{align*}
 \int_b^c\frac{F_{a,1}(w)}a\dd a
 &=\sum_{j=1}^\infty a_jw^j\int_b^c\frac{\dd a}{a+j-1}\\
 &=\sum_{j=1}^\infty a_jw^j\log\frac{c+j-1}{b+j-1}.
\end{align*}

\paragraph{Continuation in the weight parameter.}
For any integer $n\ge1$, subtracting the first $n$ Taylor terms
at $t=0$ gives, initially for $\Re a>0$,
\begin{align*}
 \frac{F_{a,1}(w)}a
 &=\int_0^1t^{a-2}Q_o(wt)\dd t\\
 &=\sum_{j=1}^n\frac{a_jw^j}{a+j-1}
   +\int_0^1t^{a-2}\left[Q_o(wt)-\sum_{j=1}^na_jw^jt^j\right]\dd t .
\end{align*}
The remainder in brackets is $O(t^{n+1})$ as $t\downarrow0$, so
the last integrand is $O(t^{\Re a+n-1})$. The integral is analytic
for $\Re a>-n$ by local domination. The only possible poles in that
half-plane are simple, at $a=1-j$ for $1\le j\le n$, with residues
$a_jw^j$. Multiplication by $a$ removes the possible pole at zero
and gives $F_{0,1}(w)=a_1 w$ by continuation.

\subsection{Integrating over endpoints}
For real $a,w>0$, apply $\mathcal K_2$ to $F_{a,1}$ and substitute
$v=wt$ in \eqref{definition}. The integrand on $0<x<v<w$ is
nonnegative, so Tonelli's theorem \cite[Thm.~5.28]{AxlerMIRA}
allows us to reverse the order of integration,
\begin{align*}
 \int_0^w F_{a,1}(v)\dd v
 &=\frac w2(\mathcal K_2\mathcal K_a Q_o)(w)\\
 &=a\int_0^w v^{1-a}\int_0^v x^{a-2}Q_o(x)\dd x\dd v\\
 &=a\int_0^w x^{a-2}Q_o(x)\int_x^w v^{1-a}\dd v\dd x .
\end{align*}
When $a\ne2$, integrating $v^{1-a}$ gives
\begin{align*}
 \int_0^w F_{a,1}(v)\dd v
 &=\frac{a}{2-a}\int_0^w x^{a-2}Q_o(x)
                   \big(w^{2-a}-x^{2-a}\big)\dd x\\
 &=\frac1{2-a}\left[
 aw^{2-a}\int_0^w x^{a-2}Q_o(x)\dd x-a\int_0^w Q_o(x)\dd x
 \right].
\end{align*}
When $a=2$, the inner integral is $\log(w/x)$. With $x=wt$,
\begin{align*}
 \int_0^w F_{2,1}(v)\dd v
 &=2\int_0^w Q_o(x)\log(w/x)\dd x\\
 &=2w\int_0^1 Q_o(wt)(-\log t)\dd t .
\end{align*}
In the notation of \eqref{definition} the two cases give
\begin{equation}\label{primitive}
 \int_0^w F_{a,1}(v)\dd v
 =\begin{cases}
   \displaystyle\frac{w}{2-a}
    \left[F_{a,1}(w)-\frac a2 F_{2,1}(w)\right],&a\ne2,\\[6pt]
   \displaystyle\frac w2 F_{2,2}(w),&a=2 .
 \end{cases}
\end{equation}

\subsection{One independent spin}\label{app:spinlerch}
For one site with $Z(w)=1+w$, we have $Q_o(w)=w/(1+w)$.
Write $\Phi_{\mathrm L}$ for the Lerch transcendent
\cite[Eqs.~(25.14.1), (25.14.5)]{DLMF}. Its defining series is
$\Phi_{\mathrm L}(z,r,a)=\sum_{k\ge0}z^k/(a+k)^r$ for $|z|<1$.
Its integral representation applies to $a,r>0$ and $z=-w\le0$.
Consequently \eqref{logkernel} gives, for every real $w\ge0$,
\begin{align*}
 F_{a,r}(w)
 &=\frac{a^rw}{\Gamma(r)}
      \int_0^\infty \frac{u^{r-1}e^{-au}}{1+we^{-u}}\dd u\\
 &=a^r w\Phi_{\mathrm L}(-w,r,a).
\end{align*}
At $w=1$ the occupation is $Q_o(1)=1/2$. The logarithmic integral,
the uniform average and the area under the logarithmic integral are
\begin{align*}
 F_{1,1}(w)&=\int_0^w\frac{\dd x}{1+x}=\log(1+w),\\
 \frac12F_{2,1}(1)&=\int_0^1\frac{x}{1+x}\dd x\\
 &=\int_0^1\left(1-\frac1{1+x}\right)\dd x=1-\log2,\\
 \int_0^1 F_{1,1}(v)\dd v
 &=\big[(1+v)\log(1+v)-(1+v)\big]_0^1\\
 &=2\log2-1 .
\end{align*}
In particular $F_{1,1}(1)=\log2$, whereas $F_{1,1}(3)=\log4>1$.

\begin{figure}[!htbp]
 \centering\includegraphics[width=.84\linewidth]{figures/calculus.pdf}
 \caption{One independent spin. The plots use $Q$ for $Q_o$.
 Left, the occupation probability, its logarithmic integral $F_{1,1}$
 and its uniform average $F_{2,1}/2$. Right, as $a$ increases,
 $F_{a,1}(1)/a$ tends to zero and $(a-1)F_{a,1}(1)/a$ tends to $1/2$.}
 \label{fig:calculus}
\end{figure}

\subsection{Finite graphs and the Lerch transcendent}\label{app:graphlerch}
The one-spin formula extends to a site sum on any finite nonempty
graph. In fact, take any weights $W_w(S)=w^{|S|}W_1(S)$ with
$W_1(S)\ge0$ and $W_1(\varnothing)=1$. Retain the definitions
of $Z,Q_o$ and $F^{G,o}_{a,r}$ in \eqref{cut} and \eqref{definition}.
Let $D=\deg Z$ and let $\zeta_1,\ldots,\zeta_D$ be the complex zeros
of $Z$, counted with multiplicity. Since $Z(0)=1$ and $Z(w)>0$
for real $w\ge0$, none of the zeros lies on that ray. Factoring $Z$
and counting occupations as in the proof of Theorem~\ref{pressure}
gives, for real $x\ge0$,
\begin{align*}
 Z(x)&=\prod_{k=1}^D(1-x/\zeta_k),\\
 \sum_{o\in V}Q_o(x)&=\frac{xZ'(x)}{Z(x)}
 =-\sum_{k=1}^D\frac{x/\zeta_k}{1-x/\zeta_k}.
\end{align*}
For real $w\ge0$ put $z_k=w/\zeta_k$. Then
$z_k\in\mathbb C\setminus[1,\infty)$, so the Lerch integral
\cite[Eq.~(25.14.5)]{DLMF} applies for all $a,r>0$.
Substitution in \eqref{logkernel} gives
\begin{align*}
 \sum_{o\in V}F^{G,o}_{a,r}(w)
 &=-\frac{a^r}{\Gamma(r)}\sum_{k=1}^D z_k
     \int_0^\infty \frac{u^{r-1}e^{-au}}{1-z_ke^{-u}}\dd u\\
 &=-a^r\sum_{k=1}^D z_k\Phi_{\mathrm L}(z_k,r,a).
\end{align*}
An empty sum is zero. For $r=1$ the identity
$a\Phi_{\mathrm L}(z,1,a)={}_2F_1(a,1;a+1;z)$ holds for $|z|<1$
\cite[Eq.~(25.14.3\_3)]{DLMF}. Both sides are analytic on the slit
plane $\mathbb C\setminus[1,\infty)$ by the Lerch integral and the
principal branch of the Gauss function, since $a+1>0$
\cite[Sec.~15.2(i)]{DLMF}. Analytic continuation
\cite[Sec.~1.10(ii)]{DLMF} therefore gives
\[
 \sum_{o\in V}F^{G,o}_{a,1}(w)
 =-\sum_{k=1}^D z_k\,{}_2F_1(a,1;a+1;z_k).
\]
At $a=1$ the site sum is $\log Z(w)$ by \eqref{sum}.
On a periodic cube each site contributes the same fraction $1/|V|$
of these sums. Section~\ref{sec:counts} evaluates the infinite-lattice
integral directly from local coefficients, without computing zeros.

\subsection{Joint analyticity in temperature and activity}\label{app:complexactivity}
For the cubic lattice, regard the polynomials $a_j(y)$ of
Appendix~\ref{disk} as functions of complex $y$, with physical values
$y=e^{-4K}$ for $K\ge0$. For fixed $a,r>0$ we give a domain on which
the series \eqref{series} defines a holomorphic function of $(y,w)$.
Let $R(y)$ be the larger modulus of the two roots of
$z^2-2(2y-1)z+1=0$. The roots are reciprocal, so $R(y)\ge1$.
Their unordered pair varies continuously with $y$ by the quadratic
formula. On $0\le y\le1$ both roots have modulus one.

By \eqref{poisson}, $|a_j(y)|\le1$ on $0<y\le1$ and hence also at
$y=0$ by continuity. Since $\deg a_j\le3j$, for $z\ne0$ write
\[
 a_j\left(\frac{2+z+z^{-1}}4\right)
 =\sum_{k=-3j}^{3j} c_{jk} z^k .
\]
On the unit circle the polynomial argument is $(1+\cos\theta)/2$.
Fourier orthogonality therefore gives
\[
 |c_{jk}|=\left|\frac1{2\pi}\int_0^{2\pi}
    a_j\left(\frac{1+\cos\theta}{2}\right)e^{-ik\theta}\dd\theta\right|
 \le1 .
\]
Taking $z$ to be a root of modulus $R(y)$ gives
\begin{align*}
 \left|a_j(y)\left(\frac{a}{a+j-1}\right)^r w^j\right|
 &\le |w|^j\sum_{k=-3j}^{3j}|c_{jk}|R(y)^k\\
 &\le(6j+1)\bigl(|w|R(y)^3\bigr)^j .
\end{align*}
On every compact subset of $|w|R(y)^3<1$ the maximum of
$|w|R(y)^3$ is less than one. The resulting summable majorant
gives locally uniform convergence \cite[Sec.~1.9(v), Weierstrass $M$-test]{DLMF}.
On a closed product of two disks inside this domain, apply Cauchy's
integral formula \cite[Eq.~(1.9.30)]{DLMF} in each variable to the
polynomial partial sums. Uniform convergence on the two boundary
circles permits passage to the limit under both integrals.
Expanding the two Cauchy kernels as geometric series on smaller
disks gives a convergent joint power series there.
For real $K\ge0$ this domain contains $|w|<1$.
The value at $w=1$ follows separately from Lemma~\ref{lemma:disk}
and the error bound in Theorem~\ref{error}.

\section{Correlation length and critical exponents}\label{critical}
A uniform field probes the sum of the connected spin correlations.
Varying the activity at one site retains the distance information
needed for the second-moment correlation length.

\paragraph{Variation at one site.}
Fix $K\ge0$. In a finite free cube with site set $V$ containing the
origin $o=0$, let $\langle\cdot\rangle_{V,h}$ denote expectation at
field $h\ge0$. Use the site multipliers $\lambda_i$ and pair factors
$q_{ij}$ in the proof of Lemma~\ref{lemma:disk}. For a site $i\in V$,
let $\deg_V(i)$ count its neighbors in $V$. Vary $\lambda_i$
at fixed $w=e^{-2h}$, keeping all other multipliers and all pair
factors fixed. Evaluate the derivative at
$\lambda_i=e^{-2K\deg_V(i)}$. Write
$\eta_i=\mathbf 1_{\{i\in S\}}$ for the occupation indicator. Since
$\lambda_i\partial_{\lambda_i}W_w(S)=\eta_i W_w(S)$, for every
$i\in V$, including $i=0$,
\begin{align*}
 \lambda_i\partial_{\lambda_i}Q_o(w)
 &=\frac{\sum_{S\subseteq V}\eta_i\eta_o W_w(S)}{Z(w)}
   -\frac{\sum_{S\subseteq V}\eta_o W_w(S)}{Z(w)}
    \frac{\sum_{S\subseteq V}\eta_i W_w(S)}{Z(w)}\\
 &=\langle\eta_i\eta_o\rangle_{V,h}
    -\langle\eta_i\rangle_{V,h}\langle\eta_o\rangle_{V,h}\\
 &=\tfrac14\bigl(\langle\sigma_0\sigma_i\rangle_{V,h}
             -\langle\sigma_0\rangle_{V,h}\langle\sigma_i\rangle_{V,h}\bigr),
\end{align*}
where the last line uses $\eta_i=(1-\sigma_i)/2$. The derivative
with respect to the uniform field sums these contributions, since
$w\partial_w W_w(S)=|S|W_w(S)=\sum_{i\in V}\eta_iW_w(S)$. Thus
\begin{align*}
 \partial_h\langle\sigma_0\rangle_{V,h}
 &=\partial_h\bigl(1-2Q_o(e^{-2h})\bigr)\\
 &=4w\partial_w Q_o(w)\\
 &=4\sum_{i\in V}\lambda_i\partial_{\lambda_i} Q_o(w)\\
 &=\sum_{i\in V}
 \bigl(\langle\sigma_0\sigma_i\rangle_{V,h}
 -\langle\sigma_0\rangle_{V,h}\langle\sigma_i\rangle_{V,h}\bigr).
\end{align*}

\paragraph{Zero field.}
For $x\in\mathbb Z^3$ define the connected spin correlation by
\[
 G_K(x)=\lim_{h\downarrow0}\lim_{V\uparrow\mathbb Z^3}
 \bigl(\langle\sigma_0\sigma_x\rangle_{V,h}
       -\langle\sigma_0\rangle_{V,h}\langle\sigma_x\rangle_{V,h}\bigr).
\]
These limits give the correlation in the plus state
\cite[Sec.~2.1]{DCT16}. For $h>0$ the one-site limit is
$1-2Q_K(e^{-2h})=m_K(h)$ by Lemma~\ref{lemma:disk} and
\eqref{eq:spindensity}.
For $0<K<K_c$ we have $m_*(K)=0$ by nonnegativity of $m_K(h)$
and the definition of $K_c$. This also holds at $K_c$ by
\cite[Cor.~1.5]{ADS15}, which applies to the nearest-neighbor
ferromagnet in dimension three.
Translation invariance gives zero magnetization at every site.
The nearest-neighbor interaction is ferromagnetic and has finite
sum at each site. Thus \cite[Prop.~B.1 and its proof]{ADS15}
gives uniqueness at zero field and monotonicity of the free
two-point functions in the volume. In particular,
\[
 0\le\langle\sigma_0\sigma_x\rangle_{V,0}
 \ \uparrow\ G_K(x) \qquad (V\uparrow\mathbb Z^3).
\]
Nonnegativity follows from monotonicity in $K$ in the same proof,
starting at independent spins.

For $0<K\le K_c$ we now identify the susceptibility in
Theorem~\ref{limits} with the sum of these correlations.
For $h>0$, $\langle\sigma_0\rangle_{V,h}$ increases with the free
volume \cite[Eq.~(2.1)]{DCT16}. To check concavity, suppress the
subscripts $V,h$ for the next calculation. For a function $f$ of
the spins independent of $h$, use the derivative of the normalized
weights from the proof of Proposition~\ref{cost},
\[
 \partial_h\langle f\rangle
 =\sum_{j\in V}\bigl(\langle f\sigma_j\rangle
                        -\langle f\rangle\langle\sigma_j\rangle\bigr).
\]
Applying this identity to the field derivative above gives
\begin{align*}
 \partial_h^2\langle\sigma_0\rangle
 &=\sum_{i\in V}\partial_h\bigl(\langle\sigma_0\sigma_i\rangle
                 -\langle\sigma_0\rangle\langle\sigma_i\rangle\bigr)\\
 &=\sum_{i,j\in V}\bigl(\langle\sigma_0\sigma_i\sigma_j\rangle
       -\langle\sigma_0\sigma_i\rangle\langle\sigma_j\rangle
       -\langle\sigma_0\sigma_j\rangle\langle\sigma_i\rangle\\
 &\hspace{58pt}{}-\langle\sigma_i\sigma_j\rangle\langle\sigma_0\rangle
       +2\langle\sigma_0\rangle\langle\sigma_i\rangle
                    \langle\sigma_j\rangle\bigr)\\
 &\le0 .
\end{align*}
Each summand is nonpositive by \cite[Thm.~2, Eqs.~(2.8), (2.10)]{GHS1970},
since the pair couplings and field are nonnegative and repeated
sites are allowed.

Spin reversal gives $\langle\sigma_i\rangle_{V,0}=0$, so concavity
makes the secant from zero increase as $h\downarrow0$. Let $V$ run
through nested cubes exhausting the lattice. Taking the two suprema
in either order yields
\begin{align*}
 \chi_+(K)
 &=\lim_{h\downarrow0}\frac{m_K(h)}h\\
 &=\sup_{h>0}\sup_V\frac{\langle\sigma_0\rangle_{V,h}}h\\
 &=\sup_V\sup_{h>0}\frac{\langle\sigma_0\rangle_{V,h}}h\\
 &=\sup_V\lim_{h\downarrow0}\frac{\langle\sigma_0\rangle_{V,h}}h\\
 &=\sup_V\left.\partial_h\langle\sigma_0\rangle_{V,h}\right|_{h=0}\\
 &=\sup_V\sum_{x\in V}\langle\sigma_0\sigma_x\rangle_{V,0}\\
 &=\sum_{x\in\mathbb Z^3} G_K(x).
\end{align*}
The last step uses monotone convergence
\cite[Thm.~3.11]{AxlerMIRA} with the summands set to zero outside
$V$. At $K=0$ both sides equal one since $m_0(h)=\tanh h$ and
$G_0(x)=\mathbf 1_{\{x=0\}}$. At $K=K_c$ the sum diverges by
\cite[Prop.~2.2]{DCT16}, because the two-point function in that
proposition equals $G_{K_c}$ when $m_*(K_c)=0$. For $0\le K<K_c$
spin reversal gives the same slope from the left, so the zero-field
susceptibility is $\chi_+(K)$.

\paragraph{Second-moment correlation length.}
For $0\le K<K_c$, write $|x|$ for Euclidean distance in lattice units.
We use the convention of \cite[Sec.~III, p.~7, after Eq.~(14)]{Hasenbusch}
in dimension three,
\[
 \xi_2(K)^2=\frac{\sum_{x\in\mathbb Z^3}|x|^2G_K(x)}
                   {6\sum_{x\in\mathbb Z^3}G_K(x)} .
\]
The three coordinate contributions to the numerator agree by cubic
symmetry. The denominator is positive since $G_K(0)=1$. For
$0<K<K_c$, the interaction has finite range and the lattice is
transitive. Thus \cite[Thm.~2.1(2),(3)]{DCT16} gives a constant
$c>0$ such that $G_K(x)\le e^{-c\|x\|_1}$, where
$\|x\|_1=\sum_{i=1}^3|x_i|$ is graph distance. Since
$|x|\le\|x\|_1=n$ implies $x\in[-n,n]^3$, grouping by distance gives
\begin{align*}
 \sum_{x\in\mathbb Z^3}(1+|x|^2)G_K(x)
 &\le\sum_{n=0}^\infty(1+n^2)e^{-cn}
            \#\{x\in\mathbb Z^3:\|x\|_1=n\}\\
 &\le\sum_{n=0}^\infty(1+n^2)(2n+1)^3 e^{-cn}<\infty .
\end{align*}

\paragraph{Exponent conventions.}
For $J>0$ let $t=(T-T_c)/T_c$, so $K(t)=K_c/(1+t)$.
Use the exponents of \cite[Sec.~IV, Eqs.~(23), (24), (26)]{Hasenbusch}
in the logarithmic sense. Replacing the distance in inverse
temperature by $|t|$ preserves each logarithmic limit since
\[
 \frac{\log|K_c-K(t)|}{\log|t|}
 =1+\frac{\log K_c-\log(1+t)}{\log|t|}\longrightarrow1
 \qquad(t\to0).
\]
Write $c_{\rm sing}(K)$ for the singular part of the dimensionless
specific heat $K^2\partial_K^2\Phi(K,0)$ after subtraction of a fixed
background analytic at $K_c$. When the corresponding logarithmic
limits exist, we define $\alpha,\beta_{\rm mag},\gamma,\nu$ as
$t\downarrow0$ by
\[
 \begin{aligned}
 |c_{\rm sing}(K(t))|&=t^{-\alpha+o(1)},&
 m_*(K(-t))&=t^{\beta_{\rm mag}+o(1)},\\
 \chi_+(K(t))&=t^{-\gamma+o(1)},&
 \xi_2(K(t))&=t^{-\nu+o(1)} .
 \end{aligned}
\]
Here $\nu$ denotes the correlation-length exponent. At criticality
let $e_1=(1,0,0)$ and restrict the decay convention of
\cite[Eq.~(1.5)]{DCPanis} to this axis. Again subject to existence
of the logarithmic limits, define $\delta$ and $\eta$ by
\begin{align*}
 m_{K_c}(h)&=h^{1/\delta+o(1)} &&(h\downarrow0),\\
 G_{K_c}(ne_1)&=n^{-1-\eta+o(1)} &&(n\to\infty,\ n\in\mathbb N).
\end{align*}
Theorem~\ref{limits} determines the zero-field response for each
fixed $K\ge0$. It gives no rate in these limits and no numerical
values for the exponents.

\section{Occupation, connectivity and information}\label{other}
The same cubic occupation probability in Theorem~\ref{pressure}
appears in two problems. We count labelings after random edge failures
and compute the probability that a network admits a call.
For Gaussian estimation the operator is the same and the weights change.

For a finite nonempty graph $G=(V,E)$ we allow the site and edge
factors of Appendix~\ref{disk} to satisfy $\lambda_i>0$ and
$q_{ij}\ge0$. For $w\ge0$ put
\[
 W_w(S)=w^{|S|}\prod_{i\in S}\lambda_i
                 \prod_{\substack{ij\in E\\i,j\in S}}q_{ij}
 \qquad(S\subseteq V)
\]
and retain $Z$, $Q_o$ and $F^{G,o}_{a,r}$ from \eqref{cut}
and \eqref{definition}. The counting identity \eqref{sum} applies
for every $w\ge0$ by Appendix~\ref{app:graphlerch}.
Theorem~\ref{error} applies when the weights reduce to \eqref{cut}.

\subsection{How many labelings survive random edge failures?}\label{app:failures}
We use the two-label random-cluster identity of Fortuin and Kasteleyn
\cite[thesis, Sec.~4.1, Eqs.~(4.4), (4.10)]{FK}.
Delete each edge $e$ independently with probability $d_e\in(0,1]$.
In the notation of the thesis, $q_e=d_e$ and $p_e=1-d_e$.
Let $C$ count the components that remain, including isolated vertices.
A binary labeling agrees along every surviving edge exactly when it
is constant on each component, giving $2^C$ choices. For $S\subseteq V$
let $A_S$ be the event that the labeling with ones on $S$ agrees along
all surviving edges. This event requires precisely that every edge in
$\partial S$ fail. Hence
\begin{align*}
 \E[2^C]
 &=\E\!\left[\sum_{S\subseteq V}\mathbf 1_{A_S}\right]\\
 &=\sum_{S\subseteq V}\mathbb P(A_S)\\
 &=\sum_{S\subseteq V}\prod_{e\in\partial S}d_e\\
 &=Z(1).
\end{align*}
Use the mean of the occupation coefficients over all sites in
\eqref{rule}. By \eqref{sum} and the graph-average bound in
Theorem~\ref{error}, with $m=N+1$,
\begin{align*}
 0&\le P_{N;1,1}(1)-\frac1{|V|}\sum_{o\in V} F_{1,1}^{G,o}(1)\\
 &=P_{N;1,1}(1)-\frac1{|V|}\log\E[2^C]\\
 &\le\frac{0.74881}{m}.
\end{align*}
The midpoint $P_{N;1,1}(1)-0.374405/m$ therefore approximates
$(1/|V|)\log\E[2^C]$ with error at most $0.374405/m$.

For a triangle with $d_e=1/2$ on all three edges, every nonempty
proper subset cuts two edges. Thus
\begin{align*}
 Z(w)&=1+3(1/2)^2w+3(1/2)^2w^2+w^3,\\
 \E[2^C]&=Z(1)\\
 &=1+3/4+3/4+1=7/2.
\end{align*}
At every site the singleton weight gives $a_1=(1/2)^2=1/4$.
For $N=1$ we obtain
\begin{align*}
 P_{1;1,1}(1)
 &=\int_0^1\frac{H_1(x)}x\dd x\\
 &=\int_0^1\left(\frac{x}{1+x^2}
             +\frac14\frac{1-x^2}{(1+x^2)^2}\right)\dd x\\
 &=\left[\frac12\log(1+x^2)+\frac{x}{4(1+x^2)}\right]_0^1\\
 &=\frac{\log2}{2}+\frac18 .
\end{align*}
The resulting interval is
\[
 \frac{\log2}{2}+\frac18-\frac{0.74881}{2}
 \le\frac{\log(7/2)}3\le\frac{\log2}{2}+\frac18 .
\]

\paragraph{From a count to the cubic pressure.}
For a periodic cube of side $L\ge3$ let $C_L$ count the components
when $d_e=e^{-2K}$ for every bond, $K\ge0$. Write $G_L$ for this
cube before deletion and $Z_L$ for its partition function in
\eqref{cut}. By \eqref{sum}, translation invariance and
Lemma~\ref{lemma:disk},
\begin{align*}
 \lim_{L\to\infty}\frac{\log\E[2^{C_L}]}{L^3}
 &=\lim_{L\to\infty}\frac{\log Z_L(1)}{L^3}\\
 &=\lim_{L\to\infty} F_{1,1}^{G_L,o}(1)\\
 &=F^K_{1,1}(1)=\Phi(K,0)-3K .
\end{align*}
Here we take the logarithm of the expected count. Averaging the
logarithm would give $(\log2)\E[C_L]$ before division by $L^3$.

\subsection{Which requests does a network block?}\label{app:admission}
\paragraph{Widom's mixture as a loss network.}
In Kelly's model \cite[Sec.~1.2, Eqs.~(1.2)--(1.5)]{Kelly1991},
each request needs every link of its route. Here each link has
capacity one. Independent Poisson streams supply the requests.
An admitted request holds its links for an independent exponential
time of mean one. A blocked request leaves immediately.

On $G_L$ let a vertex route $i$ represent a primary cell and a bond
route $e$ a secondary cell. For each incidence $i\in e$ create a
separate link shared only by routes $i$
and $e$. A vertex route uses six links and a bond route uses two.
Two vertex routes can run simultaneously, as can two bond routes.
The only conflicts are between a vertex and an incident bond.
These are exactly the exclusions of Widom's mixture
\cite[Sec.~2]{Dickman}.

Fix $0<x<1$ and $K\ge0$. Give vertex routes rate $u=xe^{12K}$ and
bond routes rate $v=e^{4K}-1$, omitting the latter when $K=0$.
Let $S$ and $B$ be the sets of busy vertex and bond routes.
Each route has occupancy zero or one, so the factorials in Kelly's
stationary distribution equal one. On feasible pairs $(S,B)$
the stationary weights are $u^{|S|}v^{|B|}$.
For fixed $S$, the count of available bonds in
Appendix~\ref{details:pressure} gives
\begin{align*}
 \sum_{B:\,(S,B)\ {\rm feasible}}u^{|S|}v^{|B|}
 &=u^{|S|}(1+v)^{3L^3-3|S|-|\partial S|/2}\\
 &=(1+v)^{3L^3}W_x(S).
\end{align*}
Thus the probability that a given vertex route is busy is the
occupation probability $Q_o(x)$ on $G_L$.

Let $p_{K,L}(x)$ be the stationary probability that a request on
this route is admitted. By \cite[Eq.~(1.5)]{Kelly1991}, this is
the probability that all six links are free. The admission rate
equals the departure rate and each busy call departs at rate one.
Consequently
\begin{align*}
 xe^{12K}p_{K,L}(x)&=Q_o(x),\\
 p_K(x):=\lim_{L\to\infty}p_{K,L}(x)
 &=\frac{e^{-12K}}{x}Q_K(x)
 =\frac{e^{-12K}}{x}\rho_1(xe^{12K},e^{4K}-1).
\end{align*}
Lemma~\ref{lemma:disk} gives the limit, and \eqref{widom} identifies
the density. Varying $x$ changes only the vertex rates.

For $a,r>0$, let $R$ have the gamma distribution of shape $r$ and
rate $a$ \cite[Sec.~8.23]{DLMF}. The factor $we^{-t}$ in the
occupation changes the exponential rate from $a-1$ to $a$.
For $0<w\le1$, substitution into \eqref{logkernel} gives
\begin{align*}
 F^K_{a,r}(w)
 &=\frac{a^r}{\Gamma(r)}\int_0^\infty
      t^{r-1}e^{-(a-1)t}we^{-t} e^{12K}p_K(we^{-t})\dd t\\
 &=we^{12K}\E[p_K(we^{-R})].
\end{align*}
At $a=r=1$ we have $\mathbb P(e^{-R}\le x)=e^{\log x}=x$
for $0<x<1$. Thus \eqref{zero} and Theorem~\ref{sharp} give
\begin{align*}
 \Phi(K,0)-3K&=e^{12K}\int_0^1p_K(x)\dd x,\\
 0\le e^{-12K}(U_m(K)-3K)-\int_0^1p_K(x)\dd x
 &=e^{-12K}\bigl(U_m(K)-\Phi(K,0)\bigr)
 <\frac{e^{-12K}\log 2}{m}.
\end{align*}
The integral corresponds to one test request per stationary run
with $x$ chosen uniformly. Pooling arriving requests instead would
weight the runs in proportion to $x$.

At $K=0$ the bond routes are absent, so a vertex route alternates
between idle and busy at rates $x$ and $1$. All bonds fail in the
labeling problem. Both formulas then give
\[
 \int_0^1p_0(x)\dd x=\int_0^1\frac{\dd x}{1+x}
 =\log 2=\frac{\log 2^{L^3}}{L^3}=\Phi(0,0).
\]

\paragraph{Magnetic order and admission at the endpoint.}
At fixed $L$ the same network is defined at $x=1$.
Write $Q_o$ for the occupation on $G_L$. Since
$\partial(V\setminus S)=\partial S$, the map $S\mapsto V\setminus S$
preserves the weight $W_1$ and interchanges busy and idle vertex
routes. Hence for every $L\ge3$,
\[
 p_{K,L}(1)=e^{-12K}Q_o(1)=\tfrac12e^{-12K}.
\]
In the opposite order, first take $L\to\infty$ at fixed $0<x<1$.
Using $h=-\tfrac12\log x$ and Section~\ref{sec:response}, we obtain
\begin{align*}
 \lim_{x\uparrow1} p_K(x)
 &=e^{-12K}\lim_{x\uparrow1}\frac{Q_K(x)}{x}\\
 &=\tfrac12e^{-12K}\lim_{h\downarrow0}e^{2h}(1-m_K(h))\\
 &=\tfrac12e^{-12K}(1-m_*(K)).
\end{align*}
Thus the relative decrease in admission when the volume limit comes
first is exactly the spontaneous magnetization.

\paragraph{When every route rate varies with the load.}
Now return to a general finite network and give each route $i$
a nonempty set of links and rate $x\lambda_i$ at load $x>0$.
Use the same arrival and holding assumptions as above.

Take the routes as vertices. Join two routes if they share a link
and set $q_{ij}=0$ on these edges. A feasible set $S$ of busy routes
contains no adjacent pair. Each route then carries zero or one
request, so the factorials in Kelly's stationary law equal one.
Writing $\mathbb P_x$ for stationary probability at load $x$, we get
\[
 \mathbb P_x(\{S\})=\frac{W_x(S)}{Z(x)}
                   =\frac{\prod_{i\in S}(x\lambda_i)}{Z(x)}
 \qquad(S\text{ feasible}).
\]
Fix a route $i$ and let $\mathcal A_i$ consist of feasible sets in
which all its links are free. Removing $i$ from a feasible set
containing it gives a bijection onto $\mathcal A_i$. Hence
\begin{align*}
 Q_i(x)
 &=\sum_{S\in\mathcal A_i}\frac{W_x(S\cup\{i\})}{Z(x)}\\
 &=x\lambda_i\sum_{S\in\mathcal A_i}\frac{W_x(S)}{Z(x)}\\
 &=x\lambda_i\,\mathbb P_x(\mathcal A_i).
\end{align*}
A test request at an independent time enters with probability
$\mathbb P_x(\mathcal A_i)$. A Poisson arrival sees the same
probability by \cite[Eq.~(1.5)]{Kelly1991}. Equivalently, stationarity
equates the admission rate to the departure rate $Q_i(x)$, since a
busy route completes requests at rate one.

\paragraph{One observation per run.}
For $w>0$ and $a>1$, sample the load $x=wT$, where $T$ now denotes
the random fraction $e^{-U}$ in Appendix~\ref{calculus} at $r=1$.
Since $U$ is exponential with rate $a-1$, for $0<t<1$ we have
\begin{align*}
 \mathbb P(T\le t)
 &=\mathbb P(U\ge-\log t)\\
 &=e^{(a-1)\log t}=t^{a-1}.
\end{align*}
Thus $T$ has density $(a-1)t^{a-2}$. By \eqref{definition}
the mean utilization of route $i$ is
\begin{align*}
 \E[Q_i(wT)]
 &=(a-1)\int_0^1 t^{a-2}Q_i(wt)\dd t\\
 &=\frac{a-1}{a}F_{a,1}^{G,i}(w).
\end{align*}
The factor $1/x$ in the admission probability decreases the weight
parameter by one. The mean blocking probability is
\begin{align*}
 \E[1-\mathbb P_{wT}(\mathcal A_i)]
 &=1-(a-1)\int_0^1t^{a-2}\frac{Q_i(wt)}{wt\lambda_i}\dd t\\
 &=1-\frac{a-1}{w\lambda_i}\int_0^1t^{a-3}Q_i(wt)\dd t\\
 &=1-\frac{F_{a-1,1}^{G,i}(w)}{w\lambda_i}.
\end{align*}

\paragraph{Pooling requests.}
Consider two routes sharing one link, with $\lambda_1=\lambda_2=w=1$.
The empty set and the two singletons give $Z(x)=1+2x$ and
$Q_i(x)=x/(1+2x)$. Either busy state blocks both routes. A test
request in a run sampled uniformly in load ($a=2$) is blocked
with probability
\begin{align*}
 \int_0^1\frac{2x}{1+2x}\dd x
 &=\int_0^1\left(1-\frac1{1+2x}\right)\dd x\\
 &=1-\tfrac12\log3\approx45.1\%.
\end{align*}
For requests pooled across equally long stationary runs,
the mean number offered at load $x$ is proportional to the total
arrival rate $2x$. Dividing by $\int_0^1 2x\dd x=1$ gives the load
density $2x$ among arrivals ($a=3$). The ratio of mean blocked to
mean offered requests is then
\begin{align*}
 \int_0^1 2x\frac{2x}{1+2x}\dd x
 &=\int_0^1\left(2x-1+\frac1{1+2x}\right)\dd x\\
 &=1-1+\tfrac12\log3\approx54.9\%.
\end{align*}

\subsection{How well can we separate overlapping signals?}\label{signal}
Let $d\ge1$ be the number of signals. Here $H$ denotes a real
$d\times d$ matrix whose columns represent the signals. Let $X$ and
$\varepsilon$ be independent standard Gaussian vectors in $\mathbb R^d$.
At strength $w>0$ observe $Y=\sqrt w\,HX+\varepsilon$ and estimate
$X$ by the conditional mean $\widehat X=\E[X\mid Y]$.
Write $L=H^\top H$ and let $I$ be the $d\times d$ identity.
With both input and noise covariance equal to $I$,
\cite[Eq.~(23)]{Guo} gives the error covariance
\[
 \E[(X-\widehat X)(X-\widehat X)^\top]=(I+wL)^{-1}.
\]
Without an observation the best estimate of $X_i$ is zero and
the mean square error is $\E[X_i^2]=1$.

\paragraph{Exponentially decaying signals.}
For $1\le i\le d$ choose distinct decay rates $r_i>0$ and multipliers
$\lambda_i>0$. Represent the signal $\sqrt{2r_i\lambda_i}\,e^{-r_i t}$
for $t\ge0$ by its coordinates in an orthonormal basis of the span
of the signals in $L^2([0,\infty))$. Their Gram matrix has entries
\begin{align*}
 L_{ij}
 &=2\sqrt{r_i r_j\lambda_i\lambda_j}
                       \int_0^\infty e^{-(r_i+r_j)t}\dd t\\
 &=\sqrt{\lambda_i\lambda_j}\,\frac{2\sqrt{r_i r_j}}{r_i+r_j}.
\end{align*}
Take the complete graph on $V=\{1,\ldots,d\}$ and set
$q_{ij}=((r_i-r_j)/(r_i+r_j))^2$ for $i<j$. Let $L_S$ be the principal
submatrix on $S\subseteq V$, with $\det L_\varnothing=1$.
Use the Cauchy determinant \cite[Eq.~(1.3.14)]{DLMF} with the
two lists $(r_i)_{i\in S}$ and $(-r_i)_{i\in S}$. All denominators
are positive. The signs in the second product of differences cancel
the prefactor $(-1)^{|S|(|S|-1)/2}$, so
\begin{align*}
 \det L_S
 &=\prod_{i\in S}(2r_i\lambda_i)
            \det\left[\frac1{r_i+r_j}\right]_{i,j\in S}\\
 &=\prod_{i\in S}(2r_i\lambda_i)
     \frac{\prod_{i<j,\ i,j\in S}(r_i-r_j)^2}
          {\prod_{i\in S}(2r_i)\prod_{i<j,\ i,j\in S}(r_i+r_j)^2}\\
 &=\prod_{i\in S}\lambda_i\prod_{i<j,\ i,j\in S}q_{ij}.
\end{align*}
In particular $\det L>0$, so the signals span $d$ dimensions.
This factorization into site and pair weights uses the special form
of the overlaps.

\paragraph{Occupation and error reduction.}
Since $W_w(S)=w^{|S|}\det L_S=\det((wL)_S)$, the normalized weights
give the finite $L$-ensemble of \cite[p.~3, Prop.~1.1]{BorodinRains}
with matrix $wL$. Its principal minors are nonnegative as required.
The ensemble definition gives the normalizing determinant.
The proposition gives the inclusion probability for the singleton
$\{i\}$. Substituting the Gaussian error covariance gives
\begin{align*}
 Z(w)&=\det(I+wL),\\
 Q_i(w)
 &=[wL(I+wL)^{-1}]_{ii}\\
 &=[(I+wL-I)(I+wL)^{-1}]_{ii}\\
 &=1-[(I+wL)^{-1}]_{ii}\\
 &=1-\E[(X_i-\widehat X_i)^2].
\end{align*}
Thus the occupation probability measures the reduction in mean square
error.

\paragraph{Mutual information.}
At fixed strength, write $\mathcal I(X;Y)$ for the mutual information
in nats. The Gaussian formula \cite[Eq.~(25)]{Guo} and \eqref{sum}
give
\begin{align*}
 \sum_{i=1}^d F_{1,1}^{G,i}(w)
 &=\log Z(w)\\
 &=\log\det(I+wL)\\
 &=2\,\mathcal I(X;Y).
\end{align*}

\paragraph{Two signals.}
Take $r_1=1$, $r_2=4$ and $\lambda_1=\lambda_2=w=1$. The inner
product is $L_{12}=2\sqrt4/(1+4)=4/5$. Inverting $I+L$ gives
the same reduction for either amplitude,
\begin{align*}
 Q_i(1)
 &=1-\frac{2}{2\cdot2-(4/5)^2}\\
 &=1-\frac{50}{84}\\
 &=\frac{17}{42}.
\end{align*}
For two orthogonal unit signals $L=I$ and the reduction is
$1-1/(1+1)=1/2$.

\paragraph{Random strength.}
Return to the $d$ decaying signals. Sample $T$ with density $(a-1)t^{a-2}$ for
$0<t<1$ and $a>1$, independently of $X$ and $\varepsilon$.
Replace $w$ by $wT$ and reveal the strength to the estimator.
Conditioning on $T$ gives the same integral as for route utilization,
\begin{align*}
 1-\E\big[(X_i-\E[X_i\mid Y,T])^2\big]
 &=\E[Q_i(wT)]\\
 &=\frac{a-1}a F_{a,1}^{G,i}(w).
\end{align*}

\paragraph{One Lerch value per eigenvalue.}
Since $L=H^\top H$ is real symmetric, it has an orthonormal basis
of eigenvectors $v_k$, $1\le k\le d$, with eigenvalues
$\ell_k=v_k^\top L v_k=\|Hv_k\|^2\ge0$ \cite[Sec.~1.3(iv)]{DLMF}.
Let $v_k(i)$ denote the $i$th coordinate of $v_k$.
Apply the one-spin calculation of Appendix~\ref{app:spinlerch}
at activity $w\ell_k$ to each term of the spectral decomposition.
For $a,r>0$ and $w\ge0$ this gives
\begin{align*}
 Q_i(w)&=\big[wL(I+wL)^{-1}\big]_{ii}
 =\sum_{k=1}^d v_k(i)^2\frac{w\ell_k}{1+w\ell_k},\\
 F_{a,r}^{G,i}(w)
 &=\sum_{k=1}^d v_k(i)^2\,a^r w\ell_k
      \Phi_{\mathrm L}(-w\ell_k,r,a),\\
 F_{1,1}^{G,i}(w)
 &=\sum_{k=1}^d v_k(i)^2\log(1+w\ell_k).
\end{align*}
This gives the contribution of each amplitude to the sum
$2\mathcal I(X;Y)$ even when the signals overlap.

\paragraph{Integration over all strengths.}
For $0<b<1$ define $L^b=\sum_{k=1}^d\ell_k^b v_kv_k^\top$.
For $a,r>0$ with $a+b>1$ we obtain
\begin{equation}\label{power}
 \int_0^\infty F_{a,r}^{G,i}(w)\,\frac{\dd w}{w^{1+b}}
 =\frac{\pi}{\sin(\pi b)}
    \left(\frac{a}{a+b-1}\right)^r [L^b]_{ii}.
\end{equation}
The spectral sum for $Q_i(wt)$ has nonnegative terms.
Tonelli's theorem
\cite[Thm.~5.28]{AxlerMIRA} therefore permits integration in $w$
first on $(0,\infty)\times(0,1)$, giving
\begin{align*}
 \int_0^\infty F_{a,r}^{G,i}(w)\frac{\dd w}{w^{1+b}}
 &=\frac{a^r}{\Gamma(r)}\sum_{k=1}^d v_k(i)^2
        \int_0^1t^{a-2}(-\log t)^{r-1}\\[-2pt]
 &\hspace{35pt}{}\times\left(\int_0^\infty\frac{wt\ell_k}{1+wt\ell_k}
                                          \frac{\dd w}{w^{1+b}}\right)\dd t .
\end{align*}
For $0<t<1$ and an eigenvalue $\ell>0$, substitute $u=wt\ell$.
The beta integral and reflection
formula \cite[Eqs.~(5.12.3), (5.12.1), (5.5.3)]{DLMF} apply since
$b,1-b>0$ and give
\begin{align*}
 \int_0^\infty\frac{wt\ell}{1+wt\ell}\frac{\dd w}{w^{1+b}}
 &=(t\ell)^b\int_0^\infty\frac{u^{-b}}{1+u}\dd u\\
 &=(t\ell)^b\frac{\Gamma(1-b)\Gamma(b)}{\Gamma(1)}\\
 &=(t\ell)^b\frac{\pi}{\sin(\pi b)} .
\end{align*}
For $\ell=0$ both sides vanish. Since $a+b-1>0$, substituting
$u=-(a+b-1)\log t$ and using \cite[Eq.~(5.2.1)]{DLMF} gives
\begin{align*}
 \frac{a^r}{\Gamma(r)}\int_0^1t^{a+b-2}(-\log t)^{r-1}\dd t
 &=\left(\frac a{a+b-1}\right)^r
      \frac1{\Gamma(r)}\int_0^\infty e^{-u}u^{r-1}\dd u\\
 &=\left(\frac a{a+b-1}\right)^r .
\end{align*}
Consequently,
\begin{align*}
 \int_0^\infty F_{a,r}^{G,i}(w)\frac{\dd w}{w^{1+b}}
 &=\frac{\pi}{\sin(\pi b)}
   \left(\frac a{a+b-1}\right)^r\sum_{k=1}^d v_k(i)^2\ell_k^b\\
 &=\frac{\pi}{\sin(\pi b)}
   \left(\frac a{a+b-1}\right)^r[L^b]_{ii}.
\end{align*}
In particular, $b=1/2$ and $a>1/2$ give the diagonal of the matrix
square root up to the displayed factor.

\section{Pressure, signed error and response}\label{details}
\subsection{Finite cubes and primary-cell occupation}\label{details:pressure}
For Theorem~\ref{pressure} we adapt the counting identity for independent
sets in \cite[pp.~1--2]{Davies} to the weights in \eqref{cut}.
Since $x\partial_x W_x(S)=|S|W_x(S)$, for $0<x\le1$ we have
\begin{align*}
 \sum_{o\in V}Q_o(x)
 &=\frac{1}{Z(x)}\sum_{S\subseteq V}W_x(S)\sum_{o\in S}1\\
 &=\frac{1}{Z(x)}\sum_{S\subseteq V}|S|W_x(S)\\
 &=x\frac{Z'(x)}{Z(x)} .
\end{align*}
For $0<w\le1$, put $x=wt$ in \eqref{definition}. The finite sum gives
\begin{align*}
 \frac1{|V|}\sum_{o\in V}F^{G,o}_{1,1}(w)
 &=\frac1{|V|}\int_0^w\sum_{o\in V}Q_o(x)\frac{\dd x}{x}\\
 &=\frac1{|V|}\int_0^w\frac{Z'(x)}{Z(x)}\dd x\\
 &=\frac1{|V|}\bigl(\log Z(w)-\log Z(0)\bigr).
\end{align*}
At $w=0$ both sides of \eqref{sum} vanish since $Q_o(0)=0$ and $Z(0)=1$.

Fix an integer $L\ge3$. Let $\Phi_L^{\mathrm{per}}$ and
$\Phi_L^{\mathrm{free}}$ denote the pressures per spin on periodic
and free cubes of side $L$. The periodic cube $G$ has $3L^3$ bonds.
With $K,h\ge0$, $w=e^{-2h}$ and $S$ the set of negative spins,
\begin{align*}
 \Phi_L^{\mathrm{per}}(K,h)
 &=\frac1{L^3}\log\sum_{S\subseteq V}
   \exp\bigl(K(3L^3-2|\partial S|)+h(L^3-2|S|)\bigr)\\
 &=3K+h+\frac1{L^3}\log\sum_{S\subseteq V}w^{|S|}e^{-2K|\partial S|}\\
 &=3K+h+F^{G,o}_{1,1}(w)
\end{align*}
by \eqref{cut}, \eqref{sum} and translation invariance. For arbitrary
real $K,h$, let $E_{\mathrm{per}}$ and $E_{\mathrm{free}}$ be the periodic and
free bond sets. For every spin configuration,
\[
 \left|K\sum_{ij\in E_{\mathrm{per}}\setminus E_{\mathrm{free}}}\sigma_i\sigma_j\right|
 \le |K|\,|E_{\mathrm{per}}\setminus E_{\mathrm{free}}|=3|K|L^2 .
\]
Exponentiating and summing the bounds on the weights gives
\[
 e^{-3|K|L^2}\le
 \frac{\exp(L^3\Phi_L^{\mathrm{per}}(K,h))}{\exp(L^3\Phi_L^{\mathrm{free}}(K,h))}
 \le e^{3|K|L^2}.
\]
Thus $|\Phi_L^{\mathrm{per}}(K,h)-\Phi_L^{\mathrm{free}}(K,h)|\le 3|K|/L$.
Each bond of the free cube has exactly one endpoint whose coordinates
sum to an odd integer. Reversing the spins at these sites negates
every bond product. Thus $\Phi_L^{\mathrm{free}}(K,0)=\Phi_L^{\mathrm{free}}(-K,0)$
for every $L$. The pressure comparison also applies when $L$ is odd.

For \eqref{widom}, fix the set $S$ of vertices with occupied primary cells
and sum over secondary cells \cite[Eqs.~(4)--(6), (8), (15)]{Dickman}.
If $e(S)$ counts bonds inside $S$, then $6|S|=2e(S)+|\partial S|$
by summing degrees. The number of available secondary cells is
\begin{align*}
 3L^3-e(S)-|\partial S|
 &=3L^3-\tfrac12(6|S|-|\partial S|)-|\partial S|\\
 &=3L^3-3|S|-\tfrac12|\partial S|.
\end{align*}
For $u=we^{12K}$ and $v=e^{4K}-1$, the resulting weight of $S$ is
\begin{align*}
 u^{|S|}(1+v)^{3L^3-3|S|-|\partial S|/2}
 &=(1+v)^{3L^3}w^{|S|}
    e^{12K|S|-12K|S|-2K|\partial S|}\\
 &=(1+v)^{3L^3}W_w(S).
\end{align*}
The common factor cancels. Translation invariance gives
$\E[|S|]/L^3=Q_o(w)$ under the mixture. Each fixed ball stabilizes,
so Lemma~\ref{lemma:disk} gives \eqref{widom} at
$K=\tfrac14\log(1+v)$ and $w=u/(1+v)^3<1$.
At $u=0$ all primary cells are empty. At $K=0$ we have $v=0$,
so the primary cells are independent and $\rho_1(w,0)=w/(1+w)$.

\subsection{Cosine moments and the finite rule}\label{details:sign}
For Theorem~\ref{error}, let $f$ be analytic on the unit disk with
real Taylor coefficients and $\Re f\ge0$. The Poisson representation
\cite[Cor.~6.15]{ABR} gives a unique finite positive measure $\eta$
on the circle for the harmonic function $\Re f$. If $\Re f$ vanishes
at an interior point, the maximum principle applied to $-\Re f$
\cite[Thm.~1.8]{ABR} gives $\Re f=0$ throughout the disk and we take
the zero measure. Reflection preserves $\Re f$ because
$f(\bar z)=\overline{f(z)}$, so uniqueness makes $\eta$ even.
For $0\le x<1$ the geometric series gives
\begin{align*}
 \mathcal P_x(\theta)
 &=\Re\frac{1+xe^{i\theta}}{1-xe^{i\theta}}\\
 &=1+2\sum_{j\ge1}x^j\cos(j\theta).
\end{align*}
The series converges uniformly in $\theta$ since $\sum_{j\ge1}x^j<\infty$.
On the real radius $f(x)=\Re f(x)$, so
\begin{equation}\label{eq:poissonmoments}
 \begin{aligned}
 f(x)&=\int\mathcal P_x(\theta)\dd\eta(\theta)\\
     &=\int\dd\eta+2\sum_{j\ge1}x^j\int\cos(j\theta)\dd\eta(\theta).
 \end{aligned}
\end{equation}
For $f=M$, the mass is $M(0)=1$ and the coefficient of $x^j$ is
$-2a_j$, proving \eqref{poisson} with $\eta=\nu$.

Set $z=xe^{i\theta}$. To apply Titov's finite sum
\cite[Eq.~(9), $c=1$]{Titov} to the site measure, group the products
$z^k\bar z^\ell$ with $0\le k,\ell<m$ by the difference $j=k-\ell$.
Pairing the groups for $j$ and $-j$ gives
\begin{align*}
 \mathcal P_x(\theta)|1-z^m|^2
 &=(1-x^2)\left|\sum_{k=0}^{m-1}z^k\right|^2\\
 &=(1-x^2)\sum_{k,\ell=0}^{m-1}x^{k+\ell}e^{i(k-\ell)\theta}\\
 &=(1-x^2)\left(\sum_{k=0}^{m-1}x^{2k}
    +2\sum_{j=1}^{m-1}x^j\cos(j\theta)\sum_{\ell=0}^{m-1-j}x^{2\ell}\right)\\
 &=1-x^{2m}+2\sum_{j=1}^{m-1}(x^j-x^{2m-j})\cos(j\theta).
\end{align*}
The off-diagonal sums are empty for $m=1$. By \eqref{poisson}
and the definition of $H_N$ in \eqref{rule},
\begin{align*}
 \int\mathcal P_x(\theta)\frac{|1-z^m|^2}{(1+x^m)^2}\dd\nu(\theta)
 &=\frac{1-x^{2m}-2\sum_{j=1}^{m-1}a_j(x^j-x^{2m-j})}{(1+x^m)^2}\\
 &=1-\frac{2x^m}{1+x^m}
   -2\sum_{j=1}^{m-1}a_j\frac{x^j-x^{2m-j}}{(1+x^m)^2}\\
 &=1-2H_N(x).
\end{align*}
Subtracting this identity from the integral for $M(x)$ and dividing
by two gives \eqref{sign} because
\begin{align*}
 (1+x^m)^2-|1-z^m|^2
 &=1+2x^m+x^{2m}-(1-2x^m\cos(m\theta)+x^{2m})\\
 &=2x^m(1+\cos(m\theta)).
\end{align*}
By Lemma~\ref{lemma:disk}, $0\le Q_o(x)\le x/(1+x)$, so $M(x)\le1$.
Thus \eqref{sign} gives
\begin{align*}
 0\le H_N(x)-Q_o(x)&\le\frac{2x^m M(x)}{(1+x^m)^2}\\
 &\le\frac{2x^m}{(1+x^m)^2}.
\end{align*}
For $0\le w\le1$ and $a,r>0$, the nonnegative weight in
\eqref{definition} therefore gives
\begin{align*}
 0\le P_{N;a,r}(w)-F_{a,r}(w)
 &\le\frac{2a^rw^m}{\Gamma(r)}\int_0^1
        \frac{t^{a+m-2}(-\log t)^{r-1}}{(1+(wt)^m)^2}\dd t\\
 &\le 2w^m\left(\frac{a}{a+m-1}\right)^r
\end{align*}
by dropping the denominator and using the monomial multiplier in
\eqref{series}. For $a=r=1$ and $w>0$, put $x=wt$ in the first bound.
The antiderivative follows from
\begin{align*}
 \frac{\dd}{\dd x}\frac{2x^m}{m(1+x^m)}
 &=\frac{2x^{m-1}(1+x^m)-2x^{2m-1}}{(1+x^m)^2}\\
 &=\frac{2x^{m-1}}{(1+x^m)^2}.
\end{align*}

\paragraph{The hypothesis for graph averages.}
For a finite graph, let $F$ now be the average of $F_{1,1}$ over
its sites. By Lemma~\ref{lemma:disk} and \eqref{series}, $F$ is
analytic on $|z|<1$. The identity $\exp(|V|F(z))=Z(z)$ holds on
$0<z<1$ by \eqref{sum}, hence on the disk by the identity theorem
\cite[Sec.~1.10(ii)]{DLMF}.
Since $Z$ has nonnegative coefficients,
\begin{align*}
 \Re F(z)&=\frac{1}{|V|}\log|Z(z)|\\
         &\le\frac{1}{|V|}\log Z(|z|)\\
         &\le\frac{1}{|V|}\log Z(1)=F(1).
\end{align*}
For a sequence of finite graphs indexed by $n\ge1$, let $a_j^{(n)}$
be the mean occupation coefficients and $F^{(n)}$ the mean transform
at $a=r=1$. Suppose $a_j^{(n)}\to a_j$ for each $j\ge1$.
By \eqref{poisson}, $|a_j^{(n)}|\le1$. For $|z|<1$ the majorant
$\sum_{j\ge1}|z|^j$ permits passage to the limit in both series,
\begin{align*}
 \sum_{j\ge1}a_j^{(n)}z^j&\longrightarrow\sum_{j\ge1}a_jz^j,\\
 F^{(n)}(z)=\sum_{j\ge1}\frac{a_j^{(n)}z^j}{j}
 &\longrightarrow\sum_{j\ge1}\frac{a_jz^j}{j}=F(z).
\end{align*}
On $0<x<1$ the mean occupation divided by $x$ is bounded by $1/(1+x)$
by Lemma~\ref{lemma:disk}. Dominated convergence in \eqref{definition}
gives $F^{(n)}(1)\to F(1)$, so $\Re F(z)\le F(1)$. If only pointwise
convergence of the mean occupations on $(0,1)$ is assumed, the bound
$|a_j^{(n)}|\le1$ permits diagonal extraction of a subsequence on which
all coefficients converge. The first series then represents the given
pointwise limit. Uniqueness of Taylor coefficients makes the result
independent of the subsequence.

\subsection{The field average and its slope}\label{details:response}
\begin{proof}[Proof of Theorem~\ref{limits}]
Fix $K\ge0$. At $h>0$ put $w=e^{-2h}$.
Theorem~\ref{pressure} and the fundamental theorem of calculus give
\begin{equation}\label{eq:spindensity}
\begin{aligned}
 m_K(h)
 &=\partial_h\left(3K+h+\int_0^{e^{-2h}}Q_K(x)\frac{\dd x}{x}\right)\\
 &=1-2w\frac{Q_K(w)}w\\
 &=1-2Q_K(w).
\end{aligned}
\end{equation}
On the periodic cube, $\partial_h\Phi_L^{\mathrm{per}}(K,h)$ likewise
equals $1-2Q_o(w)$, the mean spin at any site $o$.
Lemma~\ref{lemma:disk} gives convergence of these magnetizations
to $m_K(h)$ and $0\le m_K(h)\le1$. Each finite system
has nonnegative pair couplings and a positive common field. Thus the
finite magnetizations are nondecreasing and concave by
\cite[Eq.~(2.5), Thm.~1]{GHS1970}. Their defining inequalities pass
to the pointwise limit. In particular $m_*(K)$ exists.

For $s>0$ the exact and approximate field averages use $a=1+s$ and
$r=2$. In \eqref{definition} put $x=e^{-t/s}$, so
$x^{s-1}\dd x=-e^{-t}\dd t/s$ and $-\log x=t/s$. Since
$\Gamma(2)=\int_0^\infty te^{-t}\dd t=1$,
\begin{align*}
 B_K(s)
 &=1-2s^2\int_0^1 x^{s-1}(-\log x)Q_K(x)\dd x\\
 &=1-2s^2\int_0^\infty e^{-t}\frac ts Q_K(e^{-t/s})\frac{\dd t}{s}\\
 &=\int_0^\infty te^{-t}\bigl(1-2Q_K(e^{-t/s})\bigr)\dd t .
\end{align*}
By \eqref{eq:spindensity} the field here is $t/(2s)$.
The two approximations in a secant use the same nonnegative
remainder in \eqref{sign}. To display the common factor, put
$\Delta(x)=H_N^K(x)-Q_K(x)$ for $0<x<1$ and
$E(s)=B_K(s)-B_{K,N}(s)$. By \eqref{definition}, then $x=e^{-u}$
and $v=(s+m)u$,
\begin{align*}
 0\le E(s)&=2s^2\int_0^1 x^{s-1}(-\log x)\Delta(x)\dd x\\
 &=2s^2\int_0^\infty u e^{-su}\Delta(e^{-u})\dd u\\
 &\le4s^2\int_0^\infty \frac{u e^{-(s+m)u}}{(1+e^{-mu})^2}\dd u\\
 &=4\left(\frac{s}{s+m}\right)^2
 \int_0^\infty\frac{v e^{-v}}{(1+e^{-mv/(s+m)})^2}\dd v\\
 &\le4\left(\frac{s}{s+m}\right)^2
 \int_0^\infty\frac{v e^{-v}}{(1+e^{-v})^2}\dd v
 =\epsilon_N(s).
\end{align*}
Here $m/(s+m)\le1$ and integration by parts gives
\[
 \int_0^\infty\frac{v e^{-v}}{(1+e^{-v})^2}\dd v
 =\left[-\frac{v}{1+e^v}\right]_0^\infty
  +\int_0^\infty\frac{\dd v}{1+e^v}
 =[-\log(1+e^{-v})]_0^\infty=\log 2.
\]

Since $0\le m_K\le1$, dominated convergence \cite[Thm.~3.31]{AxlerMIRA}
in \eqref{berror} gives $B_K(s)\to m_*(K)$ as $s\to\infty$.
At $s=s_N$ the error $\epsilon_N(s_N)=4(\log2)/(1+s_N)^2$ tends to
zero. This proves the first assertion.

Set $g(h)=[m_K(2h)-m_K(h)]/h$ for $h>0$.
By Lemma~\ref{lemma:disk}, $Q_K$ is analytic in the disk,
so \eqref{eq:spindensity} gives differentiability for $h>0$.
The derivative $m'_K$ is nonnegative and nonincreasing by
monotonicity and concavity. Thus
$\ell=\lim_{h\downarrow0}m'_K(h)$ exists in $[0,\infty]$. Extend
$m_K$ continuously from the right by $m_*(K)$ at zero. The mean
value theorem gives
\[
 m'_K(h)\le\frac{m_K(h)-m_*(K)}{h}\le\ell .
\]
Hence $\chi_+(K)=\ell$, also when $\ell=+\infty$. Integrating the
derivative over $[h,2h]$ and setting $v=uh$ gives
\begin{align*}
 g(h)&=\frac1h\int_h^{2h}m'_K(v)\dd v\\
     &=\int_1^2m'_K(uh)\dd u .
\end{align*}
The integrand increases pointwise to $\ell$ as $h\downarrow0$, so
$g(h)\uparrow\chi_+(K)$ by monotone convergence \cite[Thm.~3.11]{AxlerMIRA}. Now \eqref{berror}
gives
\begin{align*}
 S_K(s)
 &=s\int_0^\infty te^{-t}
 \bigl(m_K(t/s)-m_K(t/(2s))\bigr)\dd t\\
 &=s\int_0^\infty te^{-t}\frac{t}{2s}g(t/(2s))\dd t\\
 &=\int_0^\infty\frac{t^2e^{-t}}2g(t/(2s))\dd t .
\end{align*}
The weight has mass $\Gamma(3)/2=1$.
The secant errors satisfy
\begin{align*}
 E(s/2)&=\frac{s^2}2\int_0^\infty u e^{-su/2}\Delta(e^{-u})\dd u\\
 &\ge\frac{s^2}2\int_0^\infty u e^{-su}\Delta(e^{-u})\dd u
 =\tfrac14 E(s),\\
 S_K(s)-S_{K,N}(s)
 &=s\big(E(s/2)-E(s)\big)
 \in[-\tfrac34s\epsilon_N(s),s\epsilon_N(s/2)] .
\end{align*}
Since $m=s_N^2$, the width is
\begin{align*}
 \tfrac34s_N\epsilon_N(s_N)+s_N\epsilon_N(s_N/2)
 &=\frac{3(\log 2)s_N}{(1+s_N)^2}
   +\frac{4(\log 2)s_N}{(1+2s_N)^2}
 \longrightarrow0.
\end{align*}

Applying monotone convergence to the integral for $S_K(s)$ gives
$S_K(s)\uparrow\chi_+(K)$, allowing $+\infty$. The lower bounds
in Theorem~\ref{limits} thus converge to their supremum.
\end{proof}

\section{A uniform lower bound for the angular polynomial}\label{angular}

\begin{lemma}\label{lemma:angular}
For every integer $m\ge1$ and real $\theta$, the polynomial $W_m$
defined after \eqref{alg:weights} satisfies
\[
 m\sin^2(\theta/2)W_m(\theta)\ge-1/40.
\]
\end{lemma}

\begin{proof}
We express the left side of \eqref{alg:lower} as a weighted
average of one function independent of $m$. Let $u$ be the function
in \eqref{alg:u}, so $u_j=u(j/m)$ for $0\le j\le m$.
For $\xi\in\mathbb R$ put
\[
 R(\xi)=\frac{\xi^2}{2}\int_0^1u(t)\cos(\xi t)\dd t .
\]
Use one-sided derivatives from inside $[0,1]$ at the endpoints.
Extend $u$ evenly to $[-1,1]$ and by zero outside. Since $u(1)=0$,
the extension is continuous. The sum
\[
 T(s)=\sum_{j\in\mathbb Z}u((j+s)/m)e^{i(j+s)\theta}
\]
is locally finite, continuous and of period one by reindexing.
At $\theta\in2\pi\mathbb Z$ the lemma holds with left side zero.
Otherwise put $\omega_k=\theta+2\pi k$ for $k\in\mathbb Z$. Setting
$t=(j+s)/m$ gives
\begin{align*}
 \int_0^1 T(s)e^{2\pi iks}\dd s
 &=m\int_{-1}^1 u(t)e^{im\omega_k t}\dd t\\
 &=2m\int_0^1u(t)\cos(m\omega_k t)\dd t
 =\frac{4R(m\omega_k)}{m\omega_k^2}.
\end{align*}
Two integrations by parts give
\[
 2R(\xi)=u'(1)\cos\xi-u'(0)-\int_0^1u''(t)\cos(\xi t)\dd t
\]
with bounded derivatives on $[0,1]$ from \eqref{alg:u}. Thus the Fourier series
converges absolutely and uniformly by comparison with $\sum_{k\ge1}k^{-2}$.
Its continuous sum has the same Fourier coefficients as $T$ by termwise
integration, so Fourier uniqueness identifies the sum with $T$
\cite[Sec.~1.8(i), Uniqueness of Fourier Series]{DLMF}.
Using $T(0)=W_m(\theta)$ and $\sin^2(\omega_k/2)=\sin^2(\theta/2)$ gives
\begin{equation}\label{angular:sum}
 m\sin^2(\theta/2)W_m(\theta)
 =\sum_{k\in\mathbb Z}
 \left(\frac{\sin(\omega_k/2)}{\omega_k/2}\right)^2 R(m\omega_k).
\end{equation}
For $m=1$ and $u(t)=(1-|t|)_+$ the same calculation gives $T(0)=1$
and coefficients $2\int_0^1(1-t)\cos(\omega_k t)\dd t
=2(1-\cos\omega_k)/\omega_k^2$. Again the coefficients are absolutely
summable, so the weights sum to one.

\paragraph{The derivative of the coefficient function.}
By evenness it suffices to bound $R(2x)$ for $x\ge0$. Write
$D(v)=-u'((1+v)/2)$ for $0\le v\le1$ and
$J(x)=\int_0^1D'(v)\sin(xv)\dd v$.
Since $u'(1-t)=u'(t)$ and $D(1)=-u'(0)=2\log2$ by Appendix~\ref{constant},
integration by parts and $v=2t-1$ give
\begin{equation}\label{angular:R}
 \begin{aligned}
 R(2x)&=x\int_0^1(-u'(t))\sin(2xt)\dd t\\
 &=x\sin x\int_0^1D(v)\cos(xv)\dd v\\
 &=2(\log2)\sin^2 x-J(x)\sin x .
 \end{aligned}
\end{equation}
In the derivative of \eqref{alg:u} substitute $e^{-p}$ for the integration
variable. Expand the hyperbolic cosine by monotone convergence
\cite[Thm.~3.11]{AxlerMIRA}, since its terms are nonnegative. Then
\begin{align*}
 D(v)&=4\int_0^\infty\frac{p e^{-3p/2}\cosh(pv/2)}{(1+e^{-p})^3}\dd p
 =\sum_{j\ge0}c_jv^{2j},\\
 c_j&=\frac4{2^{2j}(2j)!}\int_0^\infty
       \frac{p^{2j+1}e^{-3p/2}}{(1+e^{-p})^3}\dd p\\
 &\le\frac{4(2j+1)!}{2^{2j}(2j)!(3/2)^{2j+2}}
 =\frac{16(2j+1)}{3^{2j+2}} .
\end{align*}
Here we used Euler's integral \cite[Eqs.~(5.2.1), (5.4.1)]{DLMF}
at $2j+2>0$. The bound gives radius at least three, so the differentiated
series converges uniformly on $[0,1]$. Since $2p^2e^{-p}$ bounds
the derivative of the integrand, dominated convergence
\cite[Thm.~3.31]{AxlerMIRA} applies to the difference quotients
at $v=1$. Integrating by parts, with vanishing
boundary terms at zero and infinity, yields
\begin{align*}
 2\sum_{j\ge1}j c_j=D'(1)
 &=\int_0^\infty\frac{p^2e^{-p}(1-e^{-p})}{(1+e^{-p})^3}\dd p\\
 &=-\int_0^\infty p^2\frac{\dd}{\dd p}\frac{e^{-p}}{(1+e^{-p})^2}\dd p\\
 &=2\int_0^\infty\frac{p e^{-p}}{(1+e^{-p})^2}\dd p=D(1)=2\log2 .
\end{align*}

\paragraph{A tangent bound at $\pi$.}
For integers $j\ge1$ define the following integrals. Integration by
parts gives the recurrences with $\alpha_0=0$,
\begin{align*}
 \alpha_j&=2j\int_0^1 v^{2j-1}\sin(\pi v)\dd v
 =\frac{2j}{\pi}-\frac{2j(2j-1)}{\pi^2}\alpha_{j-1},\\
 \gamma_j&=-2j\int_0^1 v^{2j}\cos(\pi v)\dd v
 =\frac{2j}{\pi}\alpha_j .
\end{align*}
The integral definitions give $0\le\alpha_j,\gamma_j\le1$.
For the first five indices we use the rational bounds
\[
\begin{array}{c|ccccc}
 j&1&2&3&4&5\\\hline
 \text{lower bound for }c_j&0&0.09736&0.01630&0.002397&0.000329\\
 \text{upper bound for }\alpha_j&0.63663&0.4993&0.3925&0.32&0.269\\
 \text{upper bound for }\gamma_j&0.40529&0.636&0.75&0.814&0.855
\end{array}
\]
For the first row the degree-seven Taylor polynomial of $(1+z)^{-3}$
at zero is a lower bound for $z\ge0$ by the positive eighth derivative.
At $z=e^{-p}$ Euler's integral gives
\begin{align*}
 c_j&\ge\frac{4}{2^{2j}(2j)!}
 \sum_{k=0}^7(-1)^k\binom{k+2}2\frac{(2j+1)!}{(k+3/2)^{2j+2}}\\
 &=8(2j+1)\sum_{k=0}^7\frac{(-1)^k(k+1)(k+2)}{(2k+3)^{2j+2}} .
\end{align*}
For the other rows use $l=3.1415926<\pi<b=3.1415927$
\cite[Eq.~(3.12.1)]{DLMF}. Starting at $\alpha_0^-=\alpha_0^+=0$, round
$\alpha_j^+$ and $2j\alpha_j^+/l$ upwards using
\[
 \alpha_j^-=\frac{2j}b-\frac{2j(2j-1)}{l^2}\alpha_{j-1}^+
 \le\alpha_j\le
 \alpha_j^+=\frac{2j}l-\frac{2j(2j-1)}{b^2}\alpha_{j-1}^-.
\]
Equation~\eqref{alg:log} gives $0.693<\log2<0.69315$, using the first
three positive terms for the lower bound. Subtracting the series
for $J(\pi)$ and $-J'(\pi)$ from multiples of $\sum j c_j=\log2$
leaves nonnegative terms. Keeping indices two through five gives
\begin{align*}
 J(\pi)&=\sum_{j\ge1}\alpha_j c_j
 \le0.63663\log2-\sum_{j=2}^5(0.63663j-\alpha_j)c_j<0.335,\\
 -J'(\pi)&=\sum_{j\ge1}\gamma_j c_j
 \le0.40529\log2-\sum_{j=2}^5(0.40529j-\gamma_j)c_j<0.255 .
\end{align*}

\paragraph{The frequency ranges.}
For $0\le x\le\pi/2$ the cosine integral in \eqref{angular:R} is
nonnegative. On $[\pi/2,\pi]$ put $\delta=\pi-x$. Since $D'\ge0$,
differentiation on the compact interval gives
\begin{align*}
 J''(x)&=-\int_0^1v^2D'(v)\sin(xv)\dd v\le0,\\
 J(x)&\le J(\pi)-\delta J'(\pi)\le0.335+0.255\delta .
\end{align*}
When $0\le\delta\le1/4$, $\sin x=\sin\delta\ge\delta-\delta^3/6
\ge95\delta/96$, so $\delta\le1.011\sin x$. By \eqref{angular:R},
\begin{align*}
 R(2x)&\ge(1.386-0.255\cdot1.011)\sin^2 x-0.335\sin x\\
 &\ge-\frac{0.335^2}{4(1.386-0.255\cdot1.011)}>-1/40 .
\end{align*}
When $1/4\le\delta\le\pi/2$, concavity of sine gives
$\delta\le(\pi/2)\sin x$ and $\sin x\ge95/384>0.247$.
Since $1.386-0.255\pi/2>0.985$ and $2\cdot0.985\cdot0.247>0.335$,
\begin{align*}
 R(2x)&\ge0.985\sin^2x-0.335\sin x\\
 &\ge0.985\cdot0.247^2-0.335\cdot0.247>-1/40 .
\end{align*}

For $x\ge\pi$, integrate the first term of $D'$ explicitly. The table
and coefficient bound give
\begin{align*}
 c_1&\le\log2-\sum_{j=2}^5j c_j<0.45,\\
 \left|J(x)-2c_1\left(-\frac{\cos x}x+\frac{\sin x}{x^2}\right)\right|
 &\le\sum_{j\ge2}c_j\le\frac{16}{3^6}\sum_{k\ge0}\frac{2k+5}{9^k}
 =\frac7{54}.
\end{align*}
On $[\pi,3\pi/2]$, $\sin x,\cos x\le0$, so
$J(x)\ge-0.9/\pi^2-7/54>-0.33$. For $x\ge3\pi/2>4.7$,
Cauchy--Schwarz gives
$|J(x)|\le0.9\sqrt{1+1/4.7^2}/4.7+7/54<0.33$.
In both cases
\[
 R(2x)\ge1.386\sin^2 x-0.33|\sin x|
 \ge-\frac{0.33^2}{4\cdot1.386}>-1/40 .
\]
The weighted average in \eqref{angular:sum} proves the lemma.
\end{proof}

\section{An exponential bound for spontaneous magnetization}\label{magnetic}

\begin{lemma}\label{lemma:exporder}
For the simple cubic lattice, put $K_0=0.253$. Then $K_c<K_0$ and
\[
 1-m_*(K)^2\le
 \exp\left(-\frac{2(K-K_0)}{\tanh K_0}\right)
 \qquad(K\ge K_0).
\]
\end{lemma}

\begin{proof}
We first bound $K_c$ by an infrared estimate. We then adapt the
proof of the differential inequality of Duminil-Copin and Tassion
\cite[Lemma~2.6]{DCT16}. We keep the sum over edges leaving a finite
set and bound it at the fixed coupling $K_0$ throughout the integration.

\paragraph{An upper bound for the critical coupling.}
Take a periodic cube of even side $L\ge4$ with $n=L^3$ sites.
Write $\E$ for expectation at coupling $K>0$ and zero field, and set
$X=n^{-1}\sum_x\sigma_x$. For $k\in[-\pi,\pi]^3$ put
\[
 q(k)=\tfrac13\sum_{j=1}^3\cos k_j,\qquad
 \widehat C(k)=\sum_x e^{ik\cdot x}\E(\sigma_o\sigma_x).
\]
At nonzero frequencies in $(2\pi/L)\mathbb Z^3\cap[-\pi,\pi)^3$,
the infrared bound \cite[Eq.~(11) after Thm.~1.2]{Bjornberg} gives
\[
 \widehat C(k)
 \le\frac{1}{2K\sum_{j=1}^3(1-\cos k_j)}
 =\frac{1}{6K(1-q(k))}.
\]
Indeed, take the torus of side $L$ in \cite[Sec.~1.1]{Bjornberg},
set $\lambda=1$, $\beta=K$ and let the transverse field $\delta$
decrease to zero. The finite trace following \cite[Eq.~(10)]{Bjornberg}
is continuous in $\delta$. At zero the Hamiltonian in
\cite[Eq.~(1)]{Bjornberg} is diagonal, so the time integral on
the left of (11) in that paper contributes the factor $K$. Put
\[
 I=\int_{[-\pi,\pi]^3}\frac{1}{1-q(k)}\,\frac{\dd^3 k}{(2\pi)^3}.
\]
Translation invariance and Fourier inversion at the origin give
\begin{align*}
 \E X^2
 &=\frac1{n^2}\sum_{x,y}\E(\sigma_x\sigma_y)=\frac{\widehat C(0)}n\\
 &=1-\frac1n\sum_{k\ne0}\widehat C(k)
 \ge1-\frac1{6Kn}\sum_{k\ne0}\frac1{1-q(k)}
 \longrightarrow 1-\frac{I}{6K}.
\end{align*}
For the Riemann sum, $1-q(k)\ge 2|k|^2/(3\pi^2)$ by concavity of
$\sin$ on $[0,\pi/2]$. The shell $\|Lk/(2\pi)\|_\infty=j\ge1$
has at most $(2j+1)^3-(2j-1)^3=24j^2+2$ points. Thus shells up to
$\varepsilon L$ contribute at most
$\sum_{1\le j\le\varepsilon L}3(24j^2+2)/(8Lj^2)\le10\varepsilon$
to the normalized sum. The integral over the same neighborhood
tends to zero by integrability of $|k|^{-2}$ in three dimensions,
and the Riemann sums converge away from zero.

For $h>0$ spin reversal and Jensen's inequality give
\begin{align*}
 \Phi_L^{\mathrm{per}}(K,h)-\Phi_L^{\mathrm{per}}(K,0)
 &=n^{-1}\log\E\cosh(nhX)\\
 &\ge n^{-1}\log\cosh(nh\sqrt{\E X^2})\\
 &\ge h\sqrt{\E X^2}-(\log2)/n ,
\end{align*}
since $u\mapsto\cosh(nh\sqrt u)$ has a power series with nonnegative
coefficients. For $K>I/6$, Theorem~\ref{pressure} and the mean
value theorem therefore give
\begin{align*}
 \frac{\Phi(K,h)-\Phi(K,0)}h
 &\ge\liminf_{L\to\infty}\sqrt{\E X^2}\ge\sqrt{1-I/(6K)},\\
 m_*(K)&=\lim_{h\downarrow0}\frac{\Phi(K,h)-\Phi(K,0)}h
 \ge\sqrt{1-I/(6K)}>0.
\end{align*}
Thus $K_c\le I/6$.

\paragraph{Bounding the integral.}
Translation by $(\pi,\pi,\pi)$ modulo $2\pi$ reverses the sign of
$q$. Averaging the two integrands and using monotone convergence gives
\[
 I=\int_{[-\pi,\pi]^3}\frac1{1-q(k)^2}\,\frac{\dd^3k}{(2\pi)^3}
 =\sum_{r=0}^\infty p_r,\qquad
 p_r=\int_{[-\pi,\pi]^3} q(k)^{2r}\,\frac{\dd^3k}{(2\pi)^3}.
\]
In the expansion of $(6q)^{2r}$ each of the three coordinate
directions must occur equally often with either sign to contribute
a constant term. Taking these counts to be $r-j,\ell,j-\ell$ gives
\begin{align*}
 p_r&=\frac1{36^r}\sum_{j=0}^r\sum_{\ell=0}^j
 \frac{(2r)!}{((r-j)!\,\ell!\,(j-\ell)!)^2}\\
 &=\frac{\binom{2r}{r}}{36^r}
 \sum_{j=0}^r\binom rj^2\binom{2j}{j},
\end{align*}
where $\sum_{\ell=0}^j\binom j\ell^2=\binom{2j}j$ by comparing
coefficients of $x^j$ in $(1+x)^j(1+x)^j$.

By the same translation, $p_r$ is twice the integral on $q\ge0$.
For $|t|\le1/2$,
$1-\cos t\ge t^2/2-t^4/24\ge0.489t^2$. Thus on $\|k\|_\infty\le1/2$
we have $q(k)^{2r}\le\exp(-2r\cdot0.489|k|^2/3)$, while outside
that cube $q(k)\le1-0.489/12<0.96$. Extending the Gaussian integral
to $\mathbb R^3$ gives
\begin{align*}
 \sum_{r>225}p_r
 &\le 2\sum_{r>225}\left[
 \int_{\mathbb R^3} e^{-2r\cdot0.489|k|^2/3}\frac{\dd^3k}{(2\pi)^3}
 +0.96^{2r}\right]\\
 &=2\sum_{r>225}\left[
 \left(\frac3{8\pi\cdot0.489r}\right)^{3/2}+0.96^{2r}\right]\\
 &\le\frac4{15}\left(\frac3{8\pi\cdot0.489}\right)^{3/2}
 +\frac{2\cdot0.96^{452}}{1-0.96^2}
 <0.03220+0.000001,
\end{align*}
using $\sum_{r>225}r^{-3/2}\le\int_{225}^\infty t^{-3/2}\dd t$
and $\pi>3.14$. For the initial sum the integer comparison is
\[
 10^5\sum_{r=0}^{225}36^{225-r}\binom{2r}r
       \sum_{j=0}^r\binom rj^2\binom{2j}j
 <148534\cdot36^{225}.
\]
One can verify it by starting at zero and, for $r=0,\ldots,225$,
multiplying the running total by $36$ and adding
$10^5\binom{2r}r\sum_{j=0}^r\binom rj^2\binom{2j}j$.
Thus $I<1.48534+0.03220+0.000001=1.517541<6K_0$.

\paragraph{The sum over edges leaving a set.}
We use the corrected preprint \cite{DCT16} throughout, with unit
strength on each unordered nearest-neighbor bond, inverse temperature
$b$ and field $h$ including the inverse temperature.
For finite $S\subset\mathbb Z^3$ containing $o$, write $C_{S,b}(o,x)$
for the free zero-field correlation $\langle\sigma_o\sigma_x\rangle$
on $S$. With $y\sim x$ denoting neighbors, set
\[
 \varphi_b(S)=\tanh b\sum_{x\in S}\sum_{y\sim x,\ y\notin S}C_{S,b}(o,x).
\]
Duminil-Copin and Tassion identify the supremum of the $b$ for which
some such $S$ has $\varphi_b(S)<1$ with $K_c$
\cite[Sec.~2.1, pp.~9--10, proof of Thm.~2.1]{DCT16}.
Their hypotheses hold because the lattice is transitive and the
interaction is ferromagnetic, translation invariant and of finite range.
Their definition of spontaneous magnetization agrees with ours by
Appendix~\ref{critical}. Thus $\varphi_{K_0}(S)\ge1$.

Let $\Lambda$ be a finite cube containing $S$ and let $n_\Lambda(x)$
count the neighbors of $x$ outside $\Lambda$. For $b\ge K_0$ the
free correlations increase with the coupling by Griffiths' inequality
\cite[proof of Prop.~B.1, after (B.2)]{ADS15}. Hence
\begin{align*}
 \sum_{x\in S}\sum_{y\sim x,\ y\in\Lambda\setminus S}C_{S,b}(o,x)
 &=\sum_{x\in S}\sum_{y\sim x,\ y\notin S}C_{S,b}(o,x)
   -\sum_{x\in S}n_\Lambda(x)C_{S,b}(o,x)\\
 &\ge\frac{\varphi_{K_0}(S)}{\tanh K_0}
   -\sum_{x\in S}n_\Lambda(x)C_{S,b}(o,x)\\
 &\ge\frac1{\tanh K_0}-\sum_{x\in S}n_\Lambda(x)C_{S,b}(o,x).
\end{align*}

\paragraph{Integration at positive field.}
Fix $h>0$. At coupling $b$ use the free cube notation of
Appendix~\ref{critical}, with $\operatorname{Cov}_{\Lambda,h}$ the
corresponding covariance. Write $M_\Lambda(b)=\langle\sigma_o\rangle_{\Lambda,h}$
and set
\[
 c_\Lambda(b)=\frac{M_\Lambda(b)}{\max_{y\in\Lambda}\langle\sigma_y\rangle_{\Lambda,h}},
 \qquad
 \epsilon_\Lambda(b)=\sum_{x\in\Lambda} n_\Lambda(x)
       \operatorname{Cov}_{\Lambda,h}(\sigma_o,\sigma_x).
\]
We now use the proof of \cite[Lemma~2.6, p.~18, before (2.11)]{DCT16}.
For $o\in S\subseteq\Lambda$, let $w_\Lambda(S)$ be the probability
that $S$ is the set disconnected from the ghost in the sum of two
independent sourceless currents at $b,h$
\cite[Def.~2.4 and p.~12]{DCT16}. The ghost edges have weight
parameter $h$ and the internal bonds have parameter $b$.
The bound before (2.11) and the evaluation of (A) and (B) after
(2.11) in that proof give, summing over these $S$,
\begin{align*}
 \frac{\dd}{\dd b} M_\Lambda(b)^2
 &\ge 2c_\Lambda(b)\sum_S w_\Lambda(S)
 \sum_{x\in S}\sum_{y\sim x,\ y\in\Lambda\setminus S}C_{S,b}(o,x),\\
 \sum_S w_\Lambda(S)&=1-M_\Lambda(b)^2,\\
 \sum_S w_\Lambda(S)\sum_{x\in S}n_\Lambda(x)C_{S,b}(o,x)
 &=\epsilon_\Lambda(b).
\end{align*}
The last identity requires the boundary correlations at $b$.
The boundary term in \cite[p.~821]{DCTErr} is $2\epsilon_\Lambda(b)$
in our notation. We retain the factor $c_\Lambda(b)$ until the
integrating-factor estimate.
Substituting our estimate for the sum over edges, with
$\alpha=2/\tanh K_0$, gives
\begin{align*}
 \frac{\dd}{\dd b} M_\Lambda(b)^2
 &\ge c_\Lambda(b)\big[\alpha(1-M_\Lambda(b)^2)-2\epsilon_\Lambda(b)\big],\\
 e^{-\alpha(b-K_0)}
 \frac{\dd}{\dd b}\big[e^{\alpha(b-K_0)}(1-M_\Lambda(b)^2)\big]
 &=\alpha(1-M_\Lambda(b)^2)-\frac{\dd}{\dd b}M_\Lambda(b)^2\\
 &\le\alpha(1-c_\Lambda(b))+2\epsilon_\Lambda(b),
\end{align*}
using $0<c_\Lambda\le1$ and $\epsilon_\Lambda\ge0$.

Here are the details of the adaptation of Remarks~2.2--2.3 of
\cite{DCT16} to $\Lambda_j=[-j,j]^3\cap\mathbb Z^3$ centered at $o$.
Translation and Griffiths' inequality give
\[
 \frac{M_{\Lambda_j}(b)}{M_{\Lambda_{2j}}(b)}
 \le c_{\Lambda_j}(b)\le1.
\]
Both magnetizations tend to $m_b(h)\ge\tanh h>0$.
For $j\ge1$ put $D=\Lambda_j\setminus\Lambda_{j-1}$. Write
$\langle\cdot\rangle_{\boldsymbol h}$ for expectation with site fields
$\boldsymbol h=(h_i)_{i\in\Lambda_j}$. For $t\ge0$ let
$\boldsymbol h(t)$ have entries $t$ on $D$ and $h$ elsewhere, and put
$f(t)=\langle\sigma_o\rangle_{\boldsymbol h(t)}$.
Couple a ghost spin $\sigma_g$ to each site
$i$ with strength $h_i$ and remove the fields. Conditioning on
$\sigma_g=1$ recovers $\langle\cdot\rangle_{\boldsymbol h}$. By spin reversal,
in the new model even spin products have the same means and odd
products have the same means after multiplication by $\sigma_g$.
Since all couplings are nonnegative, Theorem~2 of
\cite[p.~791, Eq.~(2.10)]{GHS1970} with indices $o,i,k,g$
gives the nonpositive third cumulant in Appendix~\ref{critical},
including $i=k$. Differentiating with respect to the layer fields gives
\begin{align*}
 f''(t)&=\sum_{i,k\in D}\left.\partial_{h_i}\partial_{h_k}
              \langle\sigma_o\rangle_{\boldsymbol h}
              \right|_{\boldsymbol h=\boldsymbol h(t)}\le0,\\
 f'(h)&=\sum_{i\in D}\operatorname{Cov}_{\Lambda_j,h}
              (\sigma_o,\sigma_i).
\end{align*}
At $t=0$ deleting the bonds incident to $D$ gives
$f(0)\ge M_{\Lambda_{j-1}}(b)$ by Griffiths' inequality
\cite[p.~466, abstract]{GKS}. Since $0\le n_{\Lambda_j}\le6$
and $n_{\Lambda_j}$ vanishes off $D$, we obtain
\begin{align*}
 0\le\epsilon_{\Lambda_j}(b)
 &\le6f'(h)
 \le\frac6h(f(h)-f(0))\\
 &\le\frac6h\big(M_{\Lambda_j}(b)-M_{\Lambda_{j-1}}(b)\big)
 \longrightarrow0.
\end{align*}
In particular $\epsilon_{\Lambda_j}(b)\le6/h$. Hence, with $\Lambda=\Lambda_j$,
\begin{align*}
 &e^{\alpha(K-K_0)}(1-M_\Lambda(K)^2)-(1-M_\Lambda(K_0)^2)\\
 &\qquad\le\int_{K_0}^K e^{\alpha(b-K_0)}
 [\alpha(1-c_\Lambda(b))+2\epsilon_\Lambda(b)]\dd b
 \longrightarrow0
\end{align*}
by dominated convergence \cite[Thm.~3.31]{AxlerMIRA}. Since $M_\Lambda(b)\to m_b(h)$ by
Appendix~\ref{critical}, the volume limit followed by $h\downarrow0$
gives
\[
 e^{\alpha(K-K_0)}(1-m_*(K)^2)\le1-m_*(K_0)^2\le1 .
\]
\end{proof}

\section{A magnetization bound from three square layers}\label{planes}

\begin{lemma}\label{lemma:planes}
For the simple cubic lattice and $K\ge0.447$,
\[
 1-m_*(K)\le\frac{24}{4\cosh^2(6K)}.
\]
\end{lemma}

\begin{proof}
Put $x=e^{-2K}$ and $a=9/22$. The exponential series gives
\[
 a e^{2K}\ge a\sum_{j=0}^6\frac{(447/500)^j}{j!}>1.00014,
 \qquad x<a<\sqrt2-1 .
\]
We first bound the zero-field mean $p$ at any marked site of a finite
square with exterior spins fixed to $+1$. Let $C(n)$ be the zero-field
spin correlation on $\mathbb Z^2$ at horizontal separation $n\ge1$.
In the notation of Chelkak, Hongler and Mahfouf
\cite[v4, Eqs.~(2.1), (3.1)]{CHM}, $C(n)$ is their $D_n$.
We take $\beta J_e=K$ on every edge, so both angles equal
$\theta=2\arctan x<\pi/4$.
Since $2\theta<\pi/2$, their Theorem~3.6
\cite[v4, p.~17, Eq.~(3.20)]{CHM} gives
\begin{align*}
 \lim_{n\to\infty}\sqrt{C(n)}
 &=(1-\tan^4\theta)^{1/8}\\
 &=\left(1-\frac{16x^4}{(1-x^2)^4}\right)^{1/8}=:f .
\end{align*}

To show $p\ge f$, compare the plus exterior with an arbitrary exterior.
At each site $i$ let $H_i$ and $g_i$ be $K$ times the sum of its
exterior neighbors' spins in these two cases, respectively.
Then $H_i\ge |g_i|$. Take independent spin configurations
$\sigma,\sigma'$ with fields $H,g$, respectively. As in the proof of
Proposition~\ref{cost}, put $U_i=(\sigma_i+\sigma'_i)/2$ and
$V_i=(\sigma_i-\sigma'_i)/2$. The joint exponent, with each internal
bond counted once, is
\[
 2K\sum_{ij}(U_iU_j+V_iV_j)
   +\sum_i\bigl((H_i+g_i)U_i+(H_i-g_i)V_i\bigr).
\]
Its coefficients are nonnegative. At each site $(U_i,V_i)$ ranges
over $(\pm1,0),(0,\pm1)$, so every monomial has nonnegative sum
under counting measure. Expanding the exponential after multiplication
by $U_i$ or $V_i$ gives $\E U_i,\E V_i\ge0$ by absolute convergence.
At the marked site $p\pm\E\sigma'_i\ge0$, so $|\E\sigma'_i|\le p$.
Place two translates of the square with marked sites $n$ steps apart
horizontally. For $n$ larger than the side length no bond joins them.
Conditional on the exterior the two squares are independent, so
$C(n)\le p^2$ by the bound on both conditional means. Taking the
limit gives $p\ge f$.

Now fix the exterior spins of a cube of side $L\ge3$ to $+1$ and
write $\langle\cdot\rangle$ for spin expectation in the cube.
At zero applied field the boundary bonds give nonnegative fields.
For a singleton or pair $A$, write $\sigma_A=\prod_{j\in A}\sigma_j$
and $J_A$ for its coefficient in the exponent. Since all $J_A\ge0$,
the Griffiths inequalities \cite[p.~466, abstract]{GKS} give
\[
 \langle\sigma_i\rangle\ge0,\qquad
 \partial_{J_A}\langle\sigma_i\rangle
 =\langle\sigma_i\sigma_A\rangle
  -\langle\sigma_i\rangle\langle\sigma_A\rangle\ge0 .
\]
For each site $i$ off the top and bottom faces, retain the horizontal
bonds in its layer and the two adjacent layers, including the horizontal
bonds to the fixed exterior. Retain only the two vertical bonds at $i$.
These deletions can only decrease the mean at $i$.

Mark $i$ and its two vertical neighbors. Before we insert the two
vertical bonds these spins are independent with the same mean $p$.
Put $t=\tanh K$. Given the middle spin
$\varepsilon=\pm1$, each outer layer contributes the factor
\[
 \sum_{\eta=\pm1}\frac{1+p\eta}{2}e^{K\varepsilon\eta}
 =\cosh K\,(1+\varepsilon pt).
\]
Let $\Pr$ denote probability in the three layers with the two bonds.
Since $p\ge f$ and both factors decrease in $p$,
\begin{align*}
 \frac{\Pr(\sigma_i=-1)}{\Pr(\sigma_i=1)}
 &=\frac{1-p}{1+p}\left(\frac{1-pt}{1+pt}\right)^2\\
 &\le\frac{1-f}{1+f}\left(\frac{1-ft}{1+ft}\right)^2=:R .
\end{align*}
Hence in the full cube
$\langle\sigma_i\rangle\ge(1-R)/(1+R)$.

Let $\Phi_L^+(K,h)$ be the pressure per spin with this plus exterior.
The $6L^2$ boundary bonds give
$|\Phi_L^+(K,h)-\Phi_L^{\mathrm{free}}(K,h)|\le6K/L$,
so Theorem~\ref{pressure} gives convergence to $\Phi(K,h)$.
The second field derivative is the variance of the total spin
divided by $L^3$. Thus for $h>0$, convexity and nonnegativity on the
two omitted faces give
\begin{align*}
 \frac{\Phi_L^+(K,h)-\Phi_L^+(K,0)}h
 &\ge\partial_h\Phi_L^+(K,0)
 =\frac1{L^3}\sum_i\langle\sigma_i\rangle\\
 &\ge(1-2/L)\frac{1-R}{1+R}.
\end{align*}
Let $L\to\infty$ and then $h\downarrow0$. By convexity the right
derivative is $m_*(K)$, so $1-m_*(K)\le2R/(1+R)$.

Finally set $p_0=357/500$ and $B=149/25$. Since $0<x<a$,
\begin{align*}
 f^8&>1-\frac{16a^4}{(1-a^2)^4}>p_0^8,\\
 r:=\frac{1-f}{1+f}
 &=\frac{1-f^8}{(1+f)^2(1+f^2)(1+f^4)}\\
 &<\frac{16x^4}{(1-a^2)^4(1+p_0)^2(1+p_0^2)(1+p_0^4)}
 <Bx^4 .
\end{align*}
Substituting $t=(1-x)/(1+x)$ gives
\begin{align*}
 R&=r\left(\frac{1-f+x(1+f)}{1+f+x(1-f)}\right)^2\\
  &=r\left(\frac{x+r}{1+xr}\right)^2
  \le Bx^6(1+Bx^3)^2,\\
 4\cosh^2(6K)(1-m_*(K))
 &\le\frac{(1+x^6)^2}{x^6}\frac{2R}{1+R}\\
 &\le2B(1+Ba^3)^2(1+a^6)^2<24 .
 \qedhere
\end{align*}
\end{proof}

\section{Conditioning and the sharp constant}\label{app:sharp}
In this appendix $K\ge0$. Use $F=F^K_{1,1}$ and the measure $\rho$
from Appendix~\ref{constant}. Let $\lambda$ be normalized Lebesgue
measure on the circle. Write $s(\theta)=\sin^2(\theta/2)$ and
\[
 c(K)=\frac{1}{4\cosh^2(6K)}
     =\frac{1}{e^{12K}+2+e^{-12K}}.
\]
We first obtain two bounds on $\rho$ and then compare their sizes.

\begin{lemma}\label{lemma:sub}
For the simple cubic lattice,
\[
 \dd\rho\ge c(K)s\dd\lambda,\qquad
 \int\frac{\dd\rho}{s}\le1-m_*(K).
\]
\end{lemma}
\begin{proof}
Take a periodic cube of even side $L\ge4$ with $n=L^3$ primary
cells. Sum over secondary-cell occupations as in Appendix~\ref{details:pressure}.
At $w=1$ the set $S$ of vertices with occupied primary cells has weight $W_1(S)$ up
to a common factor. Call a vertex even when the sum of its
coordinates is even, and odd otherwise. Every bond has one endpoint
of each parity. Conditional on the even sites, the odd occupations
are independent. If the odd vertex $i$ has $j_i$ occupied neighbors,
occupying $i$ changes the number of disagreeing bonds by $6-2j_i$.
The conditional odds $v_i$ and their variance factor satisfy
\begin{align*}
 v_i&=e^{-2K(6-2j_i)},\qquad 0\le j_i\le6,\\
 \frac{v_i}{(1+v_i)^2}
 &=\frac{1}{4\cosh^2(K(6-2j_i))}\ge c(K).
\end{align*}
For $z=R e^{i\theta}$, $0<R<1$, we therefore have
\begin{align*}
 \left|\frac{1+v_i z}{1+v_i}\right|^2
 &=\frac{(1+R v_i)^2-4Rv_i s(\theta)}{(1+v_i)^2}\\
 &\le 1-4Rc(K)s(\theta),\\
 \left|\frac{Z(z)}{Z(1)}\right|
 &=\left|\E\left[z^{\#\{i\in S:\ i\ {\rm even}\}}
              \prod_{i\ {\rm odd}}\frac{1+v_i z}{1+v_i}\right]\right|\\
 &\le (1-4Rc(K)s(\theta))^{n/4}.
\end{align*}
Here the expectation is over the even occupations at $w=1$.
Taking logarithms, dividing by $n$ and using \eqref{sum} in the
disk as in Appendix~\ref{details:sign} gives
\begin{align*}
 F(1)-\Re F(z)
 &=\lim_{\substack{L\to\infty\\L\ {\rm even}}}
       \frac1n\log\frac{Z(1)}{|Z(z)|}\\
 &\ge-\tfrac14\log(1-4Rc(K)s(\theta))
 \ge Rc(K)s(\theta).
\end{align*}
Since $F(1)-\Re F$ is the Poisson integral of the finite measure
$\rho$, \cite[Thm.~6.9(a)]{ABR} gives weak convergence of
$(F(1)-\Re F(R e^{i\theta}))\dd\lambda$ to $\rho$ as $R\uparrow1$.
Testing on nonnegative continuous functions proves
the first inequality. For the second, \eqref{eq:spindensity} gives
$\lim_{x\uparrow1}2Q_K(x)/x=1-m_*(K)$. Use the first three lines of
\eqref{alg:mass} to obtain
\[
 \int\frac{\dd\rho}{s}
 \le\lim_{x\uparrow1}\frac{1}{1-x}\int_x^1\frac{2Q_K(t)}{t}\dd t
 =1-m_*(K).\qedhere
\]
\end{proof}

\begin{lemma}\label{lemma:bridge}
For every $K\ge0$, $1-m_*(K)\le24c(K)$.
\end{lemma}
\begin{proof}
Let $K_0=0.253$ as in Lemma~\ref{lemma:exporder}, and put $K_1=0.447$.
The numerical comparisons below follow from the rational bounds
\[
 e^{0.506}<1.6587,\qquad 2<e^{0.894}<2.445,\qquad
 e^{-0.78279}<0.45716 .
\]
For each exponent $t$, substitute it in
$\big|e^t-\sum_{j=0}^9 t^j/j!\big|\le 3/10!$,
which follows from Taylor's theorem for $|t|\le1$ and $e<3$.
For $0\le K\le K_0$,
\begin{align*}
 \frac{1-m_*(K)}{c(K)}
 &\le\frac1{c(K_0)}
 = (e^{0.506})^6+2+(e^{0.506})^{-6}\\
 &\le1.6587^6+3<24.
\end{align*}
Lemma~\ref{lemma:planes} covers $K\ge K_1$.

It remains to consider $K_0\le K\le K_1$. Since
\[
 \frac2{\tanh K_0}
 =2+\frac4{e^{0.506}-1}>2+\frac4{0.6587}>8.07,
\]
Lemma~\ref{lemma:exporder} gives
\[
 1-m_*(K)^2\le
 \exp\left(-\frac{2(K-K_0)}{\tanh K_0}\right)
 \le g(K),\qquad g(K)=e^{-8.07(K-K_0)} .
\]
The function $g/c$ is convex since
\[
 \frac{g(K)}{c(K)}
 =e^{8.07 K_0}\big(e^{3.93K}+2e^{-8.07K}+e^{-20.07K}\big).
\]
The function $1+\sqrt{1-g(K)}$ is concave since $1-g$ is nonnegative
and concave and square root is increasing and concave. It therefore
suffices to check $g/c\le24(1+\sqrt{1-g})$ at the endpoints. At $K_0$
this follows from $g(K_0)=1$ and $1/c(K_0)<24$. At $K_1$ we have
\begin{align*}
 g(K_1)&=(e^{-0.78279})^2<0.45716^2<0.209,\\
 \frac1{c(K_1)}&=(e^{0.894})^6+2+(e^{0.894})^{-6}
 <2.445^6+2+2^{-6}<216,\\
 \frac{g(K_1)}{c(K_1)}&<0.209\cdot216<24(1+0.889)
 <24\big(1+\sqrt{1-g(K_1)}\big).
\end{align*}
Since $m_*(K)\ge0$, rationalizing now gives
\[
 1-m_*(K)
 \le 1-\sqrt{1-g(K)}
 =\frac{g(K)}{1+\sqrt{1-g(K)}}\le24c(K).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sharp}]
Let $A,B$ be the first and smallest differences of Appendix~\ref{constant},
so $A=m(1-u_1)\ge B>0.831$. Set
\[
 D=\min\left\{\frac1{40},\frac{(A-B)^2}{4A}\right\}.
\]
Lemma~\ref{lemma:angular} and \eqref{alg:lower} give $msW_m\ge-D$.
If $A\ge1.16$, then $23D\le23/40<1.16/2\le A/2$. Otherwise
\[
 23D\le\frac{23A}{4}\left(1-\frac BA\right)^2
 \le\frac{23A}{4}\left(1-\frac{0.831}{1.16}\right)^2<\frac A2 .
\]
Since $s=(1-\cos\theta)/2$ and $\lambda$ is normalized,
orthogonality of the cosine functions gives
\[
 m\int sW_m\dd\lambda=\frac m2(1-u_1)=\frac A2 ,
\]
including $m=1$, when $u_1=0$. Lemma~\ref{lemma:sub} gives a positive
measure $\rho-c(K)s\lambda$ without an atom at zero. Applying the
pointwise bound only to this measure and using
Lemma~\ref{lemma:bridge}, we obtain
\begin{equation}\label{positivewave}
\begin{aligned}
 m\int W_m\dd\rho
 &=c(K)\frac A2+
 \int msW_m\,\frac{\dd\rho-c(K)s\dd\lambda}{s}\\
 &\ge c(K)\frac A2-D\left(\int\frac{\dd\rho}{s}-c(K)\right)\\
 &\ge c(K)\frac A2-D(1-m_*(K)-c(K))\\
 &\ge c(K)(A/2-23D)>0 .
\end{aligned}
\end{equation}
The signed estimate of Theorem~\ref{error} and \eqref{alg:wave} yield
\[
 0\le m\big(U_m(K)-\Phi(K,0)\big)
 =\log 2-m\int W_m\dd\rho<\log 2 .
\]
For the opposite bound use the paired differences preceding
\eqref{alg:lower}. Taking absolute values before summing gives
\begin{align*}
 |msW_m|
 &\le A+\sum_{1\le j<m/2}\Delta_j
 =2A-B\le4\log 2-0.831<2,\\
 0<\log 2-m\big(U_m(K)-\Phi(K,0)\big)
 &=m\int W_m\dd\rho
 \le 2\int\frac{\dd\rho}s
 \le 2(1-m_*(K))\le48c(K).
\end{align*}
As $K\to\infty$ the last bound tends to zero independently of $m$.
Thus $(\log 2)/m$ is the supremum of the error at each $m$. Subtracting
half this width proves both assertions for $C_N$.
\end{proof}

\section{Boundary conditions, planar reduction and convexity}\label{app:geometry}

For $\boldsymbol K=(K_1,K_2,K_3)\in\mathbb R^3$ let $\boldsymbol k$
have entries $k_i=|K_i|$, $i=1,2,3$. On the graph $G$ induced by
$n\ge1$ sites $V\subset\mathbb Z^3$, write $E_i$ for the bonds
parallel to the coordinate vector $e_i$. At zero field set
\[
 X_i(\sigma)=\sum_{pq\in E_i}\sigma_p\sigma_q,\qquad
 \Phi_V(\boldsymbol K,0)=\frac1n\log
 \sum_{\sigma\in\{\pm1\}^V}\exp\left(\sum_{i=1}^3 K_i X_i(\sigma)\right).
\]
The limit $\Phi(\boldsymbol K,0)$ below gives the partition function
per site $e^{\Phi(\boldsymbol K,0)}$ of \cite[Eq.~(2)]{Viswanathan}.

\paragraph{The volume limit.}
Let $B$ be the set of sites in $V$ with a neighbor outside $V$
and $b=|B|$. We require only $b/n\to0$, as on the van Hove
sequences in \cite[Sec.~3.1]{Viswanathan}. Set
$\epsilon_i=-1$ if $K_i<0$ and $1$ otherwise. For $p=(p_1,p_2,p_3)$,
$\tau_p=\sigma_p\prod_{i=1}^3\epsilon_i^{p_i}$ is a bijection and
$K_i\sigma_p\sigma_{p+e_i}=k_i\tau_p\tau_{p+e_i}$.
Use $d_e=e^{-2k_i}$ on $E_i$ in \eqref{cut} and write
$F^{\boldsymbol k}_{1,1}$ for the lattice transform at the origin.
With $S=\{p:\tau_p=-1\}$, identity \eqref{sum} in the proof of
Theorem~\ref{pressure} gives
\begin{align*}
 \Phi_V(\boldsymbol K,0)
 &=\frac1n\log\sum_{S\subseteq V}
   \exp\left(\sum_{i=1}^3 k_i(|E_i|-2|\partial S\cap E_i|)\right)\\
 &=\sum_{i=1}^3 k_i\frac{|E_i|}n+\frac1n\log Z(1)\\
 &=\sum_{i=1}^3 k_i\frac{|E_i|}n+\frac1n\sum_{o\in V}F^{G,o}_{1,1}(1).
\end{align*}
For fixed $j\ge1$, the occupation coefficient $a_j^{G,o}$ equals its
lattice value $a_j^{\boldsymbol k}$ by Lemma~\ref{lemma:disk} unless
$o$ lies within $j$ steps of $B$. Each boundary site accounts for
at most $(2j+1)^3$ such sites. By \eqref{poisson} both coefficients
have modulus at most one, so
\[
 \left|\frac1n\sum_{o\in V}a_j^{G,o}-a_j^{\boldsymbol k}\right|
 \le\frac1n\sum_{o\in V}|a_j^{G,o}-a_j^{\boldsymbol k}|
 \le 2(2j+1)^3 b/n\longrightarrow0 .
\]
Appendix~\ref{details:sign} thus gives convergence of the mean
transform at one. Only sites in $B$ can lack a forward bond,
so $0\le n-|E_i|\le b$. We obtain
\begin{equation}\label{eq:anisotropic}
 \Phi(\boldsymbol K,0)=\lim_{b/n\to0}\Phi_V(\boldsymbol K,0)
 =\sum_{i=1}^3 k_i+F^{\boldsymbol k}_{1,1}(1).
\end{equation}

\paragraph{Boundary weights.}
Keep the bonds internal to $I=V\setminus B$. For spins $\sigma$ on $I$
and $\eta$ on $B$, let $W(\sigma,\eta)\ge0$ replace the remaining
Boltzmann factors. Suppose $|\log\sum_\eta W(\sigma,\eta)|\le r_V=o(n)$
uniformly in $\sigma$. Summing first over $\eta$ bounds the resulting
pressure $\Phi_V^W$ for $n>b$,
\[
 e^{-r_V}\le
 \frac{\exp(n\Phi_V^W)}{\exp((n-b)\Phi_I(\boldsymbol K,0))}
 \le e^{r_V},\qquad
 \left|\Phi_V^W-\frac{n-b}{n}\Phi_I(\boldsymbol K,0)\right|
 \le\frac{r_V}n .
\]
Every boundary site of $I$ neighbors $B$, so its boundary fraction is
at most $6b/(n-b)\to0$. Thus $\Phi_V^W\to\Phi(\boldsymbol K,0)$.
For any nonempty set $\mathcal B$ of boundary assignments as in
\cite[Eq.~(4)]{Viswanathan}, take $W=e^R$ on $\mathcal B$ and zero
elsewhere. If $|R|\le cb$ for fixed $c$, then
\[
 -cb\le\log|\mathcal B|-cb\le\log\sum_\eta W(\sigma,\eta)
 \le\log|\mathcal B|+cb\le(\log2+c)b .
\]
Fixed exterior spins and periodic or twisted bonds contribute only
$O(b)$ terms of bounded size to $R$.

\paragraph{Primary-cell occupation.}
On a periodic cube of side $L\ge3$ take $n=L^3$. In Widom's binary
mixture give species~1 activity $u=w\exp(4\sum_i k_i)$ and species~2
activity $v_i=e^{4k_i}-1$ on bonds in direction $i$. Let $S$ index
the occupied primary cells and write
$c_i=|\partial S\cap E_i|$ with $E_i$ now periodic. Each site has
two bonds in direction $i$, so the count in
Appendix~\ref{details:pressure} gives $n-(2|S|-c_i)/2-c_i
=n-|S|-c_i/2$ available secondary cells. Relative to the empty set,
\begin{align*}
 u^{|S|}\prod_i(1+v_i)^{-|S|-c_i/2}
 &=w^{|S|}\prod_i e^{4k_i|S|-4k_i(|S|+c_i/2)}\\
 &=w^{|S|}\prod_i e^{-2k_i c_i}=W_w(S).
\end{align*}
Every fixed weighted ball stabilizes. By Lemma~\ref{lemma:disk},
the limiting mean fraction of occupied primary cells for $0\le w<1$
is the occupation probability in $F^{\boldsymbol k}_{1,1}$.

\paragraph{Symmetry and convexity.}
Permuting axes in a free cube permutes the $X_i$, so $\Phi$ and
$e^\Phi$ are symmetric in $\boldsymbol K$. For $\boldsymbol q\in\mathbb R^3$,
the directional derivative $D_{\boldsymbol q}$ multiplies each spin
weight by $Y=\sum_i q_iX_i$. With $\E$ denoting spin expectation,
\begin{align*}
 D_{\boldsymbol q}\Phi_V&=\frac1n\E Y,\\
 D_{\boldsymbol q}^2\Phi_V
 &=\frac1n\big(\E Y^2-(\E Y)^2\big)
 =\frac1n\E[(Y-\E Y)^2]\ge0,\\
 D_{\boldsymbol q}^2 e^{\Phi_V}
 &=e^{\Phi_V}\big(D_{\boldsymbol q}^2\Phi_V+(D_{\boldsymbol q}\Phi_V)^2\big)
 \ge0 .
\end{align*}
The convexity inequalities on every line pass to the pointwise limit.
This proves joint convexity, including \cite[Eq.~(15)]{Viswanathan}.

\paragraph{Planar reduction.}
By symmetry take $K_3=0$. By \eqref{eq:anisotropic} and the boundary
estimate we can use periodic cubes with couplings $(k_1,k_2,0)$.
The $L$ layers are independent \cite[Eqs.~(9)--(12)]{Viswanathan}.
For $s,t\in\{\pm1\}^L$ with $s_{L+1}=s_1$, Onsager's transfer
matrix \cite[p.~121, after Eq.~(29)]{Onsager1944} is
\[
 A_{st}=\exp\left(k_2\sum_{j=1}^L s_js_{j+1}
                       +k_1\sum_{j=1}^L s_jt_j\right).
\]
Let $D$ be diagonal with $D_{ss}=\exp(k_2\sum_j s_js_{j+1})$.
The matrix $C=(e^{k_1 xy})_{x,y=\pm1}$ has eigenvalues
$e^{k_1}\pm e^{-k_1}\ge0$. Thus
$D^{-1/2}AD^{1/2}=D^{1/2}C^{\otimes L}D^{1/2}$ is positive
semidefinite. If $\lambda_L$ is the largest eigenvalue of $A$,
summing cyclically over rows gives the single-layer spin sum
$\operatorname{tr}(A^L)$, between $\lambda_L^L$ and
$2^L\lambda_L^L$. Consequently the periodic pressure satisfies
\begin{align*}
 0\le\Phi_L^{\mathrm{per}}((k_1,k_2,0),0)-\frac{\log\lambda_L}{L}
 &=\frac1{L^3}\log\left[(\operatorname{tr}(A^L))^L\right]
      -\frac{\log\lambda_L}{L}\\
 &=\frac1{L^2}\log\frac{\operatorname{tr}(A^L)}{\lambda_L^L}
 \le\frac{\log2}{L}.
\end{align*}
For $k_1,k_2>0$ Onsager's zero-field formula
\cite[p.~138, Eqs.~(105), (108)]{Onsager1944} with
$H=k_1$, $H'=k_2$ therefore gives
\begin{align*}
 \Phi((K_1,K_2,0),0)
 &=\lim_{L\to\infty}\frac{\log\lambda_L}{L}\\
 &=\log2+\frac1{2\pi^2}\int_{[0,\pi]^2}
 \log\left(\prod_{i=1}^2\cosh(2k_i)
 -\sum_{i=1}^2\sinh(2k_i)\cos\theta_i\right)\dd\theta_1\dd\theta_2 .
\end{align*}
The formula extends by continuity to $k_1k_2=0$. There the logarithm's
argument is at least $e^{-2(k_1+k_2)}>0$, and $|X_i|\le n$ gives
$|\partial_{K_i}\Phi_V|\le1$ uniformly in $V$.

\section{Two temperature expansions from one set of coefficients}\label{app:series}
The occupation polynomials $a_j(y)$ determine both temperature
expansions of the partition function per spin. In this appendix
$v=\tanh K$ is the high-temperature variable. For $K\ge0$ put
\[
 y=e^{-4K}=\left(\frac{1-v}{1+v}\right)^2,\qquad
 \mathcal Z_{\rm high}(v)=\frac{e^{\Phi(K,0)}}{2\cosh^3 K},\qquad
 \mathcal Z_{\rm low}(y)=\frac{e^{\Phi(K,0)}}{e^{3K}} .
\]
We follow Viswanathan et al.~\cite[Sec.~3.4, Eqs.~(13)--(14)]{Viswanathan},
with $y$ in place of their $u$. Fix an integer $D\ge1$. We adapt the
expansions of Li et al.~\cite[Appendix~C, Eqs.~(C.1), (C.6)]{Li2026}
to the input of Theorem~\ref{pressure}.

\subsection{High temperature}
Use the triangular relation \eqref{triangular} to compute
$\mu_j$ from $a_1,\ldots,a_j$. Since $e^K/\cosh K=1+v$,
\eqref{direct:tail} gives
\begin{align*}
 \log\mathcal Z_{\rm high}(v)
 &=\Phi(K,0)-\log2-3\log\cosh K\\
 &=3\log(1+v)-\sum_{j\ge1}\frac{\mu_j}{2j}.
\end{align*}
For each fixed $j\ge1$, take a periodic cube of side $L>2j+1$.
Its moment equals $\mu_j$ by Appendix~\ref{direct:moments}.
Since $0<y\le1$, Li et al.~\cite[Eq.~(7.6)]{Li2026} give, with
their polynomial $\operatorname{Pal}_j$,
\begin{align*}
 \mu_j
 &=2\left(\frac{1-y}{4}\right)^j\operatorname{Pal}_j(y)\\
 &=2\left(\frac{v}{(1+v)^2}\right)^j
    \operatorname{Pal}_j\!\left(\frac{(1-v)^2}{(1+v)^2}\right)
 =O(v^j)\qquad(v\downarrow0).
\end{align*}
To control all omitted terms together, use the monotonicity of
$\mu_j/\beta_j$ from the proof of Proposition~\ref{cost}. It gives
\begin{align*}
 0\le\sum_{j>D}\frac{\mu_j}{2j}
 &\le\frac{\mu_{D+1}}{\beta_{D+1}}\sum_{j>D}\frac{\beta_j}{2j}\\
 &=\frac{R_D}{\beta_{D+1}}\,\mu_{D+1}=O(v^{D+1}).
\end{align*}
The reduced logarithm is analytic for $|v|<1/288$ by the
even-subgraph expansion in \cite[Lemmas~C.1--C.2, pp.~41--44]{LiI},
since the cubic boxes have maximum degree six and $8\cdot6^2=288$.
Hence the one-sided estimate determines its Taylor coefficients.
For $1\le n\le D$ we obtain
\begin{equation}\label{series:high}
 [v^n]\log\mathcal Z_{\rm high}(v)
 =\frac{3(-1)^{n+1}}n-\sum_{j=1}^n\frac{[v^n]\mu_j}{2j}.
\end{equation}

\subsection{Low temperature}
Fix the exterior spins of a cube $\Lambda_L=\{1,\ldots,L\}^3$
to $+1$. For $S\subseteq\Lambda_L$, count the boundary bonds in
the whole lattice, including those to the exterior. With $e(S)$
the number of internal bonds of $S$, set
\[
 p(S)=|\partial S|/2=3|S|-e(S),\qquad
 Z_L^+(w,y)=\sum_{S\subseteq\Lambda_L} w^{|S|}y^{p(S)} .
\]
For each integer $s\ge1$, the coefficient of $y^s$ in
$\log Z_L^+(w,y)$ is a polynomial in $w$ of degree at most
$\lfloor(s/3)^{3/2}\rfloor$ \cite[proof of Lemma~G.1]{Li2026}.
Indeed, let $P_i$ count the lines parallel to axis $i$ that meet
a nonempty $S$, for $i=1,2,3$. Each contributes at least two
boundary bonds in that direction. The discrete projection bound
$|S|^2\le P_1P_2P_3$ proved there gives
\[
 p(S)\ge P_1+P_2+P_3\ge3(P_1P_2P_3)^{1/3}\ge3|S|^{2/3}.
\]
In the expansion of the logarithm in $Z_L^+-1$, a product from
nonempty sets $S_1,\ldots,S_b$ of total degree
$s=\sum_{i=1}^b p(S_i)$ in $y$ therefore satisfies
\begin{align*}
 b&\le s/3,\\
 \sum_{i=1}^b |S_i|
 &\le\sum_{i=1}^b(p(S_i)/3)^{3/2}\\
 &\le (s/3)^{1/2}\sum_{i=1}^b p(S_i)/3=(s/3)^{3/2}.
\end{align*}
Thus setting $w=1$ at each fixed $y$-degree requires only a finite sum.

Let $Q_{L,i}^+$ denote the occupation probability at $i\in\Lambda_L$
for the weights in $Z_L^+$. The counting identity in the proof of
Theorem~\ref{pressure} gives, for fixed $j\ge1$,
\begin{align*}
 \frac{j}{L^3}[w^j]\log Z_L^+(w,y)
 &=\frac1{L^3}\sum_{i\in\Lambda_L}[w^j]Q_{L,i}^+(w,y)\\
 &\longrightarrow a_j(y)
\end{align*}
coefficientwise in $y$. In fact, the connected supports in the
proof of Lemma~\ref{lemma:disk} still apply, since the site factor
is $y^3$ even on the faces and the internal pair factor is $1/y$.
Each support contains $i$ and at most $j$ sites. When the radius-$j$
ball lies in the cube the coefficient is $a_j(y)$. For $L>2j$
at most $L^3-(L-2j)^3$ sites remain, and their coefficients range
over finitely many polynomials since there are only finitely many
intersections of that ball with the translated cubes.

To identify the limit at $w=1$, apply the contour estimate in
\cite[Thm.~3.1, proof in Appendix~B.1, Eq.~(B.3)]{LiI}.
The exterior is positive and the longitudinal and transverse
variables of that theorem both equal $y$, so the normalized
logarithm, zero at $y=0$, is analytic and bounded in modulus by
$1/8$ for $|y|<e^{-24}$. For $0<r<R<e^{-24}$, the coefficient
integral on the circle of radius $R$ \cite[Eq.~(1.10.7)]{DLMF} gives
\begin{align*}
 \left|[y^s]\frac1{L^3}\log Z_L^+(1,y)\right|
 &\le\frac{2\pi R}{2\pi}\frac1{8R^{s+1}}=\frac1{8R^s},\\
 \sum_{s>D} r^s\left|[y^s]\frac1{L^3}\log Z_L^+(1,y)\right|
 &\le\frac18\sum_{s>D}(r/R)^s
 =\frac{(r/R)^{D+1}}{8(1-r/R)} .
\end{align*}
This bound is uniform in $L$, so the coefficient limits give the
analytic limit on $|y|\le r$. The cube has $3L^3+3L^2$ bonds
including the exterior bonds. For $0<y\le1$, the pressure comparison
in the proof of Lemma~\ref{lemma:planes} gives
\begin{align*}
 \lim_{L\to\infty}\frac1{L^3}\log Z_L^+(1,y)
 &=\lim_{L\to\infty}\bigl(\Phi_L^+(K,0)-(3+3/L)K\bigr)\\
 &=\Phi(K,0)-3K=\log\mathcal Z_{\rm low}(y).
\end{align*}
Combining the two limits gives, for $1\le n\le D$,
\begin{equation}\label{series:low}
 \begin{aligned}
 \relax [y^n]\log\mathcal Z_{\rm low}(y)
 &=\lim_{L\to\infty}\sum_{j=1}^{\lfloor(n/3)^{3/2}\rfloor}
     [y^nw^j]\frac1{L^3}\log Z_L^+(w,y)\\
 &=\sum_{j=1}^{\lfloor(n/3)^{3/2}\rfloor}\frac{[y^n]a_j(y)}j .
 \end{aligned}
\end{equation}
We evaluated only finite polynomials at $w=1$, so the argument
does not require convergence of $\sum_{j\ge1}a_j(y)$.

\subsection{Recovering the partition function per spin}
For either reduced partition function $\mathcal Z$ with variable
$z=v$ or $z=y$, write $\ell_n=[z^n]\log\mathcal Z$ and
$c_n=[z^n]\mathcal Z$ for $n\ge0$. Both logarithms vanish at zero.
Hence $c_0=1$, and for $1\le n\le D$,
\begin{align*}
 n c_n
 &=[z^n]z\mathcal Z'(z)\\
 &=[z^n]\mathcal Z(z)\,z(\log\mathcal Z(z))'
 =\sum_{k=1}^n k\ell_k c_{n-k}.
\end{align*}
For example, through $y^6$ only $a_1$ and $a_2$ enter
\eqref{series:low}. The polynomials in Appendix~\ref{disk} give
\begin{align*}
 \log\mathcal Z_{\rm low}(y)
 &=y^3+\tfrac12(6y^5-7y^6)+O(y^7),\\
 [y^6]\mathcal Z_{\rm low}(y)
 &=-\tfrac72+\tfrac12[y^6](y^3)^2=-3.
\end{align*}
We used the independent finite-box calculation in
\texttt{integer25.csv} from the numerical supplement.
For $1\le j\le25$, let $r_{j,k}$ be the entry in column
\texttt{r\_nk} at order $j$ and index $k$, with missing entries
set to zero. Then $a_j(y)=\sum_{k=0}^{3j}r_{j,k}y^{3j-k}$.
Equation~\eqref{series:high} uses
20 rows through $v^{20}$ and \eqref{series:low} uses
$(12/3)^{3/2}=8$ rows through $y^{12}$. Exact arithmetic gives
\begin{align*}
 \mathcal Z_{\rm high}(v)
 &=1+3v^4+22v^6+192v^8+2046v^{10}+24853v^{12}\\
 &\quad+329334v^{14}+4649601v^{16}+68884356v^{18}\\
 &\quad+1059830112v^{20}+O(v^{22}),\\
 \mathcal Z_{\rm low}(y)
 &=1+y^3+3y^5-3y^6+15y^7-30y^8+101y^9\\
 &\quad-261y^{10}+807y^{11}-2308y^{12}+O(y^{13}).
\end{align*}
The high-temperature series is even by the sublattice spin reversal
in the proof of Theorem~\ref{pressure}. All twenty coefficients above,
including both constants, agree with \cite[Table~1]{Viswanathan}.

\section{Temperature dependence and partial resummation}\label{app:analytic}

\subsection{Analyticity at zero field}
The proof of Theorem~\ref{pressure} identifies $3K+F^K_{1,1}(1)$
for $K\ge0$ with the limiting pressure on periodic cubes. Thus we
can apply Ott's results directly to the sum. In both papers take the
nearest-neighbor ferromagnet in dimension three, with coefficient
$\beta=K$ on each unordered bond and $h=0$. Ott proves analyticity
in $(K,h)$ for $0\le K<K_c$ \cite[Sec.~1.1 and Cor.~1.4]{OttHigh}
and analyticity in $K$ at fixed zero field for $K>K_c$
\cite[Sec.~2.2 and Cor.~2.2]{OttLow}. On Ott's torus of side $2N$,
the factor $N^{-3}$ in \cite[Eq.~(1), Sec.~1.3]{OttHigh} yields
eight times the pressure per site, which leaves analyticity unchanged.
Exponentiation gives the same two intervals of analyticity in $K$
for the partition function per site, as required in
\cite[Sec.~3.3]{Viswanathan}. At $K_c$ the divergence established in
Appendix~\ref{critical} concerns the field susceptibility.

\subsection{Finite bounds for the critical coupling}\label{analytic:critical}
We adapt Shmalo's two tests \cite[Sec.~5, p.~14]{Shmalo} using
the field average in Theorem~\ref{limits} and the response at one
site in Appendix~\ref{critical}. In the two formulas for $K_c$
below, $K$ ranges over the positive rationals.

\paragraph{Lower bounds.}
For integers $N\ge0$ take $s_N=\sqrt{N+1}$ and set
$\overline B_{K,N}=\min\{1,B_{K,N}(s_N)+\epsilon_N(s_N)\}$
with $\epsilon_N$ from \eqref{berror}. Since $m_K(h)\ge m_*(K)$
at positive field, the proof of Theorem~\ref{limits} gives
\[
 m_*(K)\le B_K(s_N)\le\overline B_{K,N}
 \le B_K(s_N)+\epsilon_N(s_N)\longrightarrow m_*(K).
\]
The lattice is transitive with translation-invariant ferromagnetic
bonds of unit strength. The positive-field limit agrees with that
in \cite[Sec.~2.1]{DCT16} by Appendix~\ref{critical}.
For $K>K_c$, sharpness \cite[Thm.~2.1(1)]{DCT16} gives
\[
 K^2(1-\overline B_{K,N}^2)
 \le K^2(1-m_*(K)^2)
 \le K^2\big(1-(1-K_c^2/K^2)\big)=K_c^2.
\]
For $K\le K_c$ the first expression is at most $K^2$.
Since $\overline B_{K,N}\to0$ for every $K<K_c$, we obtain
\[
 K_c=\sup_{K\in\mathbb Q_{>0},\,N\ge0}K\sqrt{1-\overline B_{K,N}^2}.
\]

\paragraph{Upper bounds.}
For integers $R\ge n\ge1$ use the centered cubes $\Lambda_j$ of
Appendix~\ref{magnetic} and put $\ell=2n+1$.
In the free cube $\Lambda_R$ at coupling $K$, let $A_{n,R}(K)$
be the average zero-field correlation of the spins in $\Lambda_n$
with the spin at the origin. Spin reversal and the site variation
in Appendix~\ref{critical} give
\begin{align*}
 A_{n,R}(K)
 &=\ell^{-3}\sum_{x\in\Lambda_n}\langle\sigma_o\sigma_x\rangle_{\Lambda_R,0}\\
 &=4\ell^{-3}\sum_{x\in\Lambda_n}\lambda_x\partial_{\lambda_x}Q_o(1).
\end{align*}
We claim that
\[
 K_c=\inf\{K\in\mathbb Q_{>0}:K\ell A_{n,R}(K)>1
                         \text{ for some integers } R\ge n\ge1\}.
\]

Take a periodic cube of even side $L>2R+2$ with the notation
$\E,X,k,\widehat C$ of the proof of Lemma~\ref{lemma:exporder}.
Set $f_n(k)=\ell^{-3}\sum_{x\in\Lambda_n}e^{-ik\cdot x}$.
By translation invariance, summing over the torus gives
\[
 \widehat C(k)=L^{-3}\sum_{x,y}e^{ik\cdot(x-y)}\E(\sigma_x\sigma_y)
 =L^{-3}\E\left|\sum_x e^{ik\cdot x}\sigma_x\right|^2\ge0 .
\]
Since $\Lambda_R$ is induced in the torus, enlarging the free volume
to the whole torus cannot decrease a correlation
\cite[proof of Prop.~B.1, after (B.2)]{ADS15}. Fourier inversion
and the infrared bound in the proof of Lemma~\ref{lemma:exporder} give
\begin{align*}
 A_{n,R}(K)
 &\le\ell^{-3}\sum_{x\in\Lambda_n}\E(\sigma_o\sigma_x)\\
 &=\E X^2+L^{-3}\sum_{k\ne0} f_n(k)\widehat C(k)\\
 &\le\E X^2+\frac{\pi^2}{4K L^3}\sum_{k\ne0}\frac{|f_n(k)|}{|k|^2},
\end{align*}
since $1-\cos k_i\ge2k_i^2/\pi^2$ for $|k_i|\le\pi$.
The finite-volume Jensen inequality in that proof gives, for $h>0$,
\begin{align*}
 \limsup_{L\to\infty}\sqrt{\E X^2}
 &\le\lim_{L\to\infty}\left(
 \frac{\Phi_L^{\rm per}(K,h)-\Phi_L^{\rm per}(K,0)}h
 +\frac{\log2}{hL^3}\right)\\
 &=\frac{\Phi(K,h)-\Phi(K,0)}h\longrightarrow m_*(K)
 \qquad(h\downarrow0).
\end{align*}
As $|f_n|\le1$, the shell estimate in the proof of
Lemma~\ref{lemma:exporder} justifies the Riemann limit.
On $[-\pi,\pi]^3$ write $\dd\mu(k)=\dd^3 k/(2\pi)^3$.
Orthogonality gives $\int |f_n|^2\dd\mu=\ell^{-6}|\Lambda_n|=\ell^{-3}$.
Split at radius $\pi/\ell$ and use Cauchy--Schwarz outside the ball,
\begin{align*}
 A_{n,R}(K)-m_*(K)^2
 &\le\frac{\pi^2}{4K}\int\frac{|f_n(k)|}{|k|^2}\dd\mu(k)\\
 &\le\frac{\pi^2}{4K}\left[
 \frac{4\pi}{(2\pi)^3}\int_0^{\pi/\ell}\dd r
 +\ell^{-3/2}\left(\frac{4\pi}{(2\pi)^3}
                   \int_{\pi/\ell}^\infty\frac{\dd r}{r^2}\right)^{1/2}\right]\\
 &=\frac{\pi^2}{4K}\left[
 \frac{1}{2\pi\ell}
 +\ell^{-3/2}\left(\frac{\ell}{2\pi^3}\right)^{1/2}\right]\\
 &=\frac{1}{K\ell}\left(\frac{\pi}{8}+\frac{\sqrt{2\pi}}8\right)
 <\frac1{K\ell}.
\end{align*}
Hence $K\ell A_{n,R}(K)>1$ implies $m_*(K)>0$, so $K>K_c$ by
\cite[Cor.~1.5]{ADS15}.

Conversely, for $K>K_c$ the pressure is continuously differentiable
in $K$ by \cite[Cor.~2.2]{OttLow}. For this translation-invariant ferromagnet,
\cite[Prop.~1.1, Eq.~(1.8)]{ADS15} therefore gives
\[
 \lim_{n\to\infty}\lim_{R\to\infty} A_{n,R}(K)=m_*(K)^2>0 .
\]
The inner limit takes each of the finitely many correlations to its
free-state value. Choose $n$ so the inner limit exceeds $1/(K\ell)$,
then $R$ large enough to retain the strict inequality. This proves
the infimum formula.

Enumerate the pairs $(K,N)$ and the triples $(K,n,R)$ in the two
formulas. At step $j\ge1$ enclose the first $j$ lower bounds and
the first $j$ products $K\ell A_{n,R}(K)$ in rational intervals of
width below $2^{-j}$, using Appendix~\ref{weightsapp} for the weights
and finite spin sums for the correlations. Keep the largest left
endpoint for the lower bounds and the smallest $K$ whose product
interval lies above one, once such an interval occurs. Each product
above one is eventually detected. Thus the brackets shrink to $K_c$ without
a bound on the work required.

\subsection{Poles of the partially resummed series}
For the partial resummation in \cite[Sec.~3.4.2]{Viswanathan},
take $K_i\ge0$ in Appendix~\ref{app:geometry} and set
$t_i=\tanh^2 K_i$ for $i=1,2,3$, with $q=t_1$.
Li et al.~\cite[Eqs.~(2.1)--(2.4), Lemma~A.7]{LiI} use the reduced
pressure $f_{\rm red}$ of the same free cubes. By \eqref{eq:anisotropic} and
$e^{K_i}/\cosh K_i=1+\tanh K_i$,
\begin{align*}
 f_{\rm red}(q,t_2,t_3)
 &=\Phi(\boldsymbol K,0)-\log2-\sum_{i=1}^3\log\cosh K_i\\
 &=F^{\boldsymbol K}_{1,1}(1)-\log2+\sum_{i=1}^3\log(1+\tanh K_i).
\end{align*}
The first line extends holomorphically to $|t_i|<121/10000$ by
that lemma. The continuation applies to the whole second line.

Keep all longitudinal powers of $q$ at each transverse order.
For integers $j,k\ge0$ put $R_{j,k}(q)=[t_2^jt_3^k]f_{\rm red}(q,t_2,t_3)$.
Setting $t_2=t_3=t$ gives \cite[Eq.~(A.1)]{LiI}
\[
 f_{\rm red}(q,t,t)=\sum_{n\ge1}T_n(q)t^n,\qquad
 T_n(q)=\sum_{j+k=n}R_{j,k}(q).
\]
By \cite[Prop.~A.1]{LiI} all $R_{j,k}$ are rational in $q$.
For each integer $r\ge2$ and primitive $r$th root of unity $\zeta$,
they are regular at $\zeta$ for $j+k<2r-1$, while $T_{2r-1}$
has a simple pole there. The pole survives exponentiation. For $n=2r-1$,
\[
 [t^n]e^{f_{\rm red}(q,t,t)}
 =T_n(q)+\sum_{b=2}^n\frac1{b!}
   \sum_{\substack{n_1+\cdots+n_b=n\\n_i\ge1}}\prod_{i=1}^b T_{n_i}(q).
\]
Every factor in the sum has index below $n$. Since
$\cosh K_i=(1-t_i)^{-1/2}$, restoring the spin and bond factors gives
\[
 [t^n]e^{\Phi(\boldsymbol K,0)}
 =\frac{2}{\sqrt{1-q}}\sum_{j=0}^n[t^j]e^{f_{\rm red}(q,t,t)}.
\]
Only the last term has a pole at $\zeta$, and the prefactor is
locally analytic and nonzero there since $\zeta\ne1$. These poles
belong to the continued coefficients.

Li et al.~\cite[Thm.~2.1 and its proof in Sec.~2.4]{LiI} use
the $r-1$ new poles of $T_{2r-1}$ for prime $r$ to exclude
polynomial differential relations. For each of $f_{\rm red}(q,t,t)$,
$\Phi(\boldsymbol K,0)$ and their exponentials separately, every
finite set of distinct mixed derivatives, including order zero, is
algebraically independent over $\mathbb C(q,t)$. On the positive
part of this domain $K_1$ depends only on $q$ and $K_2=K_3$ only on
$t$. Thus for integers $a,b\ge1$, \eqref{eq:anisotropic} gives
\[
 \partial_q^a\partial_t^b F^{\boldsymbol K}_{1,1}(1)
 =\partial_q^a\partial_t^b\Phi(\boldsymbol K,0).
\]
Even the integral alone has infinite-dimensional derivative span
over $\mathbb C(q,t)$.

On setting $q=t=v^2$ with $v=\tanh K$ as in
Appendix~\ref{app:series}, the two variables cease to be independent.
Li et al.~\cite[Eq.~(4.1), Thms.~4.1, 4.4 and Sec.~5.2]{LiI}
prove separately that $e^{\Phi(K,0)}$ and $\mathcal Z_{\rm high}(v)$
are not D-finite in $v$, meaning that neither satisfies a nonzero
homogeneous linear differential equation with polynomial coefficients.
For each logarithm they exclude algebraic differential equations
through order two and leave D-finiteness in $v$ open.

\section{A lower bound on the error at every order}\label{app:radial}
For $K\ge0$ a finite graph comparison lets us subtract a uniform component
of mass $m_*(K)$ from the cubic measure $\nu_K$ in \eqref{poisson}.
Take a finite simple graph as in \eqref{cut}, with
$K_{ij}=-\tfrac12\log d_{ij}$ on edges and zero otherwise.
For $v\in\mathbb C^V$ and $f,\theta\in\mathbb R^V$ set
\[
 \mathcal Z(v)=\sum_{\sigma\in\{\pm1\}^V}
 \exp\left(\sum_{ij\in E}K_{ij}\sigma_i\sigma_j+\sum_{j\in V}v_j\sigma_j\right),
 \qquad R(f)=\frac{\mathcal Z(f+i\theta)}{\mathcal Z(f)} .
\]
Write $\langle\cdot\rangle_f$ for expectation in the real field $f$.
\begin{lemma}\label{lemma:radial}
For real fields $H\ge|g|$ coordinatewise, $|R(g)|\le |R(H)|$
for all phases $\theta$.
\end{lemma}
\begin{proof}
Induct on $|V|$, then on the number of positive entries of $H$.
With no such entries $g=H=0$. Otherwise choose $o$ with $H_o>0$.
Primes denote deletion of $o$, including restriction of the fields
and phases. Put $k_j=K_{oj}$ for $j\ne o$ and
\[
 b_f=\frac{\mathcal Z'(f'-k)}{\mathcal Z'(f'+k)},\qquad
 u_\pm(f)=R'(f'\pm k),\qquad z_f=e^{-2(f_o+i\theta_o)}.
\]
Splitting the spin sum according to $\sigma_o=\pm1$ gives
\begin{align*}
 \mathcal Z(f+i\theta)
 &=e^{f_o+i\theta_o}\mathcal Z'(f'+k)
       \big(u_+(f)+z_f b_f u_-(f)\big),\\
 e^{-i\theta_o}R(f)
 &=\frac{u_+(f)+z_f b_f u_-(f)}{1+|z_f|b_f}\\
 &=(1-p_f)u_+(f)+p_f e^{-2i\theta_o}u_-(f),
 \qquad p_f=\frac{e^{-2f_o}b_f}{1+e^{-2f_o}b_f}.
\end{align*}
For fixed $g'$, $p_g$ decreases in $g_o$ and $|R(g)|$ is convex
in $p_g$. It suffices to check $g_o=\pm H_o$. Spin reversal gives
$R(-g)=\overline{R(g)}$, so take $g_o=H_o$.

Put $A=b_H$, $B=b_g$. With the field at $o$ set to zero, the
two-copy comparison in the proof of Lemma~\ref{lemma:planes} gives
\[
 \frac{1-A}{1+A}=\langle\sigma_o\rangle_{(0,H')}
 \ge\big|\langle\sigma_o\rangle_{(0,g')}\big|
 =\left|\frac{1-B}{1+B}\right|.
\]
Indeed, the bond terms $2K_{ij}(U_iU_j+V_iV_j)$ and field terms
$(H_j+g_j)U_j+(H_j-g_j)V_j$ for $j\ne o$ retain nonnegative
coefficients in the variables of that proof.
Hence $0<A\le1$ and $A\le B$. Since $H'+k$ dominates $|H'-k|$
and $|g'\pm k|$, induction on the smaller graph yields
$|u_-(H)|,|u_\pm(g)|\le|u_+(H)|$.
If $u_+(H)=0$, both ratios vanish. Otherwise put
\[
 \alpha=\frac{A u_-(H)}{u_+(H)},\qquad
 s=\frac{u_+(g)}{u_+(H)},\qquad \beta=\frac{B u_-(g)}{u_+(H)},
 \qquad |\alpha|\le A,\quad |s|\le1 .
\]
Setting $H_o=g_o=0$ leaves one fewer positive entry of $H$.
The second induction, varying $\xi=e^{-2i\theta_o}$, gives
\begin{equation}\label{radial:boundary}
 |s+\beta\xi|\le\frac{1+B}{1+A}|1+\alpha\xi|
 \qquad(|\xi|=1).
\end{equation}
Restore $z=z_H=z_g$ and put $x=|z|\in(0,1)$.
For $T=x(1+A)/(1+xA)\le1$ and $d(t)=t-(1-t)\alpha z$ we have
\[
 |d(0)|=|\alpha|x\le x,\qquad
 |d(T)|\ge T-(1-T)Ax=T(1+Ax)-Ax=x .
\]
Choose $t\in[0,T]$ with $|d(t)|=x$ by continuity.
Then $\xi=z/d(t)$ has modulus one. The identities
\begin{align*}
 d(t)(1+\alpha\xi)&=d(t)+\alpha z=t(1+\alpha z),\\
 s+\beta z&=(1-t)s(1+\alpha z)+d(t)(s+\beta\xi)
\end{align*}
and \eqref{radial:boundary} yield
\begin{align*}
 |s+\beta z|
 &\le (1-t)|1+\alpha z|+\frac{1+B}{1+A}|d(t)(1+\alpha\xi)|\\
 &=\left(1+t\frac{B-A}{1+A}\right)|1+\alpha z|\\
 &\le\left(1+T\frac{B-A}{1+A}\right)|1+\alpha z|
 =\frac{1+xB}{1+xA}|1+\alpha z|.
\end{align*}
Multiplying by $|u_+(H)|/(1+xB)$ gives $|R(g)|\le |R(H)|$.
\end{proof}

\paragraph{The radial comparison.}
For $0<|z|=x<1$ take $H_j=-\tfrac12\log x$ and
$e^{-2i\theta_j}=z/x$ at every site. Since $H'+k\ge|H'-k|$,
Lemma~\ref{lemma:radial} on the graph without $o$ gives
$|u_-(H)|\le|u_+(H)|$. Dividing $\mathcal Z(H+i\theta)$ by
the all-positive weight gives $Z(z)\ne0$ by \eqref{cut} and the
proof of Lemma~\ref{lemma:disk}. Hence $u_+(H)\ne0$.
The ratio of the negative to the positive spin term gives the odds $D$ of that proof,
\begin{align*}
 |D(z)|&=x b_H\frac{|u_-(H)|}{|u_+(H)|}\le x b_H=D(x)<1,\\
 \Re(1-2Q_o(z))
 &=\frac{1-|D(z)|^2}{|1+D(z)|^2}\\
 &\ge\frac{1-|D(z)|}{1+|D(z)|}
 \ge\frac{1-D(x)}{1+D(x)}=1-2Q_o(x).
\end{align*}
On periodic cubes with coupling $K\ge0$, let the side tend to
infinity. Lemma~\ref{lemma:disk}, \eqref{eq:spindensity} and
monotonicity in the field give
\[
 \Re(1-2Q_K(z))\ge 1-2Q_K(x)=m_K(-\tfrac12\log x)\ge m_*(K).
\]
At $z=0$ the left side is one. By Appendix~\ref{details:sign},
$\Re(1-2Q_K)-m_*(K)$ has a positive Poisson measure.
The constant one has normalized Lebesgue measure $\lambda$, so
uniqueness \cite[Cor.~6.15]{ABR} gives $\nu_K\ge m_*(K)\lambda$.

\paragraph{The contribution to the error.}
Take $0\le\eta\le m_*(K)$ and set $\mu=\nu_K-\eta\lambda$.
For $m=N+1\ge1$ and $0\le x<1$, the cosine expansion in
Appendix~\ref{details:sign} and orthogonality give
$\int(1+\cos(m\theta))\mathcal P_x(\theta)\dd\lambda(\theta)=1+x^m$.
Now \eqref{sign} gives
\begin{equation}\label{radial:local}
\begin{aligned}
 0&\le H_N^K(x)-Q_K(x)-\eta\frac{x^m}{1+x^m}\\
 &=\frac{x^m}{(1+x^m)^2}
   \int(1+\cos(m\theta))\mathcal P_x(\theta)\dd\mu(\theta)\\
 &\le\frac{2x^m}{(1+x^m)^2}(1-2Q_K(x)-\eta)
 \le\frac{2(1-\eta)x^m}{(1+x^m)^2}.
\end{aligned}
\end{equation}
For $a,r>0$ and $0\le w\le1$ let $A_m,J_m$ be the transforms
\eqref{definition} at $w$ of $x^m/(1+x^m)$ and $x^m/(1+x^m)^2$,
respectively. Positivity gives
\begin{equation}\label{radial:iterates}
 \eta A_m\le P^K_{N;a,r}(w)-F^K_{a,r}(w)
 \le\eta A_m+2(1-\eta)J_m .
\end{equation}
For $a=r=1$, substitution of $x=wt$ and continuity at zero give
\[
 A_m=\int_0^w\frac{x^{m-1}}{1+x^m}\dd x
 =\left[\frac{\log(1+x^m)}m\right]_0^w=\frac{\log(1+w^m)}m.
\]
Taking $\eta=m_*(K)$ and $w=e^{-2|h|}$ for real $h$ gives, by
Theorem~\ref{pressure},
\begin{align}
 3K+|h|+P^K_{N;1,1}(w)-\Phi(K,h)
 &\ge m_*(K)\frac{\log(1+w^m)}m,\label{radial:field}\\
 U_m(K)-\Phi(K,0)&\ge m_*(K)\frac{\log 2}m.\label{radial:pressure}
\end{align}

\paragraph{How close is the lower bound?}
With $t=-m\log x$, the weight $p(t)=2e^{-t}/(1+e^{-t})^2$
on $t>0$ has mass $[2/(1+e^{-t})]_0^\infty=1$ and mean
$2\log2$ by the integration by parts in Appendix~\ref{details:response}.
Integrate \eqref{radial:local}, retaining $1-2Q_K(x)-\eta$. By \eqref{eq:spindensity},
\begin{equation}\label{radial:remainder}
 \begin{aligned}
 0&\le m(P^K_{N;1,1}(w)-F^K_{1,1}(w))-\eta\log(1+w^m)\\
 &\le m(U_m(K)-\Phi(K,0))-\eta\log2\\
 &\le\int_0^\infty p(t)\big(m_K(t/(2m))-\eta\big)\dd t\\
 &\le m_K((\log2)/m)-\eta .
 \end{aligned}
\end{equation}
Extend the nonnegative integral to $w=1$, then bound $m_K$ by
its tangent at the mean $(\log2)/m$ of $t/(2m)$. For $\eta=m_*(K)$,
the last line tends to zero. Titov \cite[Thm.~1 and Eq.~(13)]{Titov}
gives uniform convergence in $K$ on the second line, hence in $(K,w)$
on the first. For finite $\chi_+(K)$, concavity bounds each chord
slope from $h=0$ by the right derivative,
\begin{align*}
 0\le U_m(K)-\Phi(K,0)-m_*(K)\frac{\log2}m
 &\le\frac{m_K((\log 2)/m)-m_*(K)}m\\
 &=\frac{\log 2}{m^2}
   \frac{m_K((\log2)/m)-m_*(K)}{(\log2)/m}\\
 &\le\frac{\chi_+(K)\log2}{m^2}.
\end{align*}
For $m_*(K)=0$ this gives the order in \cite[Eq.~(11)]{Titov}.

\paragraph{A bound using only the same coefficients.}
To evaluate the last line of \eqref{radial:remainder} from above,
apply Titov's comparison \cite[Sec.~3, after Eq.~(10)]{Titov} to
$\nu_K-\eta\lambda$. For $0<x\le4^{-1/m}$ put
$\tau=(1-x^m)/(1+x^m)>0$. By \eqref{radial:local} and
\eqref{eq:spindensity},
\begin{align*}
 1-2H_N^K(x)-\eta\tau
 &=1-2Q_K(x)-\eta
    -2\left(H_N^K(x)-Q_K(x)-\eta\frac{x^m}{1+x^m}\right)\\
 &\ge\left(1-\frac{4x^m}{(1+x^m)^2}\right)(1-2Q_K(x)-\eta)\\
 &=\tau^2\big(m_K(-\tfrac12\log x)-\eta\big)\\
 &\ge\tau^2\big(m_K((\log2)/m)-\eta\big).
\end{align*}
The last step uses $-\tfrac12\log x\ge(\log 2)/m$ and monotonicity.
Thus every certified lower bound $0\le\eta\le m_*(K)$, including
$\eta=0$, yields
\begin{equation}\label{radial:finite}
 0\le U_m(K)-\Phi(K,0)-\eta\frac{\log 2}{m}
 \le\frac{1-2H_N^K(x)-\eta\tau}{m\tau^2}.
\end{equation}

For example, $\eta=0$ and $x=e^{-2\log(3)/m}$ give
$x^m=1/9$ and $\tau=4/5$. Equation~\eqref{radial:finite} then reads
\[
 0\le U_m(K)-\Phi(K,0)
 \le\frac{25}{16m}\left(1-2H_N^K(e^{-2\log(3)/m})\right).
\]
This choice requires only the original $N$ rows at coupling $K$.

\paragraph{The numerical interval at $K=4/5$.}
Use $m=26$ and take $1-\eta$ equal to the rational upper bound
on $2R/(1+R)$ in Appendix~\ref{app:precision}. Take
$x=10^{-18}\lfloor(10^{18m}/9)^{1/m}\rfloor$, so $0<x^m\le1/9$.
Putting $z=x^m$, substitute \eqref{rule} in \eqref{radial:finite}.
The lower endpoints for $a_j$ from Appendix~\ref{app:precision}
give an upper bound since $x^j-x^{2m-j}>0$ for $1\le j<m$.
\begin{align*}
 \frac{1-2H_N^K(x)-\eta\tau}{m\tau^2}
 &=\frac{(1-\eta)(1-z^2)-2\sum_{j=1}^{m-1}a_j(x^j-x^{2m-j})}{m(1-z)^2}\\
 &\le0.000001939918691928842 .
\end{align*}
Subtracting this allowance from the upper rule corrected by $\eta$
and using \eqref{cold:interval} on the other side gives
\begin{align*}
 \Phi(K,0)
 &\ge\left(U_m(K)-\frac{\log2}m\right)
     +(1-\eta)\frac{\log2}m-0.000001939918691928842\\
 &\ge 2.400064541570976917948
     +0.000004415800479147572-0.000001939918691928842\\
 &\ge 2.400067017452764,\\
 \Phi(K,0)
 &\le U_m(K)-\eta\frac{\log2}m\le2.400068957371457.
\end{align*}
The lower logarithm sum in Appendix~\ref{app:precision} gives the
second line. Both \texttt{pressure.rs} and \texttt{refinement.py}
verify the endpoints. Half the printed width is
$(2.400068957371457-2.400067017452764)/2=0.0000009699593465$.

\section{Monte Carlo comparison}\label{app:mc}
For $K>0$ the ordinate in Figure~\ref{fig:mc} is the free energy in
units of the bond energy $J>0$,
\[
 \frac fJ=-\frac{\Phi(K,0)}K=-3-\frac{\Phi(K,0)-3K}K.
\]
We store the last numerator in the comparison tables. The calculation
uses the moment polynomials of Li et al.~\cite[lines 2--1225]{LiData},
the conversion \eqref{triangular} and the weights in
Appendix~\ref{app:precision}. We independently regenerated the first
25 rows from finite boxes. All comparisons below use pressure units.
\paragraph{The diamond.}
Vasilyev and Dietrich \cite[p.~6, Eqs.~(4)--(5) and following text]{VD}
integrated Monte Carlo data on a periodic $128^3$ cube at the simulation
coupling $K_0=0.2216544$ near $K_c$. Denote their free energy per spin
in thermal units by $\widehat f_{\rm cube}$. The zero-field path gives
$p_0=-\widehat f_{\rm cube}=0.77785038(36)$. The path via a nonzero
field gives $0.77784921(60)$ in the same pressure convention.
The parentheses give the quoted uncertainties in the last digits.
Ferrenberg, Xu and Landau \cite[p.~1, abstract]{FXL} estimate
$K_c=0.221654626(5)$. Their central value exceeds $K_0$ by
$2.26\cdot10^{-7}$, indistinguishable at the scale of the figure.
We use $p_0$ at the simulated coupling without a finite-size correction.
At $K_0$ the two upper estimates move toward the simulation value.
The uniform correction moves the 34-row estimate past it,
\[
\begin{array}{crrrr}
\toprule
 N & U_{N+1} & (\log 2)/(2N+2) & C_N & C_N-p_0\\
\midrule
25&0.79147936&0.01332975&0.77814960&+0.00029922\\
34&0.78742754&0.00990210&0.77752544&-0.00032494\\
\bottomrule
\end{array}
\]
The guaranteed radius decreases by $1-26/35=9/35$. Using
Proposition~\ref{prop:window} at $N=34$ gives, with outward rounding,
\[
 0.772522169702977\le\Phi(K_0,0)\le0.787427539402194 .
\]
This interval is narrower, although its midpoint is farther from $p_0$
than $C_{34}$. The supplement evaluates the lower bound with rational
intervals as in Appendix~\ref{app:precision}. All $d_j$ in \eqref{window}
are nonnegative. For $z=e^{-12K}\le1$ the derivative of
$z/(1+z)^2$ is $(1-z)/(1+z)^3\ge0$, so a lower bound for $z$ suffices
for $c(K)$.
\paragraph{The circles.}
Hasenbusch and Pinn \cite[Eq.~(4), text before Eq.~(23) and Table~3]{HP}
report the negative energy per bond in units of $J$. At each coupling we
use the largest lattice after omitting entries marked F for finite-size
effects. We retain entries marked T, which were excluded from their fit.
Together with their extrapolation $0.330209(14)$ at $K_0$, the 23
values give energies $E_i$ at increasing couplings $\kappa_i$,
$0\le i\le23$, with $\kappa_{11}=K_0$. There are three bonds per site,
so $g_i=3E_i$ estimates $\partial_K\Phi(\kappa_i,0)$.
Integrating the linear interpolant in both directions from $K_0$ gives
estimates $G_i$ of the transform, plotted as $-3-G_i/\kappa_i$. For $0\le i<23$ put
$\Delta_i=\kappa_{i+1}-\kappa_i$. Then
\begin{align*}
 G_{11}&=p_0-3K_0,\\
 G_{i+1}-G_i
 &=\int_0^{\Delta_i}\left(g_i+\frac{g_{i+1}-g_i}{\Delta_i}s-3\right)\dd s
 =\Delta_i\left(\frac{g_i+g_{i+1}}2-3\right).
\end{align*}
For a sensitivity check, suppose every bulk slope is within its quoted
error $\epsilon_i$ after conversion and the reference pressure is within
$3.6\cdot10^{-7}$ of $p_0$. By convexity (Appendix~\ref{app:geometry}),
\[
 g_i-\epsilon_i\le
 \frac{\Phi(\kappa_{i+1},0)-\Phi(\kappa_i,0)}{\Delta_i}
 \le g_{i+1}+\epsilon_{i+1}.
\]
Summing the endpoint bounds gives a maximum displacement from $G_i$
below $1.82\cdot10^{-5}$ under these assumptions. The estimates share
$p_0$. These conditional bounds carry no simultaneous confidence level.

\paragraph{The dashed curve.}
Let $g(s)$ be the fit for $-E(s,\infty)/J$ of Feng and Bl\"ote
\cite[Eqs.~(12)--(13), (17)--(18) and Table~I]{FengBlote}.
We use their tabulated parameters on $0.15\le s\le0.60$,
including the fixed coupling $K_f=0.2216546$. For $b=K$ or $K_0$
substitute $s=K_f+(b-K_f)u^4$ to integrate on one side at a time,
\begin{align*}
 I(b)&=\int_{K_f}^b g(s)\dd s
 =4(b-K_f)\int_0^1u^3 g\big(K_f+(b-K_f)u^4\big)\dd u,\\
 p_0-3K+\int_{K_0}^{K}g(s)\dd s&=p_0-3K+I(K)-I(K_0).
\end{align*}
We apply composite Simpson quadrature \cite[Eq.~(3.5.7)]{DLMF}.
Doubling the number of equal subintervals from 512 to 1024 changes the
last expression by less than $2.45\cdot10^{-12}$ on the 999 plotted
nodes. This checks quadrature only. At the circle locations the two integrations differ
by less than $8.47\cdot10^{-7}$. Neither comparison locates
$K_c$ or tests the singularity of a derivative.

\subsection{Extrapolation from the occupation coefficients}\label{app:forecast}
We describe the green curve of Figure~\ref{fig:mc}. This is a
numerical model. The pressure values, the Monte Carlo energies and
the estimated $K_c$ enter only the comparison. For $y=e^{-4K}$,
write $a_n(y)$ for the occupation rows. Equation~\eqref{series}
at $a=r=1$ gives the contribution $a_n(y)w^n/n$ inside the disk.
We model the missing contribution at $w=1$ by aligning rows at
equal values of a rescaled temperature variable.

\paragraph{Alignment.}
Choose a center $c=e^{-4K_*}$ and exponents $p,b>0$ by the rule
below. The hypothesis is that, at fixed $z$,
\[
 z=n^b\frac{y-c}{1+(y-c)/3},\qquad
 n^p a_n(y)\simeq A_0(z)+n^{-1/3}A_1(z)+n^{-2/3}A_2(z)
\]
for three profiles $A_0,A_1,A_2$. The powers and the curvature
of the change of variable are modeling choices. When the corresponding
leading derivatives are nonzero, the model suggests powers $-p+jb$
for $D_{n,j}=a_n^{(j)}(c)/j!$, $j=0,1,2$. We fit, for each $j$,
\[
 \frac{\log(D_{n-1,j}/D_{n,j})}{\log(n/(n-1))}
 \quad\text{by a quadratic in}\quad (n(n-1))^{-1/6},\qquad 21\le n\le34.
\]
Let $E_j$ be the least-squares intercepts. Solve $E_0-2E_1+E_2=0$
for $K_*$, then take $p=E_0$ and $b=E_0-E_1$. Starting at
$-\log(53/128)/4$ we use at most nine Newton steps of magnitude
at most $0.00025$, forward difference $10^{-7}$ and residual tolerance
$10^{-8}$. This gives $K_*\simeq0.22166666$, $p\simeq1.20814$ and
$b\simeq0.64500$. The fit does not identify $K_*$ with $K_c$.

\paragraph{Prediction.}
For a real index $n>34$ and the corresponding $z$, let
$y_j=c+zj^{-b}/(1-zj^{-b}/3)$ for $21\le j\le34$.
To suppress extrapolation beyond the fitted region use
\[
 x_j=\begin{cases}
 (z^{1/b}-0.4^{1/b})/(2.30^{1/b}-0.4^{1/b}),&z>0,\\
 (0.23-y_j)/0.10,&z\le0 .
 \end{cases}
\]
Set $W(x)=1$ for $x\le0$, $W(x)=0$ for $x\ge1$ and
$W(x)=(1-x)^5(1+5x+15x^2+35x^3+70x^4)$ otherwise.
For $z\ge2.30$ set the response to zero before computing $y_j$.
For other $z$, fit $W(x_j)j^p a_j(y_j)$ by a least-squares quadratic
in $j^{-1/3}$. Its coefficients in ascending order are
$A_0(z),A_1(z),A_2(z)$. Evaluate it at $n^{-1/3}$ and multiply by
$n^{-p}$ to obtain $\widehat a_n$.

\paragraph{Summation.}
Put $u=N+1/2$, $B(x)=\widehat a_{ue^x}$ and $g(t)=\widehat a_t/t$.
The quadratic Taylor term in $\int_{-1/2}^{1/2}g(n+v)\dd v$ is
$g''(n)\int_{-1/2}^{1/2}v^2\dd v/2=g''(n)/24$.
Approximating the sum of these second derivatives by the integral
from $u$ to infinity gives $-g'(u)/24$ if $g'$ tends to zero.
Thus we add $g'(u)/24=(B'(0)-B(0))/(24u^2)$ to the integral and use
\[
 \widehat\Phi_N=3K+\sum_{n=1}^N a_n(y)/n+
   \int_0^{32}B(x)\dd x+\frac{B'(0)-B(0)}{24u^2}.
\]
The code uses Simpson quadrature \cite[Eq.~(3.5.7)]{DLMF} with step
$1/128$, stopping at a sampled zero after step two. It estimates $B'(0)$
by centered differences with step $10^{-4}$. We take $N=34$ and repeat
the entire fit on rows 18 through 30 for $N=30$.

\paragraph{Sensitivity.}
At $K_0$ we obtain $\widehat\Phi_{34}=0.7778503782$ and
$\widehat\Phi_{30}=0.7778506704$. The agreement of the first number
with $p_0$ extends well below the quoted uncertainty.
At the 24 nodes the largest absolute differences of $\widehat\Phi_{34}$
from the two reconstructions are $6.31\cdot10^{-7}$ and
$1.80\cdot10^{-6}$, respectively. Replacing 34 by 30 changes the
forecast there by at most $4.05\cdot10^{-7}$. Relative to the first
reconstruction the mean absolute discrepancy falls from
$6.34\cdot10^{-4}$ for $C_{25}$ to $5.55\cdot10^{-4}$ for $C_{34}$,
while the maximum rises from $1.36\cdot10^{-3}$ to $1.50\cdot10^{-3}$.

All 554 extrapolated values lie inside the interval in
Proposition~\ref{prop:window}. This test does not bound the omitted
coefficients. In particular, a centered difference in $K$ with step
$10^{-7}$ gives $\partial_K\widehat\Phi_{34}(K_0)\simeq0.990260$
against $3(0.330209\pm0.000014)=0.990627\pm0.000042$
\cite[Table~3 and text before Eq.~(23)]{HP}. The pressure agreement
does not extend to its slope at the same precision.
Appendix~\ref{app:scaling} separates the quadrature error from
the error in predicting the rows.

\section{A lower pressure bound from the same coefficients}\label{app:window}
\begin{proof}[Proof of Proposition~\ref{prop:window}]
Use the measures $\rho,\lambda$ and $s(\theta)=\sin^2(\theta/2)$ from
Lemma~\ref{lemma:sub}. Set $S=\sum_{i=0}^{m-1}b_i^2$ and
$V(z)=\sum_{i=0}^{m-1}b_i z^i$. For $z=e^{i\theta}$, pairing the terms
with opposite differences of indices gives
\begin{align*}
 \widetilde W_m(\theta)&=\frac{|V(z)|^2}{S}
 =\frac1S\sum_{i,k=0}^{m-1}b_i b_k e^{i(k-i)\theta}\\
 &=1+2\sum_{j=1}^{m-1}d_j\cos(j\theta)\ge0 .
\end{align*}
The circle moments in Appendix~\ref{constant} and orthogonality under
$\lambda$ give, also for $m=1$ where $d_1=0$,
\begin{align*}
 \int \widetilde W_m\dd\rho
 &=\Phi(K,0)-3K-\sum_{j=1}^{m-1}d_j a_j/j,\\
 \int \widetilde W_m s\dd\lambda
 &=\frac12\int \widetilde W_m(1-\cos\theta)\dd\lambda=\frac{1-d_1}2 .
\end{align*}
By the two inequalities of Lemma~\ref{lemma:sub},
\begin{align}
 0\le\Phi(K,0)-L_m(K)
 &=\int \widetilde W_m(\dd\rho-c(K)s\dd\lambda)
 \le\int \widetilde W_m\dd\rho,\label{window:positive}\\
 \int\frac{\dd\rho}{s}&\le1-m_*(K)\le1 .\nonumber
\end{align}
In particular $\rho$ has no atom at zero. The finite inequality also
holds for any nonzero real vector $b$. The Lean proof uses the double
sum before grouping the pairs of indices. With $t_0=c(K)/2$,
$t_1=a_1/2-c(K)/4$ and $t_j=a_j/(2j)$ for $j\ge2$,
\[
 \frac1S\sum_{i,k=0}^{m-1}b_i b_k t_{|i-k|}
 =t_0+2\sum_{j=1}^{m-1}d_jt_j=L_m(K)-3K.
\]

Return to the vector in Proposition~\ref{prop:window}. Its entry
$b_i$ counts triples from $\{0,\ldots,m+1\}$ with middle entry $i+1$
in strictly increasing order. Cauchy--Schwarz gives
\[
 S\ge\frac1m\bigg(\sum_{i=0}^{m-1} b_i\bigg)^2
   =\frac1m\binom{m+2}3^2\ge\frac{m^5}{36}.
\]
Taking first and second differences of the coefficients, including the
zeros beyond the endpoints, gives
\begin{align*}
 (1-z)V(z)&=\sum_{j=0}^m (b_j-b_{j-1})z^j
           =\sum_{j=0}^m(m-2j)z^j,\\
 (1-z)^2 V(z)&=m-2\sum_{j=1}^m z^j+m z^{m+1}.
\end{align*}
The absolute values are at most $m(m+1)$ and $4m$, respectively.
Using $|1-z|^2=4s$, for $s>0$ we obtain
\begin{align*}
 ms\widetilde W_m&=\frac{m|(1-z)V(z)|^2}{4S}
       \le\frac{9(m+1)^2}{m^2}\le36,\\
 ms\widetilde W_m&=\frac{m|(1-z)^2V(z)|^2}{16sS}
       \le\frac{36}{m^2s}\longrightarrow0 .
\end{align*}
For fixed $K$ apply dominated convergence \cite[Thm.~3.31]{AxlerMIRA}
with the finite measure $\dd\rho/s$ and constant majorant $36$,
\[
 0\le m(\Phi(K,0)-L_m(K))\le\int ms\widetilde W_m\,\frac{\dd\rho}{s}
 \longrightarrow0 .
\]
Theorem~\ref{sharp} permits intersection with its interval. For
$0\le K\le K_c$ the upper error in \eqref{remainder} is $o(1/m)$
because $m_*(K)=0$ and $m_K(h)\to0$ as $h\downarrow0$. Adding the two
errors proves the width assertion without assuming a critical exponent.
\end{proof}

\section{Pressure and energy bounds near criticality}\label{app:thermal}

We derive bounds for the physical model independently of the
extrapolation in Appendix~\ref{app:forecast}. In this appendix write
$\phi(K)=\Phi(K,0)$ and use $C$ for a finite positive constant that may
change between inequalities.

\begin{proposition}\label{prop:thermal}
For $m=N+1$ and $a=\max\{K-K_c,0\}$, locally about $K_c$,
\begin{equation}\label{thermal:width}
 U_m(K)-L_m(K)=O(m^{-6/5}+a^{1/4}/m).
\end{equation}
For $0<t\le K$ define
\[
 l_m(K)=\max\{L_m(K),U_m(K)-1/m\}.
\]
The right derivative $\phi'_+(K)$ satisfies
\begin{equation}\label{thermal:chords}
 \frac{l_m(K)-U_m(K-t)}t\le\phi'_+(K)\le
 \frac{U_m(K+t)-l_m(K)}t .
\end{equation}
For each fixed $C_0>0$ the interval in \eqref{thermal:chords} has width
$O(m^{-2/5})$ when $t=m^{-4/5}$ and $|K-K_c|\le C_0t$.
\end{proposition}

\subsection{Two pressure errors from one field value}
Keep $s=\sin^2(\theta/2)$, $\rho$ and $\widetilde W_m$ from
Appendix~\ref{app:window}. Take $h=1/m$, $r=e^{-2h}$ and
$\lambda_h=\sinh^2 h/(\sinh^2 h+s)$. Since $\sinh h\ge1/m$,
\[
 ms\widetilde W_m
 \le36\min\{1,1/(m^2s)\}
 \le\frac{72}{1+m^2s}\le72\lambda_h.
\]
Write $F=F^K_{1,1}$. The Poisson representation of
$F(1)-\Re F$ in Appendix~\ref{constant}, \eqref{poisson} and
Theorem~\ref{pressure} give
\begin{align*}
 \int(1-\lambda_h)\frac{\dd\rho}{s}
 &=\int\frac{4r}{(1-r)^2+4rs}\dd\rho
  =\frac{4r}{1-r^2}\int\mathcal P_r\dd\rho\\
 &=\frac{2}{\sinh(2h)}(F(1)-F(r))\\
 &=\frac{2}{\sinh(2h)}\int_0^h (1-m_K(v))\dd v\\
 &\ge\frac{2h}{\sinh(2h)}(1-m_K(h)).
\end{align*}
The last step uses monotonicity in the field. Subtract the integral on
the left from the bound on $\int\dd\rho/s$ in
Lemma~\ref{lemma:sub}. By \eqref{window:positive} and \eqref{remainder},
\begin{align}
 m(\phi-L_m)&\le72\int\lambda_h\frac{\dd\rho}s
 \le72\left(m_K(h)-m_*(K)+1-\frac{2h}{\sinh(2h)}\right),\nonumber\\
 m(U_m-\phi)&\le m_K(h\log2)+(\log2-1)m_*(K)\le m_K(h),\nonumber\\
 m(U_m-L_m)&\le73m_K(h)+72\left(1-\frac{2h}{\sinh(2h)}\right).
 \label{thermal:poisson}
\end{align}

\paragraph{Spontaneous magnetization from the width.}
Keep $h=1/m$. Since $h\log 2\le h$, monotonicity in the field,
\eqref{remainder} and the first line of \eqref{thermal:poisson} give
\begin{align*}
 0&\le m(U_m-L_m)-(\log 2)m_*(K)\\
  &=\bigl[m(U_m-\phi)-(\log 2)m_*(K)\bigr]+m(\phi-L_m)\\
  &\le 73\bigl(m_K(h)-m_*(K)\bigr)
       +72\left(1-\frac{2h}{\sinh(2h)}\right).
\end{align*}
To see why the right side tends to zero uniformly, use Titov's
compactness argument \cite[Sec.~5, after Eq.~(13)]{Titov}.
For fixed $h>0$, \eqref{rhoerror} expresses $m_K(h)$ as a uniform
limit of polynomials in $y=e^{-4K}$ via $1-2H_N^K(e^{-2h})$.
The reflection-positive cubic ferromagnet has continuous $m_*(K)$
\cite[Cor.~1.5]{ADS15}. At $y=0$ both functions extend continuously
by the value $1$, since Lemma~\ref{lemma:bridge} gives
\[
 0\le 1-m_K(h)\le 1-m_*(K)\le 24c(K)\longrightarrow0
 \qquad(K\to\infty).
\]
For each $\varepsilon>0$ the sets where
$m_K(1/m)-m_*(K)<\varepsilon$ form an increasing open cover of
$[0,1]$ in $y$. A finite subcover therefore gives a single $m$
that works for all $K$. Since $2h/\sinh(2h)\to1$, the normalized
width $m(U_m-L_m)/\log 2$ converges uniformly to $m_*(K)$.

\subsection{From the critical isotherm to a thermal interval}
For integer $R\ge1$ let $B(R)$ be the sum of squared zero-field
critical two-point functions over $[-R,R]^3\cap\mathbb Z^3$,
and let $g(R)$ be the two-point function along an axis at distance $R$.
For this nearest-neighbor critical model, Li, Mei and Xia
\cite[Eqs.~(3.7)--(3.8) and the intervening estimate]{LMX}
give $B(R)\le CR$ and $Rg(R)\le C$ by taking the smaller radius
equal to one. Use their field inequality
\cite[Eq.~(5.6)]{LMX} with parameter one and
$R=\lceil h^{-2/5}\rceil$ for $0<h\le1$. Then
\begin{equation}\label{thermal:field}
 m_{K_c}(h)\le C\big((hB(R))^{1/3}+\sqrt{g(R+1)}\big)
 \le C\big((hR)^{1/3}+R^{-1/2}\big)\le Ch^{1/5}.
\end{equation}

On a periodic cube of even side $L\ge4$ with $V=L^3$ sites,
write $\Phi_V$ for the log partition function per spin,
$M=\partial_h\Phi_V$ and
$G(x)=\langle\sigma_0\sigma_x\rangle-M^2$.
Put $\chi=\partial_hM=\sum_xG(x)$. The Griffiths inequalities
\cite[p.~466]{GKS} give $G\ge0$ and $\partial_KM\ge0$.
At $h>0$, concavity and $M(K,0)=0$ give $\chi\le M/h$.
The nonpositive third cumulant
\cite[Thm.~2, Eq.~(2.10)]{GHS1970} bounds each bond covariance, so
\begin{align*}
 \partial_KM
 &=\sum_{ij\in E}\operatorname{Cov}(\sigma_0,\sigma_i\sigma_j)\\
 &\le M\sum_{ij\in E}(G(i)+G(j))=6M\chi .
\end{align*}
For a repeated site the same bound follows from $\sigma_i^2=1$ and
$G\ge0$. Fix $M_0=M(K,h)$ for $K\ge K_c$ and set
$f(v)=M(K-v,h+6vM_0)$ for $0\le v\le a$. Write $\chi(v)$ for the
susceptibility on this path. Then
\[
 \frac{\dd}{\dd v}\left[(f(v)-M_0)
       e^{6\int_0^v\chi(u)\dd u}\right]
 =e^{6\int_0^v\chi(u)\dd u}\big[f'(v)+6\chi(v)(f(v)-M_0)\big]\ge0 .
\]
Thus $M_0\le M(K_c,h+6aM_0)$. For $K<K_c$ this holds by monotonicity.
The disk convergence in Appendix~\ref{disk} is uniform on every
compact positive-field interval, so we may pass to the limit at the
moving field. For $h+6a\le1$, \eqref{thermal:field} gives
\[
 m_K(h)\le m_{K_c}(h+6a m_K(h))\le C(h+6a m_K(h))^{1/5}.
\]
If $6a m_K(h)\le h$ this is at most $C(2h)^{1/5}$. Otherwise
$m_K(h)^{4/5}\le C(12a)^{1/5}$. Hence
\begin{equation}\label{thermal:band}
 m_K(h)\le C(h^{1/5}+a^{1/4}).
\end{equation}
Putting $h=1/m$ in \eqref{thermal:poisson} proves
\eqref{thermal:width}, since $1-2h/\sinh(2h)=O(h^2)$.

\subsection{Energy fluctuations in positive field}
We first bound $\partial_K^2\Phi_V$ at fixed $h>0$.
Let $B_V=\sum_xG(x)^2$. For the two copies $\sigma^\pm$ of
Appendix~\ref{direct}, abbreviate $\sigma_i^+=S_i$, $\sigma_i^-=T_i$.
For disjoint bonds $ij,uv$, Lebowitz's inequality
\cite[Eq.~(2.5a)]{Lebowitz1974} applies to nonnegative fields and
ferromagnetic pair couplings. It gives
\begin{align*}
 \langle S_iS_uT_jT_v\rangle
 &\le\langle S_iS_u\rangle\langle T_jT_v\rangle
 =\left(M^2+\tfrac12G(i-u)\right)\tfrac12G(j-v),\\
 \operatorname{Cov}(\sigma_i\sigma_j,\sigma_u\sigma_v)
 &=\tfrac12\langle(\sigma_i\sigma_j-\sigma'_i\sigma'_j)
                   (\sigma_u\sigma_v-\sigma'_u\sigma'_v)\rangle\\
 &=2\langle(S_iT_j+S_jT_i)(S_uT_v+S_vT_u)\rangle .
\end{align*}
For each of three bond directions $e$, summing over $v=u+e$
gives $\sum_uG(j-u-e)=\chi$ and
$\sum_uG(i-u)G(j-u-e)\le B_V$ by Cauchy--Schwarz.
At most eleven bonds meet $ij$, including itself, and each
covariance is at most one. Since there are $3V$ bonds,
\begin{equation}\label{thermal:bubble}
 0\le\partial_K^2\Phi_V
 =\frac1V\sum_{ij,uv\in E}\operatorname{Cov}(\sigma_i\sigma_j,\sigma_u\sigma_v)
 \le C(1+M^2\chi+B_V).
\end{equation}

\paragraph{The nonconstant Fourier modes.}
We give the positive-field version of the argument underlying
the infrared bound in Appendix~\ref{magnetic}.
For a real vector $u$ on the torus consider
\[
 Z_u=\sum_\sigma e^{h\sum_i\sigma_i}
 \prod_{ij\in E}\exp\left[-\frac K2
   (\sigma_i-\sigma_j-u_i+u_j)^2\right].
\]
For $K>0$, fixing one coordinate of $u$ to zero gives a maximum
since a diverging coordinate forces an unbounded edge difference.
Choose a maximizer with the fewest unequal neighboring values.
Bisect the torus through two parallel planes cutting bonds. Let
$u^+,u^-$ be the vectors obtained by reflecting one half or the other
into its complement. Across each cut the kernel
$e^{-K(x-y)^2/2}=e^{-K(x^2+y^2)/2}\sum_{n\ge0}K^nx^ny^n/n!$
is positive semidefinite. Taking products of these expansions across
the cut expresses $Z_u$ as an inner product of the two half sums,
with squared norms $Z_{u^+},Z_{u^-}$ since the field is uniform.
Hence $Z_u^2\le Z_{u^+}Z_{u^-}$. Both reflections are maximizers,
up to additive constants in $u$. If a cut bond has unequal values,
copying the half with fewer unequal interior bonds reduces their total
number, since the reflected cut bonds all have equal values. Every
bond belongs to some such cut. Thus $Z_u\le Z_0$.

For a real vector $v$, differentiation along $u=t v$ now gives
\begin{align*}
 0&\ge\left.\partial_t^2\log Z_{tv}\right|_{t=0}\\
 &=K^2\operatorname{Var}\left(\sum_{ij\in E}
   (\sigma_i-\sigma_j)(v_i-v_j)\right)-K\sum_{ij\in E}(v_i-v_j)^2 .
\end{align*}
For $k\in(2\pi/L)\mathbb Z^3\cap[-\pi,\pi)^3$ set
$\lambda(k)=2\sum_{j=1}^3(1-\cos k_j)$ and
$\widehat G(k)=\sum_x e^{ik\cdot x}G(x)$. The graph Laplacian
multiplies $e^{ik\cdot x}$ by $\lambda(k)$. Add the two inequalities
for its real and imaginary parts to obtain
\[
 K^2\lambda(k)^2 V\widehat G(k)\le K\lambda(k)V.
\]
The left side is a variance sum. Thus for $k\ne0$, $K\ge K_c/2$,
\[
 0\le\widehat G(k)\le\min\{\chi,C|k|^{-2}\},
\]
using $G\ge0$ and $1-\cos v\ge2v^2/\pi^2$ for $|v|\le\pi$.
There are at most $Cj^2$ frequencies with $\|Lk/(2\pi)\|_\infty=j$.
By orthogonality and $\widehat G(0)=\chi$,
\begin{align}
 B_V&=\frac1V\sum_k|\widehat G(k)|^2
 \le\frac{\chi^2}{V}+\frac{C}{L^3}
 \sum_{j=1}^{L/2} j^2\min\{\chi^2,L^4/j^4\}
 \le\frac{\chi^2}{V}+C\sqrt\chi . \label{thermal:modes}
\end{align}
Indeed, for $D=L/\sqrt\chi\ge1$ the two ranges $j\le D$ and
$j>D$ contribute at most $C\chi^2D^3/L^3$ and $CL/D$.
For $D<1$ the sum contributes at most $CL<C\sqrt\chi$.

\subsection{Removing the field and bounding the derivative}
Fix a small $s>0$ and take $h=s^{5/4}$. Uniformly for
$|K-K_c|\le s$, monotonicity in $K$, convergence at the single
coupling $K_c+s$ and \eqref{thermal:band} give $M\le Cs^{1/4}$
for all sufficiently large $L$ depending on $s$. Thus
$\chi\le M/h\le C/s$. Equations \eqref{thermal:bubble} and
\eqref{thermal:modes} yield
\[
 0\le\partial_K^2\Phi_V(K,h)
 \le C(1+s^{1/2}/s+s^{-1/2}+s^{-2}/V)
 \le C(s^{-1/2}+s^{-2}/V).
\]
For $0<t\le K$ define
$\Delta_t^2 f(K)=f(K+t)+f(K-t)-2f(K)$.
Suppose $|K-K_c|\le C_0t$ and set $s=(1+C_0)t$.
Integrating the second derivative against $t-|v|$ gives
\begin{align*}
 \Delta_t^2\Phi_V(K,h)
 &=\int_{-t}^{t}(t-|v|)\partial_K^2\Phi_V(K+v,h)\dd v\\
 &\le Ct^2(s^{-1/2}+s^{-2}/V).
\end{align*}
Take $L\to\infty$ at fixed $t$. At the central point
$0\le\Phi(K,h)-\phi(K)\le h m_K(h)\le Cs^{3/2}$ by
\eqref{thermal:band}. At the endpoints the pressure increases with
field. Hence
\[
 0\le\Delta_t^2\phi(K)
 \le\Delta_t^2\Phi(K,h)+2(\Phi(K,h)-\phi(K))
 \le C(t^2 s^{-1/2}+s^{3/2})\le C t^{3/2}.
\]
In particular the two secants at $K_c$ have the same limit.
Convexity puts $\phi'_+(K)$ between the secants. Replacing their
values by the appropriate endpoints gives \eqref{thermal:chords}.
By \eqref{thermal:width} the width of that interval is at most
\[
 \frac{\Delta_t^2\phi(K)}t+
 \frac{C(m^{-6/5}+m^{-1}t^{1/4})}t
 \le C\big(t^{1/2}+m^{-6/5}/t+m^{-1}t^{-3/4}\big).
\]
At $t=m^{-4/5}$ each term is $O(m^{-2/5})$. This completes the proof
of Proposition~\ref{prop:thermal}.

\paragraph{What a finite computation certifies.}
If the bounds in \eqref{thermal:chords} are $a,b$ and $x$ is any
proposed slope, then $y=\max\{a,\min\{b,x\}\}$ satisfies
$|y-\phi'_+(K)|\le\min\{|x-\phi'_+(K)|,b-a\}$ by the three cases
$x<a$, $a\le x\le b$, $x>b$. At $K_0$, the 34 rows and $t=0.031$
give $0.564637488\le\phi'_+(K_0)\le2.243869754$ with outward rounding.
The asymptotic rate does not certify the digits in the numerical fit.

For any $t$ as above,
\[
 \frac{l_m(K+t)+l_m(K-t)-2U_m(K)}{t^2}
 \le\frac{\Delta_t^2\phi(K)}{t^2}\le
 \frac{U_m(K+t)+U_m(K-t)-2l_m(K)}{t^2}.
\]
This quantity averages the curvature against $(t-|v|)/t^2$ on
$[-t,t]$, interpreting the second derivative as a measure for convex
$\phi$. With $t=m^{-1/2}$ and $|K-K_c|\le C_0t$,
\eqref{thermal:width} bounds the width by
$O((m^{-6/5}+m^{-1}t^{1/4})/t^2)=O(m^{-1/8})$.
A pointwise value of the heat capacity at criticality does not follow.

\section{What the signed extrapolation predicts}\label{app:scaling}

Appendix~\ref{app:thermal} bounded the physical energy by comparing
three pressures. Here we differentiate the extrapolation of
Appendix~\ref{app:forecast} itself. We first sum the series before
applying any quadrature. We then test whether the fitted leading
profile can describe the physical rows.

\subsection{Pressure and slope at the fitted center}
Fix the fit with $N=34$. Use the parameters $c,p,b$ and the three
least-squares profiles $A_\ell$ of Appendix~\ref{app:forecast}.
For $\ell=0,1,2$ put $q_\ell=p+\ell/3$ and set
\begin{align*}
 \tau(K)&=\frac{e^{-4K}-c}{1+(e^{-4K}-c)/3},\\
 \widehat R_N(K)&=\sum_{n>N}\sum_{\ell=0}^2
       n^{-1-q_\ell}A_\ell(n^b\tau(K)),\\
 \Psi_N(K)&=3K+\sum_{n=1}^N\frac{a_n(e^{-4K})}{n}+\widehat R_N(K).
\end{align*}
Thus $\widehat\Phi_N$ in Appendix~\ref{app:forecast} approximates $\Psi_N$.
The taper has four continuous derivatives across both joins. For $z>0$
the fit vanishes beyond $2.30$, before any denominator in $y_j$ vanishes.
For $z<0$ it vanishes once every $y_j\le0.13$. As the least-squares
matrix is constant, each profile is compactly supported, $C^4$ and
piecewise smooth with bounded one-sided fifth derivatives.

For $s>1$ let $\zeta(s,N+1)=\sum_{n>N}n^{-s}$ be the Hurwitz zeta
function \cite[Eq.~(25.11.1)]{DLMF}. Since $p>b$, the first
derivatives of the tails converge uniformly on compact coupling
intervals by comparison with $\sum n^{-1-p+b}$. At $K_*$,
$\tau=0$ and $\tau'=-4c$, so
\begin{align*}
 \widehat R_N(K_*)&=\sum_{\ell=0}^2 A_\ell(0)\zeta(1+q_\ell,N+1),\\
 \widehat R_N'(K_*)&=-4c\sum_{\ell=0}^2 A_\ell'(0)\zeta(1+q_\ell-b,N+1).
\end{align*}
We obtained $\Psi_{34}(K_*)\simeq0.7778625231$ and
$\Psi_{34}'(K_*)\simeq0.990983755$.
At the simulation coupling $K_0$, the 34 known rows including $3K$
gave slope $1.181239814$. Including the predicted rows gave
$0.990260110$ by direct differentiation of the quadrature and
$0.990260108$ by the summation below. Numerical differentiation
accounts for little of the difference from the critical energy
estimate in Appendix~\ref{app:forecast}.

\subsection{A uniform bound on the derivative tails}
Fix $\ell$ and $j\in\{0,1,2\}$. Write $A=A_\ell$, $d=q_\ell-jb$ and
$g_j(x)=x^{-1-d}A^{(j)}(\tau x^b)$. For $\tau\ne0$, near each given
coupling only finitely many terms survive. Differentiating $j$ times
in $\tau$ gives the sum of $g_j(n)$ for this profile.
Choose an integer $L\ge N$, put $u=L+1/2$ and $\sigma=\operatorname{sgn}\tau$.
Sum the predicted terms through $L$. For the rest the variable
$z=|\tau|x^b$ gives
\begin{align}
 I_j&=\int_u^\infty g_j(x)\dd x
 =\frac{|\tau|^{d/b}}b
   \int_{|\tau|u^b}^\infty z^{-1-d/b}A^{(j)}(\sigma z)\dd z,\label{sc:integral}\\
 \sum_{n>L}g_j(n)&=I_j+
       \frac{g_j(L+1)-g_j(L)}{24}+\varepsilon_j .\label{sc:rule}
\end{align}
The last taper boundary gives a finite upper limit in $z$.

To bound $\varepsilon_j$ set $H_0=A^{(j)}$ and recursively define
$H_{k+1}(z)=bzH_k'(z)-(1+d+k)H_k(z)$ for $k=0,1,2$.
On each smooth piece $g_j^{(k)}(x)=x^{-1-d-k}H_k(\tau x^b)$.
Let $B_3$ be the supremum of $|H_3|$ over these pieces.
It is finite and $g_j''$ is absolutely continuous on compact
subintervals of $(0,\infty)$.

Write $g=g_j$ and $I_n^*=[n-1/2,n+1/2]$. Integrate the Taylor
remainder on both halves of $I_n^*$ to obtain
\begin{align*}
 \int_{I_n^*}g(x)\dd x-g(n)
 &=\int_0^{1/2}\!\!\int_0^v
      (v-r)(g''(n+r)+g''(n-r))\dd r\dd v\\
 &=\int_{I_n^*}\tfrac12(1/2-|x-n|)^2g''(x)\dd x.
\end{align*}
The kernel has mean $1/24$ and differs from this mean by at most
$1/12$. In the mean-zero integral replace $g''(x)$ by
$g''(x)-g''(n)$, bounded in absolute value by
$\int_{I_n^*}|g'''|$. Sum and use $\int_u^\infty g''=-g'(u)$.
For the endpoint difference integrate $g'$ from $L$ to $L+1$.
The term $(x-u)g''(u)$ integrates to zero. Consequently
\begin{align*}
 \left|\sum_{n>L}g(n)-I_j-g'(u)/24\right|
 &\le \frac1{12}\int_u^\infty |g'''(x)|\dd x,\\
 |g(L+1)-g(L)-g'(u)|&\le\tfrac12\int_L^{L+1}|g'''(x)|\dd x,\\
 |\varepsilon_j|&\le \frac{B_3}{12(3+d)}u^{-3-d}
                      +\frac{B_3}{48}L^{-4-d}.
\end{align*}
For the slope and curvature in $K$ the chain rule therefore gives
errors $O(L^{-3-p+b})$ and $O(L^{-3-p+2b})$ on bounded intervals
about $K_*$ with the center removed. The constants are independent
of the distance to $K_*$. These estimates concern the summation
of predicted rows. Rounding, quadrature and the prediction of the
rows themselves require separate controls.

\subsection{Two amplitudes for the extrapolated curvature}
For the fitted exponents $b<p<2b<p+1/3$. Thus $d<0$ occurs
only for $\ell=0$, $j=2$. Define
\[
 \alpha_*=2-p/b,\qquad
 D_\sigma=\frac1b\int_0^\infty z^{\alpha_*-1}A_0''(\sigma z)\dd z,
 \qquad \sigma\in\{+1,-1\}.
\]
These Mellin integrals \cite[Sec.~2.5(i)]{DLMF} converge since
$0<\alpha_*<1$ and the integrands vanish for large $z$.
For this term, extending \eqref{sc:integral} down to zero adds
at most
\[
 \frac{|\tau|^{-\alpha_*}}{b}\|A_0''\|_\infty
 \int_0^{|\tau|u^b}z^{\alpha_*-1}\dd z
 =\frac{u^{b\alpha_*}}{b\alpha_*}\|A_0''\|_\infty .
\]
Keep $L$ fixed. The terms through $L$, the endpoint correction and
the error in \eqref{sc:rule} are bounded. For the other two profiles,
$q_\ell-2b>0$ gives absolute convergence. The factor $\tau''$ multiplies
a bounded first derivative. This proves
\begin{equation}\label{sc:singular}
 \Psi_N''(K)=(\tau'(K))^2D_{\operatorname{sgn}\tau}
               |\tau(K)|^{-\alpha_*}+O(1)\qquad(K\to K_*,\ K\ne K_*).
\end{equation}
For $v=K-K_*$, $\tau(K)=-4cv+O(v^2)$. Integrating
\eqref{sc:singular} from the center gives
\[
 \Psi_N'(K)-\Psi_N'(K_*)=
 \frac{(4c)^{2-\alpha_*}D_{-\operatorname{sgn}v}}{1-\alpha_*}
      \operatorname{sgn}(v)|v|^{1-\alpha_*}+O(|v|).
\]

\paragraph{Numerical evaluation.}
We found $\alpha_*\simeq0.12692927$, $D_+\simeq6.13487$ on the hot
side and $D_-\simeq12.78774$ on the cold side. For the amplitudes
we integrated in $z^{\alpha_*}$. For \eqref{sc:integral} we used
$\log x$ panels of length at most $1/4$. We split both integrals
at each taper boundary and used 16-point Gauss--Legendre quadrature
\cite[Sec.~3.5(v)]{DLMF}. At $K_*\pm0.004$ summation through $L=2048$
followed by \eqref{sc:rule} agreed with summation of every nonzero
predicted row to within $4\cdot10^{-12}$ for the slope and $10^{-7}$
for the curvature.

\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Coupling & $\widehat\Phi_{34}''$ & $\Psi_{34}''$ &
 $\Psi_{34}''-(\tau')^2D_{\operatorname{sgn}\tau}|\tau|^{-\alpha_*}$\\
\midrule
$K_0$          &49.35037&49.35039&$-16.36655$\\
$K_*-10^{-8}$  &146.10644&146.10642&$-15.95089$\\
$K_*+10^{-8}$  &321.85932&321.85932&$-15.93880$\\
$K_*-10^{-12}$ &692.96935&505.73445&$-15.92295$\\
$K_*+10^{-12}$ &700.36021&1071.43909&$-15.92261$\\
\bottomrule
\end{tabular}
\end{center}
The fixed logarithmic cutoff in the plotting formula becomes
inadequate because the surviving indices grow as $|\tau|^{-1/b}$.
The separation of the two curvatures close to $K_*$ concerns the
fit. The physical $K_c$ in Appendix~\ref{critical} is defined by the
onset of spontaneous magnetization.

\paragraph{A normalization test.}
If the fitted center were critical, a natural constraint on its
predicted rows would be $m_*(K_*)=0$. Since $q_\ell>1$, their
magnetization at the center sums to
\[
 1-2\sum_{n=1}^{34} a_n(c)
   -2\sum_{\ell=0}^2 A_\ell(0)\zeta(q_\ell,35)\simeq0.00118526 .
\]
Replacing $E_0-2E_1+E_2=0$ in Appendix~\ref{app:forecast} by
vanishing of this expression, while retaining $p=E_0$, $b=E_0-E_1$,
gave $K_*\simeq0.22166364$. Over the 24 reference slopes, the mean
absolute discrepancy fell from $0.000217$ to $0.000184$ and the maximum
rose from $0.000367$ to $0.000396$. We retained the original fit in
Figure~\ref{fig:mc}.

\subsection{A necessary integral identity for a physical profile}\label{app:hot}
We now use the exact coefficients. We state the hypotheses explicitly
because local agreement of 34 rows cannot establish a scaling limit.
Reset the center to $c_c=e^{-4K_c}$ and put
\[
 y(t)=c_c+\frac{t}{1-t/3},\qquad
 K(t)=-\tfrac14\log y(t),\qquad a_n^c(t)=a_n(y(t))
\]
for $t$ near zero. Positive $t$ corresponds to $K(t)<K_c$.
Here $p,b$ are candidate exponents, free of the numerical fit.

\begin{proposition}\label{prop:hot}
Let $1<p<2$, $b>p-1$ and $\beta=(p-1)/b$.
Suppose $n^p a_n^c(z/n^b)$ tends locally uniformly on $z\ge0$
to a bounded continuous function $A(z)$. Assume that for some
$\gamma>\beta$, $z_0>0$ and all sufficiently large $n$,
\begin{equation}\label{sc:origin}
 n^p|a_n^c(z/n^b)-a_n^c(0)|\le C z^\gamma
 \qquad(0\le z\le z_0).
\end{equation}
Then
\begin{equation}\label{sc:cancel}
 \int_0^\infty \frac{A(z)-A(0)}{z^{1+\beta}}\dd z=0 .
\end{equation}
\end{proposition}

\begin{proof}
At the critical coupling $|a_n^c(0)|\le C n^{-p}$. Absolute
convergence and $m_*(K_c)=0$ give $2\sum_{n\ge1}a_n^c(0)=1$.
For $0<h\le1$, split at $1/h$ to get
\begin{align*}
 m_{K_c}(h)&=2\sum_{n\ge1}a_n^c(0)(1-e^{-2nh})\\
 &\le C\left(h\sum_{n\le1/h}n^{1-p}+
                    \sum_{n>1/h}n^{-p}\right)\le C h^{p-1}.
\end{align*}
To control the unknown rows uniformly on the hot side,
take an integer $L\ge2$ and $r=1-1/L$. We use the squared geometric sum
normalized to have mean one. With $s=\sin^2(\theta/2)$,
\begin{align*}
 W_L(\theta)&=\frac1L\left|\sum_{j=0}^{L-1}e^{ij\theta}\right|^2
 =1+2\sum_{n=1}^{L-1}(1-n/L)\cos(n\theta),\\
 W_L&\le L,\qquad sW_L=\sin^2(L\theta/2)/L\le1/L,\\
 W_L/\mathcal P_r&=\frac{(1-r)^2W_L+4rsW_L}{1-r^2}
 \le \frac{L^{-1}+4r/L}{(1+r)/L}\le 3 .
\end{align*}
By \eqref{poisson}, $\tfrac12\log(L/(L-1))\le1/L$ and
monotonicity in $K,h$, for every $0\le K\le K_c$,
\begin{equation}\label{sc:finite}
 0\le1-2\sum_{n<L,\ n\ge1}(1-n/L)a_n(e^{-4K})
 =\int W_L\dd\nu_K
 \le3m_{K_c}(1/L)\le C L^{1-p}.
\end{equation}
Only the final power bound uses the scaling hypothesis.

Fix $R>0$ and put $t=N^{-b}$, $L=\lfloor RN\rfloor$.
Subtract the two sums at $K(t)$ and $K_c$ in \eqref{sc:finite}.
Multiply by $N^{p-1}$ and take $N\to\infty$.
For $x=n/N$ away from zero, the summand after multiplication is
\[
 \frac1N(1-n/L)x^{-p}
 \big[n^p a_n^c(x^b/n^b)-n^p a_n^c(0)\big].
\]
Local uniform convergence gives the Riemann integral on each
closed subinterval of $(0,R]$. For $n\le\epsilon N$,
$\epsilon^b\le z_0$, the finitely many exceptional rows contribute
$O(N^{p-1-b})$ by polynomiality. The others contribute at most
$C N^{-1}\sum_{n\le\epsilon N}(n/N)^{b\gamma-p}
\le C'\epsilon^{1+b\gamma-p}$ since $b\gamma-p>-1$.
Thus
\[
 \left|\int_0^R(1-x/R)x^{-p}[A(x^b)-A(0)]\dd x\right|
 \le C R^{1-p}.
\]
The integrand is dominated at zero by $C x^{b\gamma-p}$ and at infinity
by $2\|A\|_\infty x^{-p}$. Let $R\to\infty$ by dominated convergence
\cite[Thm.~3.31]{AxlerMIRA}, then set $z=x^b$. The resulting
integral is $1/b$ times the left side of \eqref{sc:cancel}.
\end{proof}

For the fitted $A_0$, integration by parts gives an independent
evaluation of the test,
\[
 \int_0^\infty\frac{A_0(z)-A_0(0)}{z^{1+\beta}}\dd z
 =\frac1\beta\int_0^{2.30}z^{-\beta}A_0'(z)\dd z .
\]
The boundary term at zero vanishes since $\beta<1$. Direct subtraction
includes the tail $-A_0(0)(2.30)^{-\beta}/\beta$ beyond the cutoff.
Using $z=v^{3/(1-\beta)}$ on the finite interval, both calculations
gave $-0.00776291$ for the original fit and $-0.01010719$ for the
refit. These numerical discrepancies suggest that even after
recentering, the fitted shape needs to change if the physical
coefficients obey Proposition~\ref{prop:hot}'s hypotheses.

\subsection{An independent test from positivity}\label{app:hotpositive}
The next restriction does not require \eqref{sc:origin}.
Suppose $1<p<2$, $b>0$, and $n^p a_n^c(z/n^b)$ converges locally
uniformly on $z\ge0$ to a continuous compactly supported profile $A$.
Then for each real $\lambda$,
\begin{equation}\label{sc:positive}
 \int_0^\infty(1-\cos(\lambda x))x^{-p}A(x^b)\dd x\ge0,\qquad
 \int_0^\infty x^{2-p}A(x^b)\dd x\ge0 .
\end{equation}
Indeed, use the same $t=N^{-b}$ and $L=\lfloor RN\rfloor$
as in Proposition~\ref{prop:hot}. The translated nonnegative kernel
$W_L$ and evenness of $\nu_{K(t)}$ give
\begin{align*}
 0&\le\int W_L(\theta-\lambda/N)\dd\nu_{K(t)}(\theta)\\
 &=\int W_L(\theta)\dd\nu_{K(t)}(\theta)
   +2\sum_{n=1}^{L-1}(1-n/L)(1-\cos(\lambda n/N))a_n^c(t).
\end{align*}
By \eqref{sc:finite} the first term times $N^{p-1}$ is at most
$C(L/N)^{1-p}$. For fixed $R$, local uniform convergence bounds
$n^p|a_n^c(t)|$ by a constant depending on $R$ for $n\le L$.
Now $1-\cos(\lambda x)\le\lambda^2x^2/2$ bounds the rescaled sum at
zero by an integrable power $x^{2-p}$. Passing to the Riemann integral
and then taking $R\to\infty$ proves the first inequality by compact
support. Divide by $\lambda^2/2$ for $\lambda\ne0$ and use the same
bound to pass to the limit at zero. This proves the second.

\paragraph{Certificate for the fitted shape.}
Fix the following printed parameters as exact decimals and use the
34 integer polynomials in \cite{LiData},
\[
 K_*=0.22166666029014523,\quad p=1.20813635345409,\quad
 b=0.6450030612814365 .
\]
The two integrals tested in \eqref{sc:cancel} and \eqref{sc:positive}
satisfy the following bounds for the resulting $A_0$,
\begin{align*}
 -0.00777&<\int_0^\infty z^{-1-\beta}(A_0(z)-A_0(0))\dd z<-0.00776,\\
 -0.00727&<\int_0^\infty x^{2-p}A_0(x^b)\dd x<-0.00726 .
\end{align*}
The second sign alone rules out this particular shape as a locally
uniform scaling limit at the physical center with these exponents.
The certificate does not cover uncertainty in the fitted parameters.
Appendix~\ref{app:invert} derives a candidate from a different input,
the local scaling of the positive moments.

Here are the details of the interval calculation in the numerical
supplement. Put $R=(2.30)^{1/b}$, $a=(4/23)^{1/b}$ and $x=Ru$.
Let $P(v)$ be the intercept in Appendix~\ref{app:forecast} for
$z=2.30v$ before tapering. Thus
\[
 A_0(x^b)=W((u-a)/(1-a))P(u^b),\qquad 0\le u\le1 .
\]
Write $P(v)=\sum_{k\ge0}P_k v^k$ near zero. For $\ell>0$ define
$T(\ell)$ by integrating $u^{\ell-1}W((u-a)/(1-a))$ over
$(0,\infty)$. For $\ell<0$ subtract one from the taper inside
the integral. In both cases the boundary term vanishes and
$W'(v)=-630v^4(1-v)^4$ for $0<v<1$, giving
\[
 T(\ell)=\frac{630}{\ell(1-a)^9}\int_a^1 u^\ell(u-a)^4(1-u)^4\dd u .
\]
Integrate the degree-eight polynomial here term by term at
$\ell=1+j-p+bk$, $j=0,2$. Substitution $z=x^b$ gives the respective
integrals above as
\[
 bR^{1-p}\sum_{k\ge0}P_kT(1-p+bk),\qquad
 R^{3-p}\sum_{k\ge0}P_kT(3-p+bk).
\]
Only $j=k=0$ needs the subtracted taper.

For $21\le i\le34$ write $r_i=2.30i^{-b}$. The rational row argument
$c+r_i v/(1-r_i v/3)$ has no pole for $|v|\le2$.
Let $w_i$ be the linear weights giving the least-squares intercept
and write $a_i(y)=\sum_j a_{ij} y^j$. The geometric series and the
triangle inequality give
\[
 \sum_k2^k|P_k|\le\sum_{i=21}^{34}|w_i|i^p\sum_{j=0}^{3i}|a_{ij}|
       \left(c+\frac{2r_i}{1-2r_i/3}\right)^j=:M .
\]
For $k>440$ both arguments of $T$ exceed one, so $0\le T\le1$ there.
The omitted sums before the outside factors are bounded by $2^{-441}M$.
We rounded all operations outwards on a grid of spacing $2^{-320}$.
For $|v|\le10$ the exponential Taylor remainder after degree 300 is
at most $e^{10}10^{301}/301!<2^{-320}$. For logarithms we removed
powers of two and used the first 140 terms of
$2\sum_{j\ge0}v^{2j+1}/(2j+1)$ with $v=(x-1)/(x+1)$,
$|v|<0.34$. The remainder is at most
$2(0.34)^{281}/(281(1-0.34^2))<2^{-320}$. The computation includes
both analytic remainders and the omitted series in the enclosures.

\section{Recovering a signed profile from positive moments}\label{app:invert}

The exact formula (Theorem~\ref{pressure}), the uniform error bounds
(Theorems~\ref{error} and~\ref{sharp}) and the critical bounds
(Propositions~\ref{prop:window} and~\ref{prop:thermal}) hold independently
of the scaling hypotheses below.

Appendix~\ref{app:hotpositive} rules out the fitted profile as a locally
uniform scaling limit at the stated exponents. What determines the physical profile?
If the positive moments in \eqref{triangular} have a scaling limit
analytic at the origin, one series determines all smooth averages
of the signed profile.

Use $y(t),K(t),a_n^c(t)$ from Appendix~\ref{app:hot}.
Write $\mu_n(K)$ for the moment in \eqref{triangular}.
For $1<p<2$, $b>0$, set $q=p/2$ and $d=b/2$.

\subsection{Inverting the angular moments}
\begin{proposition}[Conditional inversion]\label{prop:invert}
Suppose for real $u$ near zero there is locally uniform convergence
\begin{equation}\label{inv:assume}
 n^q\mu_n(K(u n^{-d}))\longrightarrow H(u),\qquad
 H(u)=\sum_{k\ge0}H_k u^k
\end{equation}
with a positive radius of convergence. Define the entire function
\begin{equation}\label{inv:series}
 \boxed{\displaystyle
 A(z)=-\sqrt\pi\sum_{k\ge0}
       \frac{H_k z^k}{\Gamma(1/2-q+dk)} .}
\end{equation}
At a pole of $\Gamma$ take its reciprocal to be zero.
For real $z$ and every twice continuously differentiable function
$\varphi$ of compact support in $(0,\infty)$,
\begin{equation}\label{inv:weak}
 N^{p-1}\sum_{n\ge1}a_n^c(zN^{-b})\varphi(n/N)
 \longrightarrow\int_0^\infty \varphi(x)x^{-p}A(zx^b)\dd x .
\end{equation}
In particular any continuous locally uniform limit of
$n^p a_n^c(z n^{-b})$ must equal $A(z)$.
\end{proposition}

\begin{proof}
Fix $z$ and write $K_N=K(zN^{-b})$, $\nu_N=\nu_{K_N}$.
For $s>0$ define
\[
 T_N(s)=N^{p-1}\left(1-2\sum_{n\ge1}a_n^c(zN^{-b})
                  e^{-s(n/N)^2}\right).
\]
Since $|a_n|\le1$ by \eqref{poisson}, the sum is absolutely
convergent. Apply Jacobi's theta transformation
\cite[Eqs.~(20.2.3), (20.7.32)]{DLMF} with argument $\theta/2$
and parameter $is/(\pi N^2)$ in the upper half-plane. Equation
\eqref{poisson} then gives
\begin{align*}
 T_N(s)&=N^{p-1}\int_{[-\pi,\pi)}
     \left(1+2\sum_{n\ge1}e^{-s(n/N)^2}\cos(n\theta)\right)\dd\nu_N\\
 &=\sqrt{\pi/s}\,N^p\int_{[-\pi,\pi)}
        \sum_{j\in\mathbb Z}e^{-N^2(\theta-2\pi j)^2/(4s)}\dd\nu_N .
\end{align*}
The terms $j\ne0$ contribute $O_s(N^p e^{-\pi^2N^2/(4s)})$.
For $m_N=\lfloor N^2/s\rfloor$,
\[
 \sup_{|\theta|\le\pi}
 \left|e^{-N^2\theta^2/(4s)}-\cos^{2m_N}(\theta/2)\right|=O_s(N^{-2}).
\]
Indeed, near zero $2\log\cos(\theta/2)=-\theta^2/4+O(\theta^4)$.
The difference is bounded by
$C_s(\theta^2+N^2\theta^4)e^{-c_sN^2\theta^2}$ there for some
$c_s>0$, by the mean value theorem. Away from zero both terms
decay exponentially in $N^2$. Since $p<2$, for every sufficiently
large fixed $s$ we obtain
\begin{align}
 T_N(s)
 &=\sqrt{\pi/s}\,(N^2/m_N)^q m_N^q\mu_{m_N}(K_N)+o(1)\nonumber\\
 &\longrightarrow \sqrt\pi\,s^{q-1/2} H(zs^{-d}) .
 \label{inv:theta}
\end{align}
Here the argument in \eqref{inv:assume} is
$z(m_N/N^2)^d\to zs^{-d}$, inside its interval of convergence.

\paragraph{Inverting differences.}
Set $v_k=1/2-q+dk$. The growth bound $|H_k|\le C R^{-k}$ for
some $R>0$ and Stirling's formula \cite[Eq.~(5.11.3)]{DLMF} give
infinite radius in \eqref{inv:series}. For $v>-1$, $s>0$, set $t=x^2$
and use the gamma integral and recurrence
\cite[Eqs.~(5.2.1), (5.5.1)]{DLMF},
\begin{align*}
 \int_0^\infty x^{2v-1}e^{-sx^2}(1-e^{-x^2})\dd x
 &=\tfrac12\int_s^{s+1}\int_0^\infty t^v e^{-at}\dd t\dd a\\
 &=\tfrac12\Gamma(1+v)\int_s^{s+1}a^{-1-v}\dd a .
\end{align*}
Dividing by $\Gamma(v)$ gives $(s^{-v}-(s+1)^{-v})/2$, also at
$v=0$ by continuity. Since $2v_k-1=bk-p$ and $v_0>-1$,
\begin{align*}
 \int_0^\infty x^{-p}A(zx^b)e^{-sx^2}(1-e^{-x^2})\dd x
 &=-\frac{\sqrt\pi}{2}\sum_{k\ge0}H_kz^k
     \big(s^{-v_k}-(s+1)^{-v_k}\big)\\
 &=\lim_{N\to\infty}\frac{T_N(s+1)-T_N(s)}2 .
\end{align*}
For $v_k>0$ the absolute integrals are bounded by
$\sqrt\pi|H_k z^k|s^{-v_k}/2$, summable for $|z|s^{-d}<R$.
Only finitely many $v_k\le0$ occur. Thus \eqref{inv:weak} holds
for $e^{-Jx^2}(1-e^{-x^2})P(e^{-x^2})$ with any polynomial $P$
and a sufficiently large integer $J$.

\paragraph{Passing to smooth tests.}
For a twice continuously differentiable $P$ on $[0,1]$ put
$B=\max_{0\le j\le2}\|P^{(j)}\|_\infty$ and
$g(x)=e^{-Jx^2}(1-e^{-x^2})P(e^{-x^2})$.
For $x\ge0$, $g(0)=0$ and $|g(x)|+|g'(x)|+|g''(x)|\le C_J B e^{-Jx^2/2}$.
Write $V_N(\theta)=\sum_{n\ge1}g(n/N)e^{in\theta}$.
The absolute sum is bounded by $C_J BN$.
Multiplication by $(1-e^{i\theta})^2$ leaves an initial coefficient
$g(1/N)$ of size at most $C_J B/N$ and second differences bounded by
$C_J B N^{-2} e^{-J(n-2)^2/(2N^2)}$ for $n\ge2$.
Since $|1-e^{i\theta}|\ge 2|\theta|/\pi$ on $[-\pi,\pi]$,
\begin{equation}\label{inv:major}
 |V_N(\theta)|\le C_J B N/(1+N^2\theta^2).
\end{equation}

By \eqref{inv:assume} there is $\delta>0$ such that
$\mu_j(K_N)\le C_z j^{-q}$ for $1\le j\le\delta N^2$.
Indeed $|z|(j/N^2)^d$ stays in a compact subinterval of the
hypothesis and finitely many small $j$ use $\mu_j\le1$.
For $1/N\le r\le1$, take $j=\lfloor\delta/r^2\rfloor$ with
$\delta\le1$. When $j\ge1$, the inequality
$2\log\cos(\theta/2)\ge-C\theta^2$ for $|\theta|\le1$ yields
\[
 e^{-C\delta}\nu_N([-r,r])\le\mu_j(K_N)\le C_z r^{2q}.
\]
For $j=0$ or $r>1$ the same mass bound follows by increasing $C_z$.
Use \eqref{inv:major} first for $|\theta|\le1/N$, then for
$2^l/N<|\theta|\le2^{l+1}/N$, $l\ge0$. Since $2q=p<2$,
\begin{align*}
 \left|N^{p-1}\sum_{n\ge1}a_n^c(zN^{-b})g(n/N)\right|
 &\le N^{p-1}\int|V_N|\dd\nu_N\\
 &\le C_{J,z}B\left(1+\sum_{l\ge0}2^{(p-2)l}\right).
\end{align*}
For the test $\varphi$ in \eqref{inv:weak}, set
$P(u)=\varphi(\sqrt{-\log u})/(u^J(1-u))$ for $0<u<1$.
It vanishes near both endpoints. Approximate $P''$ uniformly by
polynomials and integrate twice with the same initial value and
derivative. For completeness, the polynomial approximation to
a continuous $f=P''$ is $\E f(X/n)$ for a binomial variable $X$
with parameters $n,u$. Uniform continuity controls
$|X/n-u|\le\epsilon$ and the remaining probability is at most
$1/(4n\epsilon^2)$ by the variance bound. Thus the approximants
converge in the norm defining $B$. The preceding bound controls
the signed sums, while absolute integrability for the test with
$P=1$ controls the integrals. This proves \eqref{inv:weak}.

If individual rows converge locally uniformly, the same sums converge
by Riemann integration to the integral in \eqref{inv:weak} with
that profile in place of $A$. Equality for all tests gives equality
of the continuous integrands at $x=1$.
\end{proof}

A sufficient additional hypothesis for the individual limit at fixed
$z$ is
\[
 \lim_{\epsilon\downarrow0}\limsup_{N\to\infty}
 \max_{|n/N-1|\le\epsilon}
 N^p|a_n^c(zN^{-b})-a_N^c(zN^{-b})|=0 .
\]
Indeed, use a nonnegative test of integral one supported in
$(1-\epsilon,1+\epsilon)$. Divide the sum in \eqref{inv:weak} by
$N^{-1}\sum_n\varphi(n/N)\to1$. The difference from $N^pa_N^c(zN^{-b})$
is bounded by the maximum above. Let $\epsilon\downarrow0$ and use
continuity at one.

Proposition~\ref{prop:invert} separates two questions. The local scaling law
\eqref{inv:assume} of the positive moments determines the possible
signed profile at every real argument. Controlling variation between
nearby signed rows lets one pass from averages to individual rows.
Neither hypothesis has been established here for the cubic lattice.

\subsection{The pressure error without individual coefficient limits}
\label{app:profilepressure}
The pressure already averages the coefficients. To exploit this, choose
a nonincreasing $C^3$ function $\psi$ on $[0,\infty)$ equal to one on
$[0,1/2]$ and zero on $[1,\infty)$. Put $w=-\psi'$. For real $M\ge1$
and $t$ near zero define
\[
 \phi_c(t)=\Phi(K(t),0),\qquad
 S_M(t)=3K(t)+\sum_{n\ge1}\psi(n/M)\frac{a_n^c(t)}n .
\]
This finite sum is distinct from the numerical extrapolation in
Appendix~\ref{app:forecast}.

\begin{proposition}[Scaled pressure error]\label{prop:scaledtail}
Under \eqref{inv:assume} define
$I(u)=\int_{1/2}^1 w(x)x^{-p}A(ux^b)\dd x$.
For each real $z$,
\begin{equation}\label{inv:pressure}
 \lim_{N\to\infty}N^p\big(\phi_c(zN^{-b})-S_N(zN^{-b})\big)
 =E(z):=\int_1^\infty I(zr^b)\frac{\dd r}{r^{1+p}} .
\end{equation}
Suppose also $1<\lambda=p/b<2$. Write $I(u)=\sum_{k\ge0}I_k u^k$.
For $z\ne0$, $\epsilon=\operatorname{sgn}z$, one has
\begin{align}
 E(z)&=\sum_{k\ge0}\frac{I_k z^k}{p-bk}+C_\epsilon |z|^\lambda ,
 \label{inv:decomp}\\
 C_\epsilon&=\frac1b\int_0^\infty
   \frac{I(\epsilon u)-I_0-\epsilon uI_1}{u^{1+\lambda}}\dd u .
 \label{inv:amplitude}
\end{align}
The series is entire, $E(0)=I_0/p$, and $C_\epsilon$ is independent
of the choice of $\psi$.
\end{proposition}

\begin{proof}
Differentiate the finite sum in its cutoff at fixed $t$,
\[
 M\partial_M S_M(t)=\frac1M\sum_{n\ge1}w(n/M)a_n^c(t).
\]
Set $t=zN^{-b}$ and $M=rN$ with $r\ge1$. Proposition~\ref{prop:invert}
applied at scale $M$ with argument $zr^b$ and test $w$ gives
\[
 N^p M\partial_M S_M(t)\longrightarrow r^{-p}I(zr^b).
\]
Both scales may be real since only $m_N$ was rounded in
\eqref{inv:theta}. For a uniform bound put $K_N=K(t)$.
The two summations by parts of \eqref{inv:major} apply to $w$,
also after multiplication by $e^{-ax}$ for any $a\ge0$ since
$\sup_{a\ge0}(1+a^2)e^{-a/2}<\infty$ bounds the multiplier and
its first two derivatives uniformly for $x\ge1/2$.
For $M\ge1$ and $v=e^{-2/M}$,
$1-v^2\ge(1-e^{-4})/M$ by concavity and
$(1-v)^2+2v(1-\cos\theta)\le4/M^2+\theta^2$. Thus
\begin{align}
 |M\partial_M S_M(t)|
 &\le C\int\frac{\dd\nu_{K_N}(\theta)}{1+M^2\theta^2}
 \le \frac C M m_{K_N}(1/M)
 \le \frac C M m_{K_N}(1/N)
 \le \frac{C_z}M N^{1-p}. \label{inv:scalecontrol}
\end{align}
Here we used \eqref{poisson} and field monotonicity from
Section~\ref{sec:response}. For the last inequality the opposite
kernel bound $\mathcal P_{e^{-2/N}}\le CN/(1+N^2\theta^2)$
follows from $1-e^{-2/N}\ge(1-e^{-2})/N$ and
$1-\cos\theta\ge 2\theta^2/\pi^2$ on $[-\pi,\pi]$.
Integrate using the mass bound and dyadic sum after \eqref{inv:major}.

To identify the endpoint, multiply every summand of $S_M$ by
$\xi^n$, $0<\xi<1$, leaving $3K_N$ unchanged. Integrating its
derivative with respect to $\log M$ from $N$ to infinity recovers the difference
between the infinite damped series and its cutoff, by absolute
convergence. The bound \eqref{inv:scalecontrol} still holds with
$a=-M\log\xi$. As $\xi\uparrow1$, Theorem~\ref{pressure} and
\eqref{definition} give the endpoint $\phi_c(t)$. Domination by
$C_z/r$ after scaling by $N^p$, with measure $\dd r/r$, allows first
$\xi\uparrow1$ and then $N\to\infty$ under the integral
\cite[Thm.~3.31]{AxlerMIRA}. This proves \eqref{inv:pressure}.

Taking $z=\pm1$ in the scaled bound gives
$|I(\pm u)|\le C u^{(p-1)/b}$ for $u=r^b\ge1$.
The function $I$ is entire by \eqref{inv:series} and compact support of $w$.
These estimates give absolute convergence in \eqref{inv:amplitude}.
Subtract the constant and linear terms, put $u=|z|r^b$ and integrate
the higher terms on the omitted interval,
\begin{align*}
 E(z)-\frac{I_0}p-\frac{I_1 z}{p-b}
 &=\frac{|z|^\lambda}b\int_{|z|}^\infty
       (I(\epsilon u)-I_0-\epsilon u I_1)u^{-1-\lambda}\dd u\\
 &=C_\epsilon |z|^\lambda
   -\frac{|z|^\lambda}b\sum_{k\ge2}
       \frac{I_k\epsilon^k |z|^{k-\lambda}}{k-\lambda}.
\end{align*}
Uniform convergence after factoring out $u^2$ justifies the integration.
For two cutoffs the difference of the errors is entire by
\eqref{inv:weak} applied to $(\psi_2(x)-\psi_1(x))/x$. It cannot
contain a nonzero multiple of $|z|^\lambda$ on either side, since
its second derivative is bounded near zero.
\end{proof}

\subsection{A sufficient test for the physical singularity}
Proposition~\ref{prop:scaledtail} concerns a pressure \emph{error}.
To infer the physical asymptotic one must also control the retained
coefficients as the window shrinks. For $1<\lambda=p/b<2$ suppose,
in addition to \eqref{inv:assume}, that for some $C,\delta>0$,
\begin{equation}\label{inv:finitecurvature}
 \sup_{|t|\le\delta N^{-b}}|S_N''(t)|\le C N^{2b-p}
 \qquad\text{for all sufficiently large real }N .
\end{equation}
Then, on either side $\epsilon=\operatorname{sgn}t$,
\begin{equation}\label{inv:physical}
 \phi_c(t)=\phi_c(0)+t\phi_c'(0)+C_\epsilon |t|^\lambda+o(|t|^\lambda).
\end{equation}

Indeed, put $Df(t)=f(t)-2f(t/2)+f(0)$. For fixed $0<z\le\delta$
take $N=(z/|t|)^{1/b}$, so $t=\epsilon zN^{-b}$. By two integrations,
\[
 |DS_N(t)|=\left|\int_0^{t/2}\!\!\int_0^{t/2} S_N''(u+v)\dd u\dd v\right|
 \le\tfrac14 C t^2 N^{2b-p}=\tfrac14 C z^{2-\lambda}|t|^\lambda .
\]
Equations \eqref{inv:pressure} and \eqref{inv:decomp} give
\begin{align*}
 \lim_{t\to0,\,\operatorname{sgn}t=\epsilon}
 \frac{D(\phi_c-S_N)(t)}{|t|^\lambda}
 &=\frac{DE(\epsilon z)}{z^\lambda}\\
 &=(1-2^{1-\lambda})C_\epsilon+O(z^{2-\lambda}).
\end{align*}
Let $z\downarrow0$ after taking the upper and lower limits in $t$.
It follows that $D\phi_c(t)/|t|^\lambda\to
(1-2^{1-\lambda})C_\epsilon$.
The derivative at zero exists by Appendix~\ref{app:thermal} and
$K'(0)=-1/(4c_c)$. Telescoping now gives
\[
 \frac{\phi_c(t)-\phi_c(0)-t\phi_c'(0)}{|t|^\lambda}
 =\sum_{j\ge0}2^{(1-\lambda)j}
       \frac{D\phi_c(2^{-j}t)}{|2^{-j}t|^\lambda}
 \longrightarrow C_\epsilon ,
\]
since the quotients are bounded for small $|t|$ and the geometric
weights sum to $1/(1-2^{1-\lambda})$.

\paragraph{The energy under the same two hypotheses.}
Write $\phi(K)=\Phi(K,0)$ and take $\eta\in\{-1,1\}$, $s>0$.
With $t=-4c_c\eta s+O(s^2)$ at $K=K_c+\eta s$,
\eqref{inv:physical} gives
\[
 V_\eta(s):=\phi(K_c+\eta s)-\phi(K_c)-\eta s\phi'(K_c)
 =D_\eta s^\lambda+o(s^\lambda),\qquad
 D_\eta=(4c_c)^\lambda C_{-\eta}.
\]
Convexity gives $V_\eta\ge0$, hence $D_\eta\ge0$. For $0<a<1$
either one-sided derivative satisfies
\[
 \frac{V_\eta(s)-V_\eta((1-a)s)}{as^\lambda}
 \le\frac{V_{\eta,\pm}'(s)}{s^{\lambda-1}}
 \le\frac{V_\eta((1+a)s)-V_\eta(s)}{as^\lambda}.
\]
As $s\downarrow0$ the lower and upper bounds tend to
$D_\eta(1-(1-a)^\lambda)/a$ and $D_\eta((1+a)^\lambda-1)/a$.
Letting $a\downarrow0$ yields
\[
 \phi'_+(K_c+\eta s)-\phi'(K_c)
   =\eta\lambda D_\eta s^{\lambda-1}+o(s^{\lambda-1}).
\]

Thus \eqref{inv:assume} alone determines the leading error of a
smooth pressure sum. The stronger conclusion \eqref{inv:physical}
uses \eqref{inv:finitecurvature} as well. Neither input has been
proved for the cubic model. A nonzero amplitude and pointwise
asymptotics for the second derivative would require further arguments.

\fi
\end{document}